\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsfonts,amsthm,mathtools}
\usepackage[text={440pt,585pt},headheight=14pt,centering]{geometry}
\usepackage{booktabs,longtable}
\usepackage{enumitem}
\usepackage{array,float}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage{bookmark}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!70!black,
  citecolor=teal!70!black,
  urlcolor=cyan!60!black,
  pdftitle={Maximum Likelihood Degrees and Thresholds of Gaussian and Huesler-Reiss Graphical Models},
  pdfauthor={123456},
  pdfsubject={Algebraic Statistics, Multivariate Extremes, Graphical Models, Graph Rigidity}
}

\allowdisplaybreaks
\DeclareMathOperator{\eMLD}{eMLD}
\DeclareMathOperator{\MLD}{MLD}
\DeclareMathOperator{\eMLT}{eMLT}
\DeclareMathOperator{\weMLT}{weMLT}
\DeclareMathOperator{\MLT}{MLT}
\DeclareMathOperator{\wMLT}{wMLT}
\DeclareMathOperator{\gcr}{gcr}
\DeclareMathOperator{\egcr}{egcr}

\DeclareMathOperator{\tw}{tw}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\CM}{CM}

\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Proj}{Proj}

\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\AAf}{\mathbb{A}}
\newcommand{\SSym}{\mathbb{S}}
\newcommand{\ones}{\mathbf{1}}
\newcommand{\zeros}{\mathbf{0}}
\newcommand{\HR}{H\"usler--Reiss}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\begin{document}
% Initialize the small text and math fonts together before pdfTeX ships the first page.
\begingroup\small\setbox0=\hbox{Text $x$}\endgroup

\title[ML Degrees and Thresholds of Gaussian and H\"usler--Reiss Models]{Maximum Likelihood Degrees and Thresholds of\\ Gaussian and H\"usler--Reiss Graphical Models}
\author{123456}
\date{December 2026}


\begin{abstract}
H\"usler--Reiss graphical models serve as the canonical counterparts of Gaussian graphical models in multivariate extreme value statistics, replacing covariance and concentration matrices with variogram (squared Euclidean distance) matrices and weighted graph Laplacians. In a recent algebraic study of these models, Am\'endola, Coons, Grosdos, and R\"ottger posed two central conjectures connecting extremal and Gaussian maximum likelihood inference: that the extremal maximum likelihood degree satisfies $\eMLD(G) \le \MLD(G)$ for every graph $G$, and that the extremal maximum likelihood threshold satisfies $\eMLT(G) = \MLT(G) - 1$.

We resolve both conjectures in full generality and establish monotonic and enumerative theorems across both model families. First, via a rank-one covariance degeneration, Schur-complement vertex extensions, and a short-circuit precision degeneration along contracted edges, we prove $\eMLD(G) \le \MLD(G)$ and monotonicity of both $\eMLD$ and $\MLD$ under connected induced subgraphs, edge contractions ($\eMLD(G/e) \le \eMLD(G)$ and $\MLD(G/e) \le \MLD(G)$), connected induced minors, and edge subdivisions. Consequently, a connected graph has $\eMLD(G) = 1$ if and only if it is chordal, settling a conjecture of Cox, Misra, and Semnani. Second, we determine the exact degrees of $K_{3,m}$ for all $m \ge 1$ in both models: $(\eMLD, \MLD) = (1,1), (6,7), (53,63)$ for $m = 1,2,3$, and for all $m \ge 4$,
\[
  \eMLD(K_{3,m}) = 3m + 13\binom{m}{2} + 8\binom{m}{3}, \qquad
  \MLD(K_{3,m}) = 1 + 3m + 16\binom{m}{2} + 8\binom{m}{3},
\]
giving $\MLD(K_{3,m}) - \eMLD(K_{3,m}) = 1 + 3\binom{m}{2}$ ($m \ge 3$) and correcting the Gaussian values $57$ and $131$ previously reported for $K_{3,3}$ and $K_{3,4}$. For any fixed $r \ge 2$, we further prove that $\eMLD(K_{r,m})$ and $\MLD(K_{r,m})$ eventually coincide with polynomials of exact degree $\binom{r}{2}$. Third, via framework liftability and stress duality from graph rigidity, we prove $\eMLT(G) = \MLT(G) - 1$ and $\weMLT(G) = \wMLT(G) - 1$, derive the exact cell rank of threshold-exceedance empirical variograms, and show that $K_{5,5}$ ($\eMLT=3 < 4=\egcr$) is vertex- and edge-minimal for failure of the converse elimination test.
\end{abstract}

\maketitle

%======================================================================
\section{Introduction}
\label{sec:intro}
%======================================================================

Graphical modeling in multivariate extreme value theory provides a principled framework for parsimonious inference on rare, high-impact events \cite{EH2020,EV2020,REZ2021}. Within the threshold-exceedance paradigm of multivariate Pareto distributions \cite{roo2006}, the \emph{\HR{} distribution} plays the role analogous to the multivariate normal distribution in classical statistics. For an $n$-dimensional random vector indexed by the vertex set $V$ of an undirected graph $G = (V,E)$, a nondegenerate \HR{} distribution is parameterized by an $n \times n$ symmetric variogram matrix $\Gamma \in \SSym_0^n$ with zero diagonal that is \emph{strictly conditionally negative definite} (CND), meaning $x^\top \Gamma x < 0$ for all nonzero $x \in \RR^n$ satisfying $\ones^\top x = 0$. Equivalently, by Schoenberg's theorem \cite{schoenberg1935,young1938discussion}, $\Gamma$ is the squared Euclidean distance matrix (EDM) of $n$ affinely independent points in $\RR^{n-1}$. Dual to $\Gamma$ via the Fiedler--Bapat identity \cite{devriendt2020effective,HES2022} is the \HR{} precision matrix $\Theta$, a symmetric zero-row-sum matrix positive definite on $\ones^\perp$. Extremal conditional independence constraints under $G$ correspond to linear zero patterns $\Theta_{ij} = 0$ for non-edges $ij \notin E$ when $G$ is connected \cite{EH2020,HES2022}.

Given an empirical variogram matrix $\overline{\Gamma}$, surrogate maximum likelihood estimation in the \HR{} graphical model on a connected graph $G$ seeks a strictly CND matrix $\Gamma$ whose precision matrix $\Theta$ is supported on $G$ and whose entries on $E$ match $\overline{\Gamma}$ \cite{HES2022}. Recently, Am\'endola, Coons, Grosdos, and R\"ottger \cite{ACGR2026} initiated a systematic study of \HR{} graphical models from the perspective of algebraic statistics \cite{DSS2009,sullivant2018}. They introduced two fundamental invariants paralleling those of Gaussian graphical models \cite{sturmfels2010multivariate,GeometryML12,gross2018maximum}:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item the \emph{extremal maximum likelihood degree} $\eMLD(G)$, counting the complex critical points of the surrogate likelihood equations (equivalently, complex solutions to the CND matrix completion equations) for generic edge variogram data; and
  \item the \emph{extremal maximum likelihood threshold} $\eMLT(G)$ (along with its weak counterpart $\weMLT(G)$), measuring the minimal Euclidean realization dimensionality $m$ of an empirical variogram matrix required to guarantee existence of a strictly CND completion generically (respectively, on a nonempty relative open set).
\end{enumerate}

Based on explicit computations for cycles, suspension graphs, and $K_{2,m}$, Am\'endola et al.\ formulated two central conjectures \cite[Conjectures~4.12 and~5.7]{ACGR2026}: first, that $\eMLD(G) \le \MLD(G)$ for every graph $G$, where $\MLD(G)$ denotes the Gaussian maximum likelihood degree; and second, that $\eMLT(G) = \MLT(G) - 1$, where $\MLT(G)$ is the Gaussian maximum likelihood threshold (under the zero-mean sample covariance convention). They also noted \cite[p.~25]{ACGR2026} a connection to a conjecture of Cox, Misra, and Semnani \cite[Conjecture~2.17]{cox2024homaloidal} characterizing chordal graphs via homaloidal tree polynomials, and established an algebraic elimination sufficient condition for $\eMLT(G)$ \cite[Theorem~5.4]{ACGR2026}.

In this paper, we organize our contributions around four themes: (1) Gaussian comparison and universal connected induced-minor monotonicity for both $\eMLD$ and $\MLD$, resolving \cite[Conjecture~4.12]{ACGR2026} and \cite[Conjecture~2.17]{cox2024homaloidal}; (2) exact closed-form degrees for the complete bipartite family $K_{3,m}$ in both models (correcting literature values for $K_{3,3}$ and $K_{3,4}$) together with eventual degree-$\binom{r}{2}$ polynomiality for $K_{r,m}$ at any fixed $r \ge 2$; (3) extremal structural reductions (extending the Gaussian one-edge completion and degree-two clique blow-up formulas of \cite{metya2026oneedge}) and a certified characteristic-zero census on $n \le 7$ vertices; and (4) rigidity-theoretic resolution of $\eMLT(G) = \MLT(G) - 1$ (\cite[Conjecture~5.7]{ACGR2026}), exact cell ranks of empirical variograms, and the minimal $K_{5,5}$ counterexample to the converse elimination test.

\subsection*{Summary of main results}

Throughout, $G = (V,E)$ denotes a simple undirected graph on $n = |V| \ge 2$ vertices. (To avoid conflict with exterior derivatives $d$ in logarithmic forms, we write $n$ for the number of vertices, corresponding to $d$ in \cite{ACGR2026}.) For likelihood degree statements, $G$ is assumed connected so that the nondegenerate \HR{} precision space is nonempty (for $n=1$, $\eMLD(K_1)=\MLD(K_1)=1$ by convention).

Our first theorem resolves \cite[Conjecture~4.12]{ACGR2026} and establishes monotonicity of both $\eMLD$ and $\MLD$ under connected induced subgraphs, edge contractions, connected induced minors, and edge subdivisions.

\begin{theorem}[Gaussian comparison and connected induced-minor monotonicity]
\label{thm:main-comparison}
Let $G$ be a connected simple graph on $n \ge 2$ vertices.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item One has $\eMLD(G) \le \MLD(G)$, with equality whenever $G$ is a suspension (cone) graph $G = G_0 * \{v\}$.
  \item For every connected induced subgraph $H \subseteq G$, one has $\eMLD(H) \le \eMLD(G)$ and $\MLD(H) \le \MLD(G)$.
  \item For every edge $e = uv \in E(G)$, let $G/e$ be the simple connected graph obtained by identifying $u$ and $v$, deleting the resulting loop, and replacing parallel edges to common neighbors by single edges. Then
  \[
    \eMLD(G/e) \le \eMLD(G), \qquad \MLD(G/e) \le \MLD(G).
  \]
  Consequently, both $\eMLD$ and $\MLD$ are monotone under connected induced minors ($H \preceq_{\mathrm{im}} G \implies \eMLD(H) \le \eMLD(G)$ and $\MLD(H) \le \MLD(G)$), and subdividing any set of edges any finite number of times cannot decrease either degree.
\end{enumerate}
\end{theorem}

Note that $\eMLD(G) \le \MLD(G)$ together with the Gaussian characterization $\MLD(G) = 1 \iff G$ is chordal \cite{sturmfels2010multivariate,amendola2024maximum} immediately yields $\eMLD(G) = 1$ for chordal graphs, \emph{not} the converse. Conversely, any non-chordal connected graph $G$ contains an induced chordless cycle $C_k$ ($k \ge 4$); contracting $k - 4$ edges of $C_k$ exhibits $C_4$ as a connected induced minor of $G$, so Theorem~\ref{thm:main-comparison}(c) immediately gives $\eMLD(G) \ge \eMLD(C_4) = 4 > 1$ (and $\MLD(G) \ge \MLD(C_4) = 5$), or one may apply part~(b) directly with $\eMLD(C_k) = 2^{k-1} - k \ge 4$ \cite[Theorem~2.13]{cox2024homaloidal}, settling \cite[Conjecture~2.17]{cox2024homaloidal}.

\begin{corollary}[Characterization of extremal ML degree one]
\label{cor:chordal-emld1}
Let $G$ be a connected simple graph on at least two vertices. Then $\eMLD(G) = 1$ if and only if $G$ is chordal. Equivalently, the projectivized gradient (polar map) of the spanning-tree polynomial of $G$ is birational if and only if $G$ is chordal.
\end{corollary}

While closed-form ML degree formulas are known for cycles \cite{cox2024homaloidal,dinu2025proof} and $K_{2,m}$ \cite{GeometryML12,ACGR2026}, computing exact ML degrees for dense bipartite graphs has been notoriously difficult even for small parameters. Our second main result determines the exact extremal \emph{and} classical Gaussian ML degrees of the complete bipartite family $K_{3,m}$ for all $m \ge 1$.

\begin{theorem}[Exact extremal and Gaussian ML degrees of $K_{3,m}$]
\label{thm:main-k3m}
For every integer $m \ge 1$, the extremal and classical Gaussian maximum likelihood degrees of the complete bipartite graph $K_{3,m}$ are
\begin{equation}
\label{eq:k3m-formula}
  \eMLD(K_{3,m}) =
  \begin{cases}
    1, & m = 1, \\
    6, & m = 2, \\
    53, & m = 3, \\
    \displaystyle 3m + 13\binom{m}{2} + 8\binom{m}{3} = \frac{8m^3 + 15m^2 - 5m}{6}, & m \ge 4,
  \end{cases}
\end{equation}
and
\begin{equation}
\label{eq:k3m-gaussian-formula}
  \MLD(K_{3,m}) =
  \begin{cases}
    1, & m = 1, \\
    7, & m = 2, \\
    63, & m = 3, \\
    \displaystyle 1 + 3m + 16\binom{m}{2} + 8\binom{m}{3} = \frac{4m^3 + 12m^2 - 7m + 3}{3}, & m \ge 4.
  \end{cases}
\end{equation}
In particular, $\MLD(K_{3,m}) - \eMLD(K_{3,m}) = 1 + 3\binom{m}{2}$ for all $m \ge 3$, and for $m = 3, 4, 5, 6$ one has $(\eMLD(K_{3,m}), \MLD(K_{3,m})) = (53,63)$, $(122,141)$, $(225,256)$, and $(373,419)$.
\end{theorem}

Theorem~\ref{thm:main-k3m} uncovers a parallel geometric mechanism across both models. Completing the left part of size $3$ to a triangle (after normalizing the three left variances to $1$ by diagonal congruence in the Gaussian model) reduces the likelihood equations of $K_{3,m}$ to the zero locus of a logarithmic $1$-form $\omega_u = u_0\,d\log D + \sum_{i=1}^m u_i\,d\log P_i$ on the smooth threefold complement $\mathcal{U} = \AAf^3 \setminus V(D P_1 \cdots P_m)$, where $D = 0$ is the quadratic rank-one cone $xz - b^2 = 0$ in the \HR{} model and the Cayley four-nodal cubic surface $1 + 2xyz - x^2 - y^2 - z^2 = 0$ in the Gaussian model. For general data and $m \ge 3$, the polynomial map $(D, P_1, \dots, P_m) : \AAf^3 \to \AAf^{m+1}$ is \emph{finite}, so by logarithmic Chern class theory \cite{huh2013maximum} the critical scheme for generic exponents $u$ has total length $-\chi(\mathcal{U})$. On $\{D \ne 0\}$, the $0$-, $1$-, $2$-, and $3$-page intersection strata have Euler characteristics $(0, 3, -13, 8)$ in the \HR{} model and $(-1, 3, -16, 8)$ in the Gaussian model. Passing from generic exponents to the statistical weights $(1-m, 1, \dots, 1)$, explicit blow-up analyses at finite and infinite boundaries show that \emph{no} critical points escape for $m \ge 4$, whereas at $m = 3$ a local quasi-homogeneous residue $2(1 - m + 2)$ vanishes at the unique double-contact point of each pair of pages along the smooth locus of $\{D = 0\}$, absorbing $\binom{3}{2} = 3$ simple roots in both models ($56 - 3 = 53$ and $66 - 3 = 63$).

Extending this geometric framework to arbitrary fixed left size $r \ge 2$, we establish eventual exact polynomiality of degree $\binom{r}{2}$ for both $\eMLD(K_{r,m})$ and $\MLD(K_{r,m})$.

\begin{theorem}[Eventual exact polynomiality for $K_{r,m}$]
\label{thm:main-krm-poly}
Fix an integer $r \ge 2$, set $k = \binom{r}{2}$, and let $d_r(m)$ denote either $\eMLD(K_{r,m})$ or $\MLD(K_{r,m})$, with corresponding $m$-page complement $\mathcal{U}_{r,m} \subset X \subset \AAf^k$ for generic data (Section~\ref{subsec:fixed-r-poly}).
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item There exist model-dependent integers $\chi_0, \chi_1, \dots, \chi_k \in \ZZ$ with $\chi_k > 0$---namely the Euler characteristics $\chi_j = \chi(X \cap \{L_1 = \dots = L_j = 0\})$ of intersections of $j$ generic conditional-variance pages on $X$, with $\chi_k = \deg Z$ equal to the projective degree of the inverse-coordinate closure $Z \subseteq \PP(W^*)$---such that for every $m \ge 1$,
  \[
    (-1)^k \chi(\mathcal{U}_{r,m}) = P_r(m) := \sum_{j=0}^k (-1)^{k+j} \chi_j \binom{m}{j},
  \]
  a polynomial in $m$ of exact degree $k$ and leading coefficient $\chi_k / k! > 0$.
  \item There exists a finite integer $M_r \ge 1$ (depending only on $r$ and the model) such that $d_r(m) = P_r(m)$ for all $m \ge M_r$. Furthermore, $d_r(m) \le P_r(m)$ whenever $m \ge \dim W$, and for all $m \ge 1$,
  \[
    \MLD(K_{r,m}) \le \bigl(r(m+1) - 1\bigr)^k, \qquad \eMLD(K_{r,m}) \le \bigl(rm + r - 2\bigr)^k.
  \]
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:main-krm-poly} should be contrasted with the polynomiality theorem of Manivel, Micha\l{}ek, Monin, Seynnaeve, and Vodi\v{c}ka \cite[Theorem~1.3]{manivel2024complete}, who showed via Schubert calculus on complete quadrics that the Gaussian ML degree of a \emph{generic} linear concentration subspace of fixed dimension $d$ in $\SSym^n$ is a polynomial in $n$. For $K_{r,m}$ with fixed $r$ and growing $m$, the concentration dimension ($r + m + rm$ in the Gaussian model and $rm$ in the \HR{} model) grows linearly with $m$ rather than staying fixed, and the zero pattern defines a special sparse coordinate subspace rather than a generic subspace. Note also that ``eventual'' in Theorem~\ref{thm:main-krm-poly}(b) is essential: already for $r = 2$ ($k = 1$), $P_2^{\mathrm{HR}}(m) = 2m$ and $P_2^{\mathrm{G}}(m) = 2m + 1$ match the actual degrees for all $m \ge 2$ \cite{GeometryML12,ACGR2026}, whereas at $m = 1$ the tree $K_{2,1}$ has $\eMLD = \MLD = 1 \ne P_2(1)$. While Theorem~\ref{thm:main-k3m} gives all explicit coefficients and the sharp threshold $M_3 = 4$ for $r = 3$, determining the numerical Euler coefficients $\chi_j$ and an effective or minimal threshold $M_r$ for $r \ge 4$ remains open.

We complement Theorem~\ref{thm:main-k3m} with general structural formulas, characteristic-zero projective certification methods, and a systematic census of small graphs.

\begin{theorem}[Structural formulas, small-graph census, and Gaussian corrections]
\label{thm:main-structural-census}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \emph{(One-edge chordal completion.)} Let $G$ be a non-chordal connected graph such that $H = G + uv$ is chordal, and let $\mathcal{B}$ be the set of distinct bags containing $\{u,v\}$ among the maximal cliques of $H$ and the separators of a clique tree of $H$; count each repeated separator only once. Then
  \[
    \MLD(G) = 2|\mathcal{B}| - 1, \qquad \eMLD(G) = 2|\mathcal{B}| - 1 - \mathbf{1}_{\{u,v\} \in \mathcal{B}}.
  \]
  \item \emph{(Degree-two clique blow-up.)} Replacing any vertex of degree $2$ in a connected graph $G$ by a nonempty clique $Q$ fully joined to its two neighbors preserves $\eMLD$.
  \item \emph{(Certified values and corrections to \cite{GeometryML12}.)} All $143$ connected graphs on $n \le 6$ vertices and $737$ of the $853$ connected graphs on $n = 7$ vertices have exact certified pairs $(\eMLD(G), \MLD(G))$. In particular, for $K_{3,3}$ and $K_{3,4}$,
  \[
    (\eMLD(K_{3,3}), \MLD(K_{3,3})) = (53, 63), \qquad (\eMLD(K_{3,4}), \MLD(K_{3,4})) = (122, 141),
  \]
  correcting the Gaussian values $57$ and $131$ listed in \cite[Section~4, p.~250]{GeometryML12}.
\end{enumerate}
\end{theorem}

For $\eMLD(K_{3,4}) = 122$, in addition to Theorem~\ref{thm:main-k3m}, we give in Section~\ref{sec:certificates} an independent algebraic proof of the characteristic-zero upper bound $\eMLD(K_{3,4}) \le 122$ by identifying three pairwise disjoint moving base lines in $\PP^{11}$ inside the projective polar syzygy ideal and comparing its generic Hilbert function against an exact $\FF_{32003}$ Gröbner basis with Hilbert polynomial $3(k+1) + 122$.

In the final part of the paper, we turn from algebraic critical-point complexity to finite-sample estimator existence. Whereas $\eMLD(G)$ and $\MLD(G)$ count all complex critical points of the likelihood equations (and do not measure convex optimization runtime on the strictly concave feasible precision cone), existence of the surrogate MLE is governed by maximum likelihood thresholds; we resolve \cite[Conjecture~5.7]{ACGR2026} along with its weak-threshold counterpart by bridging strict CND matrix completion with the rigidity-theoretic framework of Bernstein, Dewar, Gortler, Nixon, Sitharam, and Theran \cite{bernstein2024maximum}.

\begin{theorem}[Extremal maximum likelihood thresholds]
\label{thm:main-emlt}
Let $G = (V,E)$ be any simple graph on $n \ge 2$ vertices. Allowing variogram dimensionality $m = 0$ (the zero matrix, realized by $n$ coincident points), the strong and weak extremal maximum likelihood thresholds of Definition~\ref{def:emlt} satisfy
\begin{equation}
\label{eq:emlt-shift}
  \eMLT(G) = \MLT(G) - 1, \qquad \weMLT(G) = \wMLT(G) - 1.
\end{equation}
If $m$ is restricted to positive integers $m \ge 1$, then \eqref{eq:emlt-shift} holds for every graph with $E \ne \varnothing$, while for the edgeless graph $\overline{K}_n$ one has $\eMLT(\overline{K}_n) = \weMLT(\overline{K}_n) = \MLT(\overline{K}_n) = \wMLT(\overline{K}_n) = 1$.
\end{theorem}

We establish Theorem~\ref{thm:main-emlt} by two complementary arguments: first via the $E(m)$-principal bundle geometry of exact-rank EDM strata and framework liftability \cite[Theorem~1.16, Propositions~8.2--8.3]{bernstein2024maximum}, and second via direct positive semidefinite stress duality linking zero-row-sum equilibrium stresses to sparse Gaussian concentration kernels. We also prove an exact almost-sure rank formula $\dim \overline{\Gamma} = \min(N - c(\mathcal{J}), n - 1)$ on each positive-probability cell on which the empirical variogram of $N$ threshold-exceedance observations is defined, in terms of the connected components $c(\mathcal{J})$ of the observation co-occurrence graph (Proposition~\ref{prop:empirical-rank}), clarifying the probabilistic meaning of $\eMLT(G)$ on finite samples. Finally, we characterize the elimination ideal $J_{G,r}$ of \cite[Theorem~5.4]{ACGR2026} and resolve the tightness of the elimination criterion.

\begin{theorem}[Elimination ideals and minimal counterexample]
\label{thm:main-elimination}
Let $G = (V,E)$ be a simple graph on $n \ge 2$ vertices, let $\egcr(G) := \gcr(G) - 1$ where $\gcr(G)$ is the Gaussian generic completion rank, and let $J_{G,r} \subseteq \CC[\Gamma_e : e \in E]$ be the centered rank-at-most-$r$ variogram elimination ideal for $0 \le r \le n-1$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item One has $J_{G,r} = 0$ if and only if $G$ is generically rigidity-independent in $\RR^r$, if and only if $r \ge \egcr(G)$.
  \item Always $\eMLT(G) \le \egcr(G)$, with equality whenever $\eMLT(G) \le 2$, $\egcr(G) \le 3$, $n \le 9$, or $|E| \le 24$.
  \item For $G = K_{5,5}$ ($n = 10$, $|E| = 25$), one has $\eMLT(K_{5,5}) = 3 < 4 = \egcr(K_{5,5})$, and $J_{K_{5,5},3} = (\det H)$ is a nonzero principal prime ideal generated by a $4 \times 4$ double-difference determinant. Thus the converse of \cite[Theorem~5.4]{ACGR2026} fails, and $K_{5,5}$ is simultaneously vertex-minimal and edge-minimal for this failure.
\end{enumerate}
\end{theorem}

\subsection*{Organization of the paper}
Section~\ref{sec:prelim} sets up variogram/precision duality, rooted concentration coordinates, likelihood domain subtleties, and generic étale smoothness. Section~\ref{sec:comparison} proves Theorem~\ref{thm:main-comparison} (including the short-circuit precision degeneration for edge contractions and connected induced minors), Corollary~\ref{cor:chordal-emld1}, and the structural reductions of Theorem~\ref{thm:main-structural-census}(a)--(b). Section~\ref{sec:k3m} proves Theorem~\ref{thm:main-k3m} for both extremal and Gaussian $K_{3,m}$ and proves Theorem~\ref{thm:main-krm-poly} for general $K_{r,m}$, with the exhaustive chart-by-chart blow-up verifications for both $K_{3,m}$ models recorded in Appendix~\ref{app:blowup-charts}. Section~\ref{sec:certificates} develops characteristic-zero projective degree certification and the RUR verification contract, gives the independent Hilbert-polynomial proof of $\eMLD(K_{3,4}) \le 122$, and presents the small-graph census and corrections to \cite{GeometryML12} (Theorem~\ref{thm:main-structural-census}(c)), complemented by the $7$-vertex prime tables, $8$-vertex contraction certificates, and reproducibility manifest in Appendix~\ref{app:catalog-manifest}. Section~\ref{sec:thresholds} proves Theorems~\ref{thm:main-emlt} and~\ref{thm:main-elimination}, establishes the empirical sample rank law, and summarizes threshold consequences for prominent graph families.

%======================================================================
\section{Preliminaries: Variograms, Precision Spaces, and Likelihood}
\label{sec:prelim}
%======================================================================

Let $V = \{1,\dots,n\}$ with $n \ge 2$. Write $\SSym^n$ for the space of real (or complex, when complexifying algebraic equations) $n \times n$ symmetric matrices, $\SSym_0^n = \{\Gamma \in \SSym^n : \Gamma_{ii} = 0 \text{ for all } i\}$ for the hollow symmetric subspace, and $\SSym_{\ones}^n = \{\Sigma \in \SSym^n : \Sigma \ones = \zeros\}$ for the centered symmetric subspace, where $\ones = (1,\dots,1)^\top \in \RR^n$. Let $H_n = I_n - \frac{1}{n}\ones\ones^\top$ be the orthogonal projection onto $\ones^\perp$.

\subsection{Variograms, Schoenberg duality, and rooted coordinates}

For $\Sigma \in \SSym^n$ with diagonal vector $d_\Sigma = (\Sigma_{11},\dots,\Sigma_{nn})^\top$ and for $\Gamma \in \SSym_0^n$, define the linear maps
\begin{equation}
\label{eq:gamma-sigma}
  \gamma(\Sigma) = d_\Sigma \ones^\top + \ones d_\Sigma^\top - 2\Sigma \in \SSym_0^n, \qquad
  \sigma(\Gamma) = -\tfrac{1}{2} H_n \Gamma H_n \in \SSym_{\ones}^n.
\end{equation}
Direct expansion yields $\sigma(\gamma(\Sigma)) = H_n \Sigma H_n$ for all $\Sigma \in \SSym^n$ and $\gamma(\sigma(\Gamma)) = \Gamma$ for all $\Gamma \in \SSym_0^n$, so $\sigma : \SSym_0^n \xrightarrow{\sim} \SSym_{\ones}^n$ is a linear isomorphism with inverse $\gamma|_{\SSym_{\ones}^n}$. Given a point configuration $P = [p_1,\dots,p_n]^\top \in \RR^{n \times m}$ with rows $p_i^\top \in \RR^m$, its squared Euclidean distance matrix is $\Phi_m(P) := \gamma(P P^\top)$, with entries $\Phi_m(P)_{ij} = \|p_i - p_j\|^2$. For every $x \in \ones^\perp$,
\begin{equation}
\label{eq:schoenberg-quad}
  x^\top \Phi_m(P) x = -2 \|P^\top x\|^2.
\end{equation}
Consequently, $\Gamma \in \SSym_0^n$ is conditionally negative semidefinite ($x^\top \Gamma x \le 0$ on $\ones^\perp$) if and only if $\sigma(\Gamma) \succeq 0$, i.e., $\Gamma$ is a Euclidean distance matrix; its \emph{variogram dimensionality} is
\[
  \dim(\Gamma) := \rk \sigma(\Gamma) = \rk(H_n P) \in \{0,1,\dots,n-1\},
\]
the dimension of the affine hull of any realizing point configuration $p_1,\dots,p_n$. The open cone of \emph{strictly CND} matrices is
\[
  \mathcal{C}^n := \{\Gamma \in \SSym_0^n : x^\top \Gamma x < 0 \text{ for all } x \in \ones^\perp \setminus \{\zeros\}\}
  = \{\Gamma \in \SSym_0^n : \rk \sigma(\Gamma) = n - 1,\ \sigma(\Gamma) \succeq 0\},
\]
corresponding to $n$-point configurations spanning $\RR^{n-1}$ affinely.

Working in rooted coordinates eliminates the null vector $\ones$ cleanly over any field of characteristic zero. Fix a root vertex $r \in V$ (by default $r = n$), set $I = V \setminus \{r\}$, and order the vertices as $(I,r)$ in block matrices. Define the linear bijection $\varphi_r : \SSym_0^n \xrightarrow{\sim} \SSym^{n-1}$ by
\begin{equation}
\label{eq:rooted-map}
  B_{ij} = \varphi_r(\Gamma)_{ij} := \tfrac{1}{2}(\Gamma_{ir} + \Gamma_{jr} - \Gamma_{ij}) \qquad (i,j \in I),
\end{equation}
with inverse $\Gamma_{ir} = B_{ii}$ and $\Gamma_{ij} = B_{ii} + B_{jj} - 2B_{ij}$ ($i,j \in I$). For any $x \in \ones^\perp$, substituting $x_r = -\sum_{i \in I} x_i$ gives $x^\top \Gamma x = -2 x_I^\top B x_I$, so $\Gamma \in \mathcal{C}^n$ if and only if $B \succ 0$. Moreover, the Cayley--Menger matrix
\[
  \CM(\Gamma) := \begin{pmatrix} -\frac{1}{2}\Gamma & \ones \\ \ones^\top & 0 \end{pmatrix}
\]
satisfies $\det \CM(\Gamma) = -\det B = -\det \varphi_r(\Gamma)$ by subtracting row and column $r$ from rows and columns $I$, so $\det \varphi_r(\Gamma)$ is independent of the choice of root $r \in V$.

On the open locus $\{\det B \ne 0\}$, set $K = B^{-1} \in \SSym^{n-1}$ and let $U = \begin{pmatrix} I_{n-1} \\ -\ones^\top \end{pmatrix} \in \RR^{n \times (n-1)}$. Then
\begin{equation}
\label{eq:fiedler-precision}
  \Theta := U K U^\top = \begin{pmatrix} K & -K\ones \\ -\ones^\top K & \ones^\top K \ones \end{pmatrix}
\end{equation}
is the \HR{} precision matrix: it is the unique matrix in $\SSym_{\ones}^n$ satisfying $\Theta \sigma(\Gamma) = H_n$ (equivalently, $\Theta = \sigma(\Gamma)^+$, the Moore--Penrose pseudoinverse on $\ones^\perp$), and its pseudo-determinant (product of the $n-1$ eigenvalues on $\ones^\perp$) equals $n \det K = n (\det B)^{-1}$ \cite{devriendt2020effective,HES2022}.

\subsection{Surrogate likelihood, connectedness, and generic étale fibers}

Let $G = (V,E)$ be a simple graph on $n \ge 2$ vertices. Denote the set of non-edges by $\overline{E} = \binom{V}{2} \setminus E$ and $q = |\overline{E}|$. On the parameter cone $\mathcal{P}_G^{\ones} := \{\Theta \in \SSym_{\ones}^n : \Theta|_{\ones^\perp} \succ 0,\ \Theta_{ij} = 0 \text{ for all } ij \in \overline E\}$, the \HR{} surrogate log-likelihood for an empirical variogram $\overline{\Gamma} \in \SSym_0^n$ is (up to additive constants) \cite{HES2022,ACGR2026}
\begin{equation}
\label{eq:surrogate-ll}
  \ell(\Theta; \overline{\Gamma}) := \log \det\nolimits^*(\Theta) + \tfrac{1}{2} \tr(\overline{\Gamma} \Theta)
  = \log \det K + \log n + \sum_{ij \in E} \overline{\Gamma}_{ij} \Theta_{ij},
\end{equation}
where $\det^*(\Theta) = n \det K$ is the product of the $n-1$ positive eigenvalues of $\Theta$ on $\ones^\perp$.

\begin{remark}[Connectedness and optimization domain]
\label{rem:domain-connectedness}
Two structural subtleties separate the statistical optimization problem \eqref{eq:surrogate-ll} from raw matrix completion:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item \emph{Connectedness.} Every zero-row-sum symmetric matrix $\Theta$ supported on $G$ annihilates the indicator vector of each connected component of $G$, hence has rank at most $n - c(G)$, where $c(G)$ is the number of connected components. Thus $\mathcal{P}_G^{\ones}$ is nonempty if and only if $G$ is connected \cite[Section~4]{HES2022}. When $G$ is connected, $\ell(\Theta;\overline{\Gamma})$ attains a unique maximizer in $\mathcal{P}_G^{\ones}$ exactly when $\pi_E(\overline{\Gamma})$ admits a strictly CND completion. Indeed, a strictly feasible extension gives the same objective by \eqref{eq:surrogate-ll}; its graph-compatible completion is the maximizer by \cite[Propositions~4.6 and~5.1]{HES2022}. Conversely the score equations at an interior maximum give the required edge values. By contrast, if $G$ is disconnected, $\pi_E(\overline{\Gamma})$ can still admit a strictly CND completion (namely, if and only if each connected component admits one; see Section~\ref{sec:thresholds}), even though $\mathcal{P}_G^{\ones} = \varnothing$.
  \item \emph{Boundary of $\mathcal{P}_G^{\ones}$.} In \eqref{eq:surrogate-ll}, $\log\det^*(\Theta)$ is evaluated on the open full-rank domain $\Theta|_{\ones^\perp} \succ 0$ (or extended by $-\infty$ on the boundary), since extending it by the logarithm of the product of the surviving eigenvalues changes the maximization problem. Indeed, on the $3$-vertex path $P_3$ with edges $\{12, 23\}$ and strictly feasible data $\overline{\Gamma}_{12}=1, \overline{\Gamma}_{23}=2$ (completed by $\overline{\Gamma}_{13}=3$), writing $\Theta$ with positive edge weights $u,v > 0$ gives nonzero-eigenvalue product $3uv$ and interior maximum $\max_{u,v>0}(\log(3uv) - u - 2v) = \log(3/2) - 2 \approx -1.595$ at $(u,v)=(1,1/2)$, whereas on the rank-$1$ boundary $(u,v)=(1,0)$ the single nonzero eigenvalue is $2$, yielding $\log 2 - 1 \approx -0.307 > \log(3/2) - 2$. Moreover, differentiating $\Theta(w) = \sum_{ij \in E} w_{ij}(e_i - e_j)(e_i - e_j)^\top$ with respect to $w_{ij}$ gives $\partial_{w_{ij}}\ell(\Theta(w);\overline{\Gamma}) = \Gamma_{ij}(\Theta) - \overline{\Gamma}_{ij}$.
\end{enumerate}
\end{remark}

Assume now that $G$ is connected and pass to complexified coordinates to define the algebraic degree. Fix root $r = n$. For each edge $e = ij \in E$, let $b_e = e_i - e_j \in \RR^{n-1}$ with the convention $e_n = \zeros$, and set $A_e = b_e b_e^\top \in \SSym^{n-1}$. By \eqref{eq:fiedler-precision}, the off-diagonal entry $\Theta_{ij}$ equals $-w_{ij}$, so $\{A_e : e \in E\}$ is linearly independent. The complexified deleted-root precision space and its invertible locus are
\[
  \mathcal{L}_G := \left\{K(w) = \sum_{e \in E} w_e A_e : w \in \CC^E\right\} \subseteq \SSym^{n-1}(\CC), \qquad
  \mathcal{U}_G := \{K \in \mathcal{L}_G : \det K \ne 0\}.
\]
The edge variogram map $\pi_G : \mathcal{U}_G \to \CC^E$ sends $K \mapsto (\tr(A_e K^{-1}))_{e \in E} = (\partial_{w_e} \log \det K)_{e \in E}$.

\begin{definition}[Extremal and Gaussian ML degrees]
\label{def:emld}
For a connected graph $G$, the \emph{extremal maximum likelihood degree} $\eMLD(G)$ is the cardinality of the fiber $\pi_G^{-1}(\overline{\gamma})$ for generic edge data $\overline{\gamma} \in \CC^E$. Equivalently, writing $B(x;\overline{\gamma}) = \varphi_n(\Gamma(x;\overline{\gamma}))$ where $x = (\Gamma_f)_{f \in \overline{E}} \in \CC^{\overline{E}}$ are the missing-edge variables, $\eMLD(G)$ is the number of points $x \in \CC^{\overline{E}}$ satisfying $\det B(x;\overline{\gamma}) \ne 0$ and $\partial_{x_f} \det B(x;\overline{\gamma}) = 0$ for all $f \in \overline{E}$. Similarly, $\MLD(G)$ is the generic fiber cardinality of the Gaussian covariance selection map $\Sigma^{-1} \mapsto (\Sigma_{ii}, \Sigma_e)_{i \in V, e \in E}$ on $\{\Theta \in \SSym^n(\CC) : \det \Theta \ne 0,\ \Theta_f = 0 \text{ for } f \in \overline{E}\}$.
\end{definition}

\begin{proposition}[Generic smoothness, étale fibers, and minor avoidance]
\label{prop:generic-etale}
Let $G = (V,E)$ be a connected simple graph on $n \ge 2$ vertices.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item The open subvariety $\mathcal{U}_G \subseteq \mathcal{L}_G \cong \AAf^{|E|}$ is nonempty, irreducible, and smooth, and $\pi_G : \mathcal{U}_G \to \AAf^{|E|}$ is dominant and generically finite étale of degree $\eMLD(G) \ge 1$.
  \item Given finitely many polynomials $h_1,\dots,h_s \in \CC[B]$ that do not vanish identically on $\mathcal{U}_G$ (via $B = K^{-1}$), there exists a nonempty Zariski open subset $\Omega \subseteq \AAf^{|E|}$ over which $\pi_G$ is finite étale and $h_k(K^{-1}) \ne 0$ at \emph{every} point $K \in \pi_G^{-1}(\overline{\gamma})$ for all $\overline{\gamma} \in \Omega$ and $1 \le k \le s$.
  \item In dual missing-edge coordinates $x \in \CC^{\overline{E}}$ on $\{\det B \ne 0\}$, one has $\partial_{\Gamma_{ij}} \log \det B = -\Theta_{ij}$ for all $1 \le i < j \le n$. For every $\overline{\gamma} \in \Omega$, the system $\partial_x \det B(x;\overline{\gamma}) = \zeros$ on $\{\det B \ne 0\}$ consists of $\eMLD(G)$ distinct simple roots, at each of which the $q \times q$ Hessian $\partial_x^2 \det B$ (and $\partial_x^2 \log \det B$) is nonsingular.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Since $G$ is connected, assigning $w_e = 1$ for all $e \in E$ produces a positive definite deleted-root Laplacian $K_0 \succ 0$, so $\mathcal{U}_G \ne \varnothing$ is a Zariski open subset of $\AAf^{|E|}$. At $K_0 \succ 0$, the differential $d\pi_G|_{K_0}$ in the basis $\{A_e : e \in E\}$ has matrix
\[
  -\bigl(\tr(K_0^{-1} A_e K_0^{-1} A_f)\bigr)_{e,f \in E}
  = -\bigl(\langle K_0^{-1/2} A_e K_0^{-1/2},\, K_0^{-1/2} A_f K_0^{-1/2}\rangle_{\mathrm{Frob}}\bigr)_{e,f \in E},
\]
the negative Frobenius Gram matrix of linearly independent real symmetric matrices, hence is nonsingular. Since $\dim \mathcal{U}_G = \dim \AAf^{|E|} = |E|$ and we are in characteristic zero, $\pi_G$ is dominant, separable, and generically finite; restricting to the complement of the closure of the non-finite and branch loci yields a nonempty Zariski open set over which $\pi_G$ is finite étale.

(b) For each $h_k \not\equiv 0$ on the irreducible variety $\mathcal{U}_G$, the closed subvariety $Z_k = \{K \in \mathcal{U}_G : h_k(K^{-1}) = 0\}$ has dimension $\le |E| - 1$, so $\overline{\pi_G(Z_k)} \subsetneq \AAf^{|E|}$. Removing $\bigcup_{k=1}^s \overline{\pi_G(Z_k)}$ from the étale locus gives $\Omega$.

(c) For $i < j < n$, $\partial_{\Gamma_{ij}} B = -\frac{1}{2}(e_i e_j^\top + e_j e_i^\top)$ gives $\partial_{\Gamma_{ij}}\log\det B = -K_{ij} = -\Theta_{ij}$; for $j = n$, $\partial_{\Gamma_{in}} B$ has $\frac{1}{2}$ in row $i$ and column $i$ (with $1$ at $(i,i)$), giving $\partial_{\Gamma_{in}}\log\det B = (K\ones)_i = -\Theta_{in}$. Since $\Gamma \leftrightarrow B \leftrightarrow K = B^{-1}$ is a biregular isomorphism on $\{\det B \ne 0\}$ sending the $q$ equations $\partial_x \log\det B = \zeros$ to the $q$ independent linear equations defining $\mathcal{L}_G$, the scheme $\{\det B \ne 0,\ \partial_x \det B = \zeros\} \subseteq \AAf^E \times \AAf^{\overline{E}}$ is isomorphic over $\AAf^E$ to $\mathcal{U}_G$. Étale projection over $\overline{\gamma} \in \Omega$ is equivalent to invertibility of the $q \times q$ Jacobian $\partial_x(\partial_x \det B) = \partial_x^2 \det B = (\det B)\,\partial_x^2 \log \det B$ at each root.
\end{proof}

Notice that the real open set $\pi_E(\mathcal{C}^n) \subseteq \RR^E$ is Zariski dense in $\CC^E$, so generic statistical data in $\pi_E(\mathcal{C}^n)$ automatically lie in $\Omega \cap \RR^E$.

The same argument applies to the Gaussian sparse concentration space: using the linearly independent directions $E_{ii}$ ($i \in V$) and $E_{ij}+E_{ji}$ ($ij \in E$) and differentiating $\log\det K$ at a positive definite matrix in that space, its Hessian is again the negative Frobenius Gram matrix as in the proof of~(a), so the map to prescribed diagonal and edge entries (with the edge scores scaled by $2$) is dominant and generically finite étale. Thus generic Gaussian fibers also avoid any finite list of proper minor-zero loci, and the Hessian in the missing covariance entries is nonsingular at every generic solution.

%======================================================================
\section{Gaussian Comparison, Induced Minors, and Structural Reductions}
\label{sec:comparison}
%======================================================================

We now prove Theorem~\ref{thm:main-comparison}, Corollary~\ref{cor:chordal-emld1}, and the structural reductions of Theorem~\ref{thm:main-structural-census}(a)--(b).

\subsection{Gaussian comparison and connected induced-subgraph monotonicity}

\begin{proof}[Proof of Theorem~\ref{thm:main-comparison}\textup{(a)--(b)}]
(a) Fix generic edge squared distances $\overline{\gamma} \in \Omega \subseteq \CC^E$ as in Proposition~\ref{prop:generic-etale}, so the HR system $\partial_x \det B(x;\overline{\gamma}) = \zeros$ has $d = \eMLD(G)$ distinct simple roots $x^{(1)},\dots,x^{(d)} \in \CC^{\overline{E}}$ with $\det B(x^{(s)};\overline{\gamma}) \ne 0$ and $\partial_x^2 \det B(x^{(s)};\overline{\gamma})$ invertible. If $\overline{E} = \varnothing$ ($G = K_n$), both degrees equal $1$. Assume $q = |\overline{E}| \ge 1$.

Introduce a complex parameter $t \in \CC$ and consider the $n \times n$ symmetric matrix
\begin{equation}
\label{eq:rank1-degeneration}
  S_t(x) := \ones\ones^\top - \frac{t}{2}\Gamma(x;\overline{\gamma}).
\end{equation}
Subtracting row $n$ from rows $1,\dots,n-1$ and column $n$ from columns $1,\dots,n-1$ is a unimodular congruence transforming $S_t(x)$ into
\[
  \begin{pmatrix} t B(x;\overline{\gamma}) & -\frac{t}{2} g(x;\overline{\gamma}) \\ -\frac{t}{2} g(x;\overline{\gamma})^\top & 1 \end{pmatrix}, \qquad g_i := \Gamma_{in} \ (1 \le i \le n-1).
\]
Alternatively, expanding $\det(\ones\ones^\top + t A)$ for $A = -\frac{1}{2}\Gamma$ by multilinearity and $\det \CM(\Gamma) = -\det B$ yields the exact polynomial identity in $t$ and $x$:
\begin{equation}
\label{eq:det-St-identity}
  \det S_t(x) = t^{n-1} F_t(x), \qquad
  F_t(x) := \det B(x;\overline{\gamma}) + t \det\bigl(-\tfrac{1}{2}\Gamma(x;\overline{\gamma})\bigr).
\end{equation}

At $t = 0$, $F_0(x) = \det B(x;\overline{\gamma})$, so each $x^{(s)}$ ($1 \le s \le d$) satisfies $\partial_x F_0(x^{(s)}) = \zeros$, $F_0(x^{(s)}) \ne 0$, and $\det \partial_x^2 F_0(x^{(s)}) \ne 0$. By the holomorphic implicit function theorem, there exist $\delta > 0$, pairwise disjoint open balls $V_s \subset \CC^{\overline{E}}$ around $x^{(s)}$, and analytic maps $x^{(s)}(t) \in V_s$ for $|t| < \delta$ such that $\partial_x F_t(x^{(s)}(t)) = \zeros$, $F_t(x^{(s)}(t)) \ne 0$, and $\det \partial_x^2 F_t(x^{(s)}(t)) \ne 0$.

Fix a single nonzero $t_0 \in \CC^*$ with $0 < |t_0| < \delta$. For $t_0 \ne 0$, the affine change of variables $\Sigma_{ij} = 1 - \frac{t_0}{2}\Gamma_{ij}$ ($f = ij \in \overline{E}$) is invertible, $\det S_{t_0}(x^{(s)}(t_0)) = t_0^{n-1} F_{t_0}(x^{(s)}(t_0)) \ne 0$, and
\[
  \partial_{x_{ij}} F_{t_0} = 0 \iff \partial_{\Sigma_{ij}} \det S_{t_0} = 0 \iff \bigl(S_{t_0}^{-1}\bigr)_{ij} = 0 \qquad (ij \in \overline{E}).
\]
Thus $S^{(s)} := S_{t_0}(x^{(s)}(t_0))$ ($1 \le s \le d$) are $d$ distinct, nonsingular, non-degenerate solutions to the Gaussian likelihood equations for the specific Gaussian data $(\Sigma_{ii} = 1,\ \Sigma_e = 1 - \frac{t_0}{2}\overline{\gamma}_e)_{i \in V, e \in E}$, each with invertible $q \times q$ Gaussian Hessian. Applying the implicit function theorem once more—now perturbing \emph{all} $|V| + |E|$ prescribed Gaussian diagonal and edge covariance parameters simultaneously in an open ball $W \subset \CC^{V \sqcup E}$ around this datum—all $d$ simple Gaussian critical points persist and remain distinct across $W$. Because any nonempty Euclidean open set $W \subset \CC^{V \sqcup E}$ intersects the nonempty Zariski open locus defining $\MLD(G)$, we conclude $\eMLD(G) \le \MLD(G)$. Equality for cones $G = G_0 * \{v\}$ is proved in Proposition~\ref{prop:cone-wheel} below.

(b) Any proper connected induced subgraph $H \subsetneq G$ can be reached by a chain of connected induced subgraphs $H = H_0 \subset H_1 \subset \dots \subset H_k = G$ adding one vertex at a time (at each step, some vertex in $V(G)\setminus V(H_j)$ has a neighbor in $H_j$ since $G$ is connected). The singleton case follows from $\eMLD(K_1)=\MLD(K_1)=1$ and Proposition~\ref{prop:generic-etale}(a). For $|V(H)|\ge2$ it suffices by induction to consider $V(G) = V(H) \sqcup \{v\}$ with $N := N_G(v) \subseteq V(H)$ nonempty.

In Gaussian precision coordinates write $\pi_H=\nabla_\kappa\log\det M$, with entries $\Sigma_{ii}$ and $2\Sigma_{ij}$. For $\MLD(H) \le \MLD(G)$ (see also \cite[Corollary~3.2]{amendola2024maximum}), choose generic prescribed diagonal and edge covariances on $H$ so that the Gaussian score map on $H$ is finite étale over this datum and every root $M^{(s)}$ ($1 \le s \le \MLD(H)$) has invertible principal submatrix $\bigl((M^{(s)})^{-1}\bigr)_{NN}$ (by the Gaussian analogue of Proposition~\ref{prop:generic-etale}(b)). Extend each $M^{(s)}$ to a $G$-supported concentration matrix $K^{(s)} = \diag(M^{(s)}, b)$ with $b \in \CC^*$, prescribing on $G$ the old covariances on $H$, $\Sigma_{vv} = 1/b$, and $\Sigma_{iv} = 0$ for all $i \in N$. Then $K^{(s)}$ solves the Gaussian score equations on $G$, and at $K^{(s)}$ the log-determinant Hessian in $(K_H,\, K_{vv},\, (K_{iv})_{i \in N})$ is block diagonal with blocks $d\pi_H|_{M^{(s)}}$, $-b^{-2}$, and $-2\bigl((M^{(s)})^{-1}\bigr)_{NN}/b$, hence nonsingular. Perturbing all prescribed variances and edge covariances of $G$ into its generic open set yields $\MLD(H) \le \MLD(G)$.

For the extremal inequality $\eMLD(H) \le \eMLD(G)$, choose a root $r \in N$, and write $J = N \setminus \{r\}$ and $O = V(H) \setminus N$. Let $B(x) = \varphi_r(\Gamma_H(x;\overline{\gamma}_H))$ for $H$'s missing-edge variables $x$. On $\mathcal{U}_H$, both $\det B$ and the principal minor $\det B_{JJ}$ (taking $\det B_{\varnothing\varnothing} = 1$) are positive at positive definite Laplacians, hence not identically zero. By Proposition~\ref{prop:generic-etale}(b), choose generic edge data $\overline{\gamma}_H$ for $H$ so that all $d = \eMLD(H)$ roots $x^{(1)},\dots,x^{(d)}$ satisfy $\det B \ne 0$, $\det B_{JJ} \ne 0$, and $\partial_x^2 \det B$ nonsingular.

Assign edge data incident to $v$ in $G$ of the form $\Gamma_{iv} = T + a_i$ for $i \in N$, with fixed $a_i \in \CC$ and a large parameter $T \in \CC^*$. Rooted at $r$, the $(|V(H)|) \times (|V(H)|)$ matrix $B_G = \varphi_r(\Gamma_G)$ has block form
\[
  B_G(x, b_O; T) = \begin{pmatrix} B(x) & b \\ b^\top & T + a_r \end{pmatrix}, \qquad
  b_i = \tfrac{1}{2}(\Gamma_{ir} + a_r - a_i) \text{ for } i \in J,
\]
where $b_O = (b_i)_{i \in O} \in \CC^O$ is linked to the new missing-edge variables $(\Gamma_{iv})_{i \in O}$ by the invertible affine transformation $b_i = \frac{1}{2}(\Gamma_{ir}(x) + T + a_r - \Gamma_{iv})$ fixing $x$. Taking the Schur complement of $B(x)$ gives $\det B_G = \det B(x)\cdot(T + a_r - b^\top B(x)^{-1} b)$. Differentiation with respect to $b_O$ yields $-2(\det B)(B^{-1} b)_O = \zeros$. Since $\det\bigl((B^{-1})_{OO}\bigr) = \det B_{JJ} / \det B \ne 0$ by Jacobi's complementary minor identity, $(B^{-1} b)_O = \zeros$ has the unique solution $b = B_{:,J} B_{JJ}^{-1} b_J$, under which the reduced determinant becomes
\[
  \det B_G\big|_{(B^{-1}b)_O=\zeros} = \det B(x)\bigl(T + a_r - b_J(x)^\top B_{JJ}(x)^{-1} b_J(x)\bigr).
\]
Dividing by $T$ and setting $s = 1/T$, we obtain the family
\[
  \widetilde{F}_s(x) := \det B(x)\Bigl(1 + s\bigl(a_r - b_J(x)^\top B_{JJ}(x)^{-1} b_J(x)\bigr)\Bigr),
\]
which is holomorphic near $(s,x) = (0, x^{(k)})$ with $\widetilde{F}_0(x) = \det B(x)$. First apply the implicit function theorem to the reduced score $\partial_x\widetilde F_s$ at $(0,x^{(k)})$. At a common sufficiently small $s_0\ne0$, these $d$ branches are distinct, their reduced Hessians are invertible, and $\widetilde F_{s_0}$ is nonzero. Reconstruct $b_O$ by the unique solution above. At each reconstructed point the $(b_O,b_O)$ block of the Hessian of $s_0\det B_G$ is $-2s_0(\det B)(B^{-1})_{OO}$, which is invertible. Its Schur complement is the reduced Hessian by the chain rule. Thus the full determinant is nonzero and its full missing-edge score has a simple zero there. The empty block is allowed when $O=\varnothing$. Perturbing all edge data of $G$ into its generic open set now gives $\eMLD(H)\le\eMLD(G)$.
\end{proof}

\subsection{Short-circuit precision degeneration: edge contractions and induced minors}
\label{subsec:contraction}

We now prove Theorem~\ref{thm:main-comparison}(c) by constructing a short-circuit degeneration in precision space along any contracted edge $e = uv \in E(G)$.

\begin{proof}[Proof of Theorem~\ref{thm:main-comparison}\textup{(c)}]
If $|V(G)| = 2$, then $G = K_2$ and $G/e = K_1$, so both degrees equal $1$. Assume henceforth that $|V(G)| \ge 3$, let $e = uv \in E(G)$, and let $H = G/e$ with merged vertex $w_*$. Partition $V(G) \setminus \{u,v\} = V(H) \setminus \{w_*\}$ into the common neighbors $C := N_G(u) \cap N_G(v)$, the private neighbors $A := N_G(u) \setminus (C \cup \{v\})$ and $D := N_G(v) \setminus (C \cup \{u\})$, and the remaining vertices $O$. Denote the precision parameters of $H$ by $\kappa$, its concentration matrix by $M = M(\kappa)$, and its inverse by $W = M(\kappa)^{-1}$.

\smallskip\noindent\emph{Step 1: Short-circuit parameterizations in both models.}
For $\varepsilon \in \CC^*$, we define an invertible linear change of precision parameters $L_\varepsilon$ from $(\kappa, \tau, \eta)$ to the precision parameters of $G$:
\begin{itemize}[leftmargin=1.8em]\sloppy
  \item \emph{\HR{} model:} Write $\theta_{ij}=w_{ij}=-\Theta_{ij}$ for edge weights. Root $G$ at $v$ and $H$ at $w_*$, so $M(\kappa)$ is indexed by $V(G) \setminus \{u,v\}$ and $\eta = (\eta_k)_{k \in J}$ is indexed by $J := C$. Set
  \[
    \theta_{uv} = \frac{\tau}{\varepsilon}, \qquad (\theta_{uk}, \theta_{vk}) = (\eta_k, \kappa_{w_* k} - \eta_k) \quad (k \in C),
  \]
  $\theta_{ui} = \kappa_{w_* i}$ ($i \in A$), $\theta_{vj} = \kappa_{w_* j}$ ($j \in D$), and leave all edges inside $V(G) \setminus \{u,v\}$ unchanged (giving $1 + |C| + |E(H)| = |E(G)|$ parameters). Ordering vertices as $(u, V(G) \setminus \{u,v\})$, each $k \in C$ receives diagonal weight $\eta_k + (\kappa_{w_* k} - \eta_k) = \kappa_{w_* k}$, so the deleted-root concentration matrix of $G$ is
  \[
    K_G = \begin{pmatrix} \tau/\varepsilon + d & -h^\top \\ -h & M(\kappa) \end{pmatrix}, \qquad
    h := \sum_{i \in A} \kappa_{w_* i} e_i + \sum_{k \in C} \eta_k e_k, \quad
    d := \sum_{i \in A} \kappa_{w_* i} + \sum_{k \in C} \eta_k.
  \]
  Given target edge variogram data $\beta = \gamma^0 \in \CC^{E(H)}$, $c \in \CC^*$, and $\mu \in \CC^C$, prescribe on $G$: $\gamma_{uv} = \varepsilon c$, $\gamma_{vk} = \gamma^0_{w_* k}$ and $\gamma_{uk} = \gamma^0_{w_* k} + \varepsilon \mu_k$ ($k \in C$), and $\gamma_f = \gamma^0_{\bar f}$ on all other edges, so that $\sum_{f \in E(G)} \theta_f \gamma_f = \langle \beta, \kappa\rangle + c\tau + \varepsilon \mu^\top \eta$.
  \item \emph{Gaussian model:} Here $M(\kappa)$ is indexed by $V(H) = \{w_*\} \cup (V(G) \setminus \{u,v\})$, and $\eta = (\eta_0, (\eta_k)_{k \in C})$ is indexed by $J := \{w_*\} \cup C$ (identifying index $0$ with $w_*$). Set
  \[
    K_{uu} = \frac{\tau}{\varepsilon}, \qquad K_{uv} = \eta_0 - \frac{\tau}{\varepsilon}, \qquad
    K_{vv} = \kappa_{w_* w_*} - 2\eta_0 + \frac{\tau}{\varepsilon},
  \]
  $(K_{uk}, K_{vk}) = (\eta_k, \kappa_{w_* k} - \eta_k)$ ($k \in C$), $K_{ui} = \kappa_{w_* i}$ ($i \in A$), $K_{vj} = \kappa_{w_* j}$ ($j \in D$), and keep all other entries unchanged. Since $\eta_0 = K_{uu} + K_{uv}$ and $\kappa_{w_* w_*} = K_{uu} + 2K_{uv} + K_{vv}$, $L_\varepsilon$ is invertible for $\varepsilon \ne 0$. Ordering vertices as $(u, v, \dots)$ and adding row $u$ to row $v$ and column $u$ to column $v$ is a unimodular congruence transforming $K_G$ into
  \[
    \widetilde{K}_G = \begin{pmatrix} \tau/\varepsilon & h^\top \\ h & M(\kappa) \end{pmatrix}, \qquad
    h := \eta_0 e_{w_*} + \sum_{k \in C} \eta_k e_k + \sum_{i \in A} \kappa_{w_* i} e_i
  \]
  (note that for $i \in A$, $\kappa_{w_* i}$ appears in both $h$ and row/column $w_*$ of $M(\kappa)$; this dependence is retained when differentiating with respect to $\kappa$). Given a contracted partial covariance $S^0$ on $H$ (with gradient target $\beta$ having entries $S^0_{ii}$ and $2 S^0_{ij}$), $c \in \CC^*$, and $\mu = (\mu_0, (\mu_k)_{k \in C}) \in \CC^J$, prescribe on $G$:
  \[
    \begin{aligned}
      S_{vv} &= S^0_{w_* w_*}, & S_{uv} &= S^0_{w_* w_*} + \tfrac{1}{2}\varepsilon\mu_0, & S_{uu} &= S^0_{w_* w_*} + \varepsilon(c + \mu_0), \\
      S_{vk} &= S^0_{w_* k},   & S_{uk} &= S^0_{w_* k} + \tfrac{1}{2}\varepsilon\mu_k \quad (k \in C), & &
    \end{aligned}
  \]
  and inherit $S^0$ on all other diagonals and edges. Then $\tr(S K_G) = \langle \beta, \kappa\rangle + c\tau + \varepsilon \mu^\top \eta$.
\end{itemize}

\smallskip\noindent\emph{Step 2: Exact Schur elimination and block-triangular Jacobian.}
Let $E_J$ embed $\CC^J$ into the ambient index space of $M$, so $h = a(\kappa) + E_J \eta$ with $a(\kappa) = \sum_{i \in A} \kappa_{w_* i} e_i$, and set $\ell = \ones_J$ (\HR{}) or $d = 0, \ell = \zeros$ (Gaussian), so $\partial_\eta d = \ell$ in both models. Taking the Schur complement of $M(\kappa)$ yields the exact polynomial identity (linear in $\varepsilon$):
\begin{equation}
\label{eq:contraction-schur}
  \Psi(\kappa, \tau, \eta; \varepsilon) := \varepsilon \det K_G = \det M(\kappa)\,\bigl(\tau + \varepsilon q(\kappa,\eta)\bigr), \qquad
  q(\kappa,\eta) := d - h^\top W h.
\end{equation}
On $\{\det M \ne 0,\ \tau + \varepsilon q \ne 0\}$, differentiating $\log \Psi$ at fixed $\varepsilon \ne 0$ (rescaling the $\eta$-score by $\varepsilon^{-1}$) gives a system extending holomorphically across $\varepsilon = 0$:
\begin{equation}
\label{eq:contraction-system}
  \pi_H(\kappa) + \frac{\varepsilon\,\partial_\kappa q}{\tau + \varepsilon q} = \beta, \qquad
  \frac{1}{\tau + \varepsilon q} = c, \qquad
  \frac{\ell - 2 E_J^\top W h}{\tau + \varepsilon q} = \mu.
\end{equation}
By Proposition~\ref{prop:generic-etale}(b) (and its Gaussian counterpart), choose generic data $\beta$ on $H$ so that $\pi_H^{-1}(\beta)$ consists of $d_H$ distinct simple roots $\kappa^{(1)}, \dots, \kappa^{(d_H)}$ at every one of which $\det M \ne 0$ and the principal minor $\det W_{JJ} \ne 0$. Near each $\kappa^{(s)}$, the second and third equations of \eqref{eq:contraction-system} solve explicitly for $(\eta, \tau)$ for every $\varepsilon$:
\[
  \eta(\kappa) = W_{JJ}^{-1}\Bigl[\tfrac{1}{2}(\ell - \mu/c) - (Wa)_J\Bigr], \qquad
  \tau(\kappa, \varepsilon) = c^{-1} - \varepsilon\,q\bigl(\kappa, \eta(\kappa)\bigr).
\]
Equivalently, prior to elimination, writing $M_i = \partial_{\kappa_i} M$, $a_i = \partial_{\kappa_i} a$, and $q_\eta = \ell - 2 E_J^\top W h$, the full Jacobian of \eqref{eq:contraction-system} in order $(\kappa, \tau, \eta)$ at $\varepsilon = 0$ is block lower-triangular:
\begin{equation}
\label{eq:contraction-jacobian}
  \begin{pmatrix}
    d\pi_H & 0 & 0 \\
    0 & -\tau^{-2} & 0 \\
    \bigl[2 E_J^\top (W M_i W h - W a_i)/\tau\bigr]_i & -q_\eta / \tau^2 & -2 W_{JJ}/\tau
  \end{pmatrix},
\end{equation}
whose determinant at $\tau = c^{-1}$ equals $\det(d\pi_H)\,(-c^2)(-2c)^{|J|}\det W_{JJ} \ne 0$ at each base root $\kappa^{(s)}$ with $(\tau, \eta) = (c^{-1}, \eta(\kappa^{(s)}))$. By the holomorphic implicit function theorem, all $d_H$ simple roots continue analytically in pairwise disjoint neighborhoods to a common small $\varepsilon_0 \ne 0$ with $\det K_G \ne 0$ and invertible rescaled Jacobian. At fixed $\varepsilon_0 \ne 0$, undoing the $\varepsilon_0^{-1}$ row scaling on $\eta$ and applying $L_{\varepsilon_0}$ transforms the Jacobian by invertible factors ($L_{\varepsilon_0}^\top d\pi_G L_{\varepsilon_0}$), yielding $d_H$ distinct simple solutions of the unscaled likelihood equations on $G$. Perturbing all prescribed edge variograms (or all prescribed Gaussian variances and edge covariances) of $G$ simultaneously into the generic Zariski open locus proves $\eMLD(G/e) \le \eMLD(G)$ and $\MLD(G/e) \le \MLD(G)$.

\smallskip\noindent\emph{Step 3: Connected induced minors and edge subdivisions.}
Let $H$ be a connected induced minor of a connected graph $G$, realized by pairwise disjoint nonempty connected branch sets $B_1,\dots,B_r \subseteq V(G)$ with an edge between $B_i$ and $B_j$ in $G$ if and only if $ij \in E(H)$. Because $H$ is connected and each $G[B_i]$ is connected, $U := \bigsqcup_{i=1}^r B_i$ induces a connected subgraph $G[U]$. Choose a spanning tree $T_U$ of $G[U]$ and extend it to a spanning tree $T$ of $G$ by attaching outside vertices $v_1,\dots,v_t \in V(G) \setminus U$ one leaf at a time. Deleting $v_t, v_{t-1}, \dots, v_1$ in reverse order produces a chain of connected induced subgraphs from $G$ to $G[U]$; next, contracting a spanning tree inside each $G[B_i]$ one edge at a time keeps every intermediate graph connected and terminates at $H$. Applying parts~(b) and~(c) at each step gives $\eMLD(H) \le \eMLD(G)$ and $\MLD(H) \le \MLD(G)$. Finally, if $\widetilde{G}$ is obtained from $G$ by subdividing edges, contracting the newly introduced subdivision edges one by one recovers $G$, so $\eMLD(G) \le \eMLD(\widetilde{G})$ and $\MLD(G) \le \MLD(\widetilde{G})$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:chordal-emld1}]
If $G$ is chordal, $\eMLD(G) = 1$ by \cite[Corollary~4.5]{ACGR2026} (or Theorem~\ref{thm:main-comparison}(a) and $\MLD(G)=1$). Conversely, if $G$ is connected and non-chordal, $G$ contains an induced chordless cycle $C_k$ ($k \ge 4$), which contracts along $k - 4$ edges to $C_4$ as a connected induced minor of $G$; Theorem~\ref{thm:main-comparison}(c) (or Theorem~\ref{thm:main-comparison}(b) with $\eMLD(C_k) = 2^{k-1} - k$ \cite[Theorem~2.13]{cox2024homaloidal}) gives $\eMLD(G) \ge \eMLD(C_4) = 4 > 1$. Finally, by matrix-tree theory, $\det K(w)$ is the spanning-tree polynomial of $G$, and as shown in Section~\ref{sec:certificates}, $\eMLD(G)$ equals the generic degree of its projectivized gradient map $[w] \dashrightarrow [\nabla \det K(w)]$, which is birational if and only if $\eMLD(G) = 1$.
\end{proof}

\begin{remark}[Equality versus strict drop under edge contraction]
\label{rem:contraction-equality}
Contracting a bridge ($G = G_u \cup_{K_1} K_2 \cup_{K_1} G_v \to G_u \cup_{K_1} G_v$), an edge incident to a simplicial vertex ($G = (G-u) \cup_{N(u)} K_{N[u]} \to G-u$), or the edge between two universal apices in $K_2 * G_0$ (both graphs having degree pair $(\MLD(G_0), \MLD(G_0))$ by Proposition~\ref{prop:cone-wheel}) preserves both $\eMLD$ and $\MLD$. By contrast, the number of common neighbors $|C| = |N_G(u) \cap N_G(v)|$ alone never characterizes equality: for any $t \ge 0$, contracting a rim edge of $K_t * C_4$ has $|C| = t$ and drops $(\eMLD,\MLD)$ strictly from $(4,5)$ ($t=0$) or $(5,5)$ ($t \ge 1$) to $(1,1)$ on $K_{t+3}$, whereas attaching a cycle at a single vertex of $K_{t+2}$ and contracting a clique edge also has $|C| = t$ and preserves both degrees (see also the $8$-vertex families in Appendix~\ref{app:catalog-manifest}). Unlike vertex deletion and edge contraction, \emph{edge deletion} is not monotone: deleting the diagonal of the chordal diamond $K_4 - e$ increases $(\eMLD,\MLD)$ from $(1,1)$ to $(4,5)$ on $C_4$.
\end{remark}

\subsection{Cones, one-edge chordal completions, and clique blow-ups}

\begin{proposition}[Cones and wheel graphs]
\label{prop:cone-wheel}
For every nonempty simple graph $G_0$ and its suspension $G = G_0 * \{v\}$, one has
\[
  \eMLD(G_0 * \{v\}) = \MLD(G_0 * \{v\}) = \MLD(G_0).
\]
In particular, for the wheel graph $W_m = C_m * \{v\}$ ($m \ge 3$), $\eMLD(W_m) = \MLD(W_m) = (m-3)2^{m-2} + 1$.
\end{proposition}

\begin{proof}
The identity $\eMLD(G_0 * \{v\}) = \MLD(G_0)$ is \cite[Proposition~4.11]{ACGR2026} (rooting at the apex turns $\varphi_v(\Gamma)$ into a Gaussian covariance completion on $G_0$). This also treats a disconnected base: its Gaussian concentration matrix is block diagonal, and its generic degree is the product over the connected components. For the Gaussian model on $G = G_0 * \{v\}$, $\Sigma_{vv} \ne 0$ and the entire column $\Sigma_{G_0, v}$ are known data; passing to the Schur complement $\widetilde{\Sigma} = \Sigma_{G_0,G_0} - \Sigma_{G_0,v}\Sigma_{v,G_0}/\Sigma_{vv}$ translates the known entries of $G_0$ by known quantities and preserves the inverse zero pattern $(( \Sigma^{-1} )_{G_0,G_0} = \widetilde{\Sigma}^{-1})$, giving $\MLD(G_0 * \{v\}) = \MLD(G_0)$. Combining with $\MLD(C_m) = (m-3)2^{m-2} + 1$ \cite{dinu2025proof} yields the wheel formula.
\end{proof}

\begin{remark}
Cones are \emph{not} the only non-chordal graphs achieving equality $\eMLD(G) = \MLD(G)$: the $6$-vertex graph $G_{198}$ (Graph Atlas \#198, \texttt{graph6 = Ep\textasciitilde o}, obtained from $K_6$ on $\{0,\dots,5\}$ by deleting the four edges $\{12, 03, 13, 45\}$ of $P_4 \sqcup K_2$, with vertex degrees $(4,3,4,3,4,4)$ in label order) is non-chordal, clique-inseparable, and cone-free. Adding the single missing edge $45$ yields a chordal cover with maximal cliques $\{0,1,4,5\}$, $\{0,2,4,5\}$, $\{2,3,4,5\}$ and separators $\{0,4,5\}$, $\{2,4,5\}$, so $|\mathcal{B}| = 5$, $\{4,5\} \notin \mathcal{B}$, and $\eMLD(G_{198}) = \MLD(G_{198}) = 2\cdot 5 - 1 = 9$ by Theorem~\ref{thm:main-structural-census}(a).
\end{remark}

\begin{lemma}[Irreducibility and pairwise coprimality of bag determinants]
\label{lem:bag-coprime}
Let $G = (V,E)$ be a non-chordal connected graph such that $H = G + uv$ is chordal, and let $\mathcal{B}$ be a collection of distinct cliques of $H$ each of size $\ge 2$ and containing $\{u,v\}$. Let $\mathbb{K}$ be the rational function field over $\QQ$ in the prescribed data variables of $G$ (namely $(\Gamma_e)_{e \in E}$ in the \HR{} model, or $(\Sigma_{ii})_{i \in V}$ and $(\Sigma_e)_{e \in E}$ in the Gaussian model), and let $x$ denote the single missing-edge variable $\Gamma_{uv}$ (respectively $\Sigma_{uv}$). For each $A \in \mathcal{B}$, set $D_A(x) = \det \varphi_{r_A}(\Gamma_A)$ with $r_A \in A$ (\HR{}) or $D_A(x) = \det \Sigma_A$ (Gaussian). Then:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item Every $D_A(x)$ is irreducible in $\mathbb{K}[x]$, of degree $1$ if $A = \{u,v\}$ in the \HR{} model and of degree $2$ otherwise, with nonzero leading coefficient in $\mathbb{K}$.
  \item For any two distinct cliques $A \ne B$ in $\mathcal{B}$, $D_A(x)$ and $D_B(x)$ are non-associate (hence coprime) in $\mathbb{K}[x]$. Consequently, on a nonempty Zariski open subset of the data space of $G$, all leading coefficients $\mathrm{lc}_x(D_A)$, discriminants $\Delta_x(D_A)$ ($\deg_x D_A = 2$), and pairwise resultants $\operatorname{Res}_x(D_A, D_B)$ ($A \ne B$) are simultaneously nonzero.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $R=\QQ[\text{prescribed data}]$ and $\mathbb K=\operatorname{Frac}(R)$. All coordinates of a bag are independent in $R[x]$, since every pair in the bag other than $uv$ is an edge of $G$.

The determinant of a generic symmetric matrix is irreducible over $\QQ$. Indeed, the assertion for size one is immediate. For the next size, write the determinant as $z\det C-v^\top\adj(C)v$, with $C$ generic symmetric and $v,z$ new variables. By induction $\det C$ is irreducible. It cannot divide the coefficient of $v_1^2$ in $v^\top\adj(C)v$, a nonzero principal cofactor of lower degree (equal to $1$ for a one-by-one $C$). The displayed polynomial is primitive and linear in $z$, hence irreducible by Gauss's lemma. For a Gaussian bag this applies directly. For an extremal bag the complete distance-to-Gram change $\varphi_{r_A}$ is an invertible linear change of all bag coordinates. Irreducibility therefore holds in the full bag polynomial ring and after adjoining the independent data outside the bag.

For the two-vertex bag the polynomials are $x$ and $\Sigma_{uu}\Sigma_{vv}-x^2$, respectively in the extremal and Gaussian models. For a larger extremal bag choose a root different from $u,v$. Then $x$ occurs in just the two symmetric $uv$ entries with slope $-1/2$. Its quadratic coefficient is $-1/4$ times the complementary principal minor, a nonzero polynomial. The analogous Gaussian coefficient is the negative of the complementary principal minor. As a normalization check, for $a=\Gamma_{uw}, b=\Gamma_{vw}$ the triangle polynomial $ab-(a+b-x)^2/4$ has discriminant $ab$ in $x$. All bags thus have positive $x$-degree. Each irreducible in $R[x]$ is primitive over $R$, and remains irreducible in $\mathbb K[x]$.

For distinct bags, interchange them if necessary and choose $z\in B\setminus A$. The Gaussian determinant of $B$ depends on $\Sigma_{zz}$ through its nonzero cofactor. Its extremal determinant depends on $\Gamma_{uz}$: rooting at $v$ shows that its quadratic coefficient in $\Gamma_{uz}$ is a nonzero complementary principal minor. Neither variable occurs in the corresponding determinant for $A$. The two primitive polynomials are therefore not associates in $R[x]$. Gauss's lemma gives the same conclusion in $\mathbb K[x]$. In characteristic zero the claimed leading coefficients, discriminants and pairwise resultants are nonzero; intersecting their nonvanishing loci gives one common open set.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-structural-census}(a)--(b)]
(a) Let $H = G + uv$ be chordal and choose a clique tree $\mathcal{T}$ of $H$. Assign weight $+1$ to each maximal clique and $-1$ to each edge-separator of $\mathcal{T}$ (summing weights when identical separator vertex sets recur). At a separator, root in the separator for the extremal model and take the Schur complement of its Gram block (the empty block is allowed). For the Gaussian model take the Schur complement of the separator covariance. In either case the cross-block entries $X$ of the remaining matrix are affine coordinates for the missing cross edges. Their scores vanish exactly when the inverse is block diagonal, equivalently when $X=0$. If the two diagonal blocks are $B_1,B_2$, the log-determinant Hessian in a cross direction $Y$ there is $-2\tr(B_1^{-1}YB_2^{-1}Y^\top)$, a nondegenerate quadratic form because both blocks are invertible. This gives the unique rational reconstruction, the determinant product divided by the separator determinant, and nonsingular transverse Hessian at each step. Iteration along $\mathcal{T}$ shows that on the Zariski open set where all maximal-clique and separator determinants are nonzero (which contains every generic fiber by Proposition~\ref{prop:generic-etale}(b)), all missing edges outside $H$ eliminate uniquely as rational functions of $x := \Gamma_{uv}$ (respectively $\Sigma_{uv}$) with nondegenerate transverse Hessian blocks, and the reduced determinant equals $c \prod_{A \in \mathcal{B}} D_A(x)^{w_A}$, where $\mathcal{B}$ is the set of distinct bags containing $\{u,v\}$ with net nonzero weight $w_A$ (the subforest of $\mathcal{T}$ induced by cliques containing $\{u,v\}$ is a subtree, so every maximal clique in $\mathcal{B}$ has $w_A = +1$, every separator in $\mathcal{B}$ has $w_A \le -1$, and $\sum_{A \in \mathcal{B}} w_A = 1$). Note $\{u,v\}$ cannot be a maximal clique of $H$, since adding $uv$ chordalizes an induced cycle of length $\ge 4$, creating a triangle containing $uv$.

Work on the dense Zariski open subset of data space provided by Proposition~\ref{prop:generic-etale} and Lemma~\ref{lem:bag-coprime}(b). Because the polynomials $D_A(x)$ ($A \in \mathcal{B}$) are squarefree and pairwise coprime, clearing denominators in $\sum_{A \in \mathcal{B}} w_A D_A'(x)/D_A(x) = 0$ yields the numerator
\[
  N(x) := \sum_{A \in \mathcal{B}} w_A D_A'(x) \prod_{B \ne A} D_B(x),
\]
which is coprime to every $D_A(x)$ (since $D_A$ divides every summand except $w_A D_A'\prod_{B\ne A} D_B$, which is coprime to $D_A$). Its formal degree $\sum_{A \in \mathcal{B}} \deg_x D_A - 1$ equals $2|\mathcal{B}| - 1$ (Gaussian) and $2|\mathcal{B}| - 1 - \mathbf{1}_{\{u,v\} \in \mathcal{B}}$ (\HR{}), and its leading coefficient equals $\prod_{A \in \mathcal{B}} \mathrm{lc}_x(D_A)$ times $\sum_{A \in \mathcal{B}} w_A \deg_x D_A$, which is nonzero because this weighted sum equals $2$ (Gaussian) and $2-w_{\{u,v\}}\ge2$ (\HR{}, with $w_{\{u,v\}}=0$ if that separator is absent). Generic simplicity (Proposition~\ref{prop:generic-etale}(c)) gives $\eMLD(G) = \deg N$ (extending \cite[Theorem~2]{metya2026oneedge} to the extremal setting).

(b) Let $v$ have degree $2$ with neighbors $i,j$, and replace $v$ by a clique $Q$ joined to both $i$ and $j$. Write $G_Q$ for the enlarged graph and $R=V(G)\setminus\{v\}=V(G_Q)\setminus Q$. If $ij\in E$, attaching either clique along $\{i,j\}$ contributes a factor of one by clique-sum factorization (if $R=\{i,j\}$ both graphs are complete). Suppose $ij\notin E$. Write $x=\Gamma_{ij}$ and let $z$ collect the remaining missing-edge variables inside $R$. On the open locus where $D_{\{i,j\}}(x) = x \ne 0$, $D_R(x,z) \ne 0$, and $q_Q(x) := D_{Q \cup \{i,j\}}(x) \ne 0$ (which holds across every generic fiber by Proposition~\ref{prop:generic-etale}(b)), Schur-complementing along $\{i,j\}$ uniquely eliminates all missing edges between $Q$ and $R \setminus \{i,j\}$ with nondegenerate transverse Hessian and reduces the objective to $D_R(x,z)\,q_Q(x)/x$. The reduced score therefore depends on the edge data on $Q \cup \{i,j\}$ solely through the normalized monic quadratic $\widetilde{q}_Q(x) = x^2 + c_1 x + c_2 := q_Q(x)/\mathrm{lc}_x(q_Q)$.

For $Q = \{v\}$, rooting at $v$ yields $4 q_{\{v\}}(x) = -(x^2 - 2(a+b)x + (a-b)^2)$ with $(a,b) = (\Gamma_{iv}, \Gamma_{jv})$, and the coefficient map $(a,b) \mapsto \bigl(-2(a+b),\, (a-b)^2\bigr)$ has Jacobian determinant $8(a - b) \not\equiv 0$, hence dominates $\AAf^2$. For $|Q| \ge 2$, fix $v \in Q$, choose $d_a \in \CC^*$ for each $a \in Q \setminus \{v\}$, and specialize the edge data on $Q \cup \{i,j\}$ (independently of $x$ and of the data on $R$) by setting
\[
  \Gamma_{va} = d_a, \quad \Gamma_{ia} = \Gamma_{iv} + d_a, \quad \Gamma_{ja} = \Gamma_{jv} + d_a, \quad \Gamma_{ab} = d_a + d_b \qquad (a \ne b \in Q \setminus \{v\}).
\]
Rooting at $v$ now gives the triangle Gram matrix and the diagonal block $\diag(d_a)_{a\in Q\setminus\{v\}}$, with zero cross block. Therefore
\[
  q_Q(x) = \Bigl(\prod_{a \in Q\setminus\{v\}} d_a\Bigr) q_{\{v\}}(x) \qquad \text{identically in } x.
\]
On the open set of nonzero leading coefficient the map to $\AAf^2_{(c_1,c_2)}$ is therefore dominant for every $|Q|\ge1$. The edge data on $G[R]$ are independent of these coefficients. Over the common function field $\CC(\overline\gamma_R,c_1,c_2)$ consider the system
\[
  \nabla_{(x,z)}\log\bigl(D_R(x,z)(x^2 + c_1 x + c_2)/x\bigr) = \zeros \qquad \text{on } \bigl\{x\,D_R(x,z)\,(x^2+c_1 x+c_2) \ne 0\bigr\}.
\]
Each of the two generic data fields extends this common field by dominance, and the corresponding reduced system is its base change. For the singleton clique the geometric generic fiber is finite and reduced by Proposition~\ref{prop:generic-etale} and the unique Schur reconstruction. Dimension, finite length and geometric reducedness of a geometric generic fiber are unchanged by field extension. Both graphs consequently have the same generic critical count. The Gaussian version is \cite[Theorem~33]{metya2026oneedge}.
\end{proof}

%======================================================================
\section{Exact ML Degrees of \texorpdfstring{$K_{3,m}$}{K\_\{3,m\}} and Eventual Polynomiality for \texorpdfstring{$K_{r,m}$}{K\_\{r,m\}}}
\label{sec:k3m}
%======================================================================

In this section we prove Theorem~\ref{thm:main-k3m} for both the extremal model (Sections~\ref{subsec:k3m-hr-red}--\ref{subsec:k3m-hr-boundary}) and the classical Gaussian model (Section~\ref{subsec:gaussian-k3m}), and then establish Theorem~\ref{thm:main-krm-poly} for arbitrary fixed left size $r \ge 2$ (Section~\ref{subsec:fixed-r-poly}). We begin with the extremal formula \eqref{eq:k3m-formula}. For $m=1$, $K_{3,1}$ is a tree so $\eMLD(K_{3,1}) = 1$; for $m=2$, $K_{3,2} \cong K_{2,3}$ has $\eMLD(K_{3,2}) = 2\cdot 3 = 6$ \cite[Proposition~4.9]{ACGR2026}. Assume in Sections~\ref{subsec:k3m-hr-red}--\ref{subsec:k3m-hr-boundary} that $m \ge 3$. Label the left part $\{1,2,3\}$ and the right part $\{v_1,\dots,v_m\}$, with prescribed edge variogram data $g = (g_{\ell i})_{\ell \in \{1,2,3\},\, 1 \le i \le m}$. We call the $4$-clique $\{1,2,3,v_i\}$ the $i$-th \emph{page}.

\subsection{Three-variable chordal reduction and Dodgson square identity}
\label{subsec:k3m-hr-red}

Introduce the three left missing-edge variables
\[
  x = \Gamma_{12}, \qquad y = \Gamma_{13}, \qquad z = \Gamma_{23}, \qquad b := \tfrac{1}{2}(x + z - y).
\]
Rooting at left vertex $2$, the $2 \times 2$ Gram matrix of $\{1,3\}$ is $S = \begin{pmatrix} x & b \\ b & z \end{pmatrix}$ with determinant $D := xz - b^2 = \frac{1}{4}(2xy + 2xz + 2yz - x^2 - y^2 - z^2)$. On the $i$-th page, reparameterize the three independent edge parameters $(g_{1i}, g_{2i}, g_{3i})$ invertibly by
\[
  \gamma_i := g_{2i}, \qquad r_i := g_{2i} - g_{1i}, \qquad s_i := g_{2i} - g_{3i}.
\]
Rooting $\{1,2,3,v_i\}$ at vertex $2$ yields the $3 \times 3$ Gram matrix $\begin{pmatrix} S & \boldsymbol v_i \\ \boldsymbol v_i^\top & \gamma_i \end{pmatrix}$ where $\boldsymbol v_i = \frac{1}{2}(x + r_i,\, z + s_i)^\top$. Its determinant $P_i := \gamma_i D - \boldsymbol v_i^\top \adj(S)\boldsymbol v_i$ is cubic in $(x,y,z)$ with leading cubic $-\frac{1}{4}xyz$ (independent of $g_i$) and zero constant term, and satisfies the Dodgson condensation identity
\begin{equation}
\label{eq:dodgson-square}
  4x P_i = A_i D - p_i^2, \qquad
  A_i := 4\gamma_i x - (x + r_i)^2, \qquad p_i := x(z + s_i) - b(x + r_i).
\end{equation}
Indeed, $4x\,\boldsymbol v_i^\top \adj(S)\boldsymbol v_i = xz(x+r_i)^2 - 2bx(x+r_i)(z+s_i) + x^2(z+s_i)^2 = D(x+r_i)^2 + p_i^2$.

Consider the smooth affine threefold
\[
  \mathcal{U}_g := \bigl\{(x,b,z) \in \AAf^3 : D \prod_{i=1}^m P_i \ne 0\bigr\} \subseteq \AAf^3.
\]
On $\{D \ne 0\}$, the Schur complement of $S$ in the full $(2+m) \times (2+m)$ Gram matrix $\varphi_2(\Gamma)$ is an $m \times m$ symmetric matrix $M$ whose diagonal entries are fixed equal to $P_i / D$ and whose $\binom{m}{2}$ off-diagonal entries are invertible affine functions of the right-part missing edges $(\Gamma_{v_i v_j})_{1 \le i < j \le m}$. Stationarity of $\log \det \varphi_2(\Gamma) = \log D + \log \det M$ with respect to the off-diagonal entries of $M$ holds if and only if $(M^{-1})_{ij} = 0$ ($i \ne j$), i.e., $M = \diag(P_1/D,\dots,P_m/D)$ uniquely, with nonsingular diagonal Hessian $\partial^2 \log\det M / \partial M_{ij}^2 = -2/[(P_i/D)(P_j/D)]$. Substituting this unique chordal completion collapses $\det \varphi_2(\Gamma)$ to $D^{1-m}\prod_{i=1}^m P_i$. By Proposition~\ref{prop:generic-etale}(b)--(c), for generic $g \in \CC^{3m}$, all $\eMLD(K_{3,m})$ valid critical points lie in $\mathcal{U}_g$ and correspond bijectively to the zeros in $\mathcal{U}_g$ of the logarithmic $1$-form
\begin{equation}
\label{eq:master-1form}
  \omega_u := u_0\,d\log D + \sum_{i=1}^m u_i\,d\log P_i \qquad \text{at } u = u_{\mathrm{HR}} := (1 - m, 1, \dots, 1).
\end{equation}
Each zero is simple: its reduced Hessian is the Schur complement of the displayed invertible off-diagonal-coordinate block in the full nonsingular Hessian.

\subsection{Finiteness of the polynomial map and generic exponent count}

\begin{lemma}[Finiteness and logarithmic Chern count]
\label{lem:finite-map-euler}
Let $m \ge 3$ and fix $g \in \CC^{3m}$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item Suppose that for each of the three pairs $\{\ell,\ell'\} \subset \{1,2,3\}$, the differences $g_{\ell i} - g_{\ell' i}$ ($1 \le i \le m$) are pairwise distinct. Then $F = (D, P_1, \dots, P_m) : \AAf^3 \to \AAf^{m+1}$ is a finite morphism, restricting to a finite morphism $F|_{\mathcal{U}_g} : \mathcal{U}_g \to (\CC^*)^{m+1}$, and for generic exponents $u = (u_0,u_1,\dots,u_m) \in \CC^{m+1}$ the zero scheme $Z(\omega_u) \subset \mathcal{U}_g$ is finite (possibly empty), of total length $-\chi(\mathcal{U}_g)$.
  \item If, in addition, $g$ lies in the open set $\Omega$ of Proposition~\ref{prop:generic-etale}(b) for the finitely many Gram minors $D,P_1,\ldots,P_m$, then $\eMLD(K_{3,m}) \le -\chi(\mathcal{U}_g)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Suppose for contradiction that a sequence $(x_\nu, y_\nu, z_\nu) \in \CC^3$ tends to infinity while $F(x_\nu, y_\nu, z_\nu)$ remains bounded. Passing to a subsequence, $[x_\nu : y_\nu : z_\nu]$ converges in $\PP^2$ to a direction $[X:Y:Z]$ on which both leading forms $XZ - ((X+Z-Y)/2)^2$ and $-\frac{1}{4}XYZ$ vanish. The simultaneous zero set of $2XY + 2XZ + 2YZ - X^2 - Y^2 - Z^2 = 0$ and $XYZ = 0$ consists solely of the three points $[1:1:0]$, $[1:0:1]$, and $[0:1:1]$. Relabeling $\{1,2,3\}$ if needed, assume $[X:Y:Z] = [1:1:0]$, so $|x_\nu| \to \infty$, $z_\nu/x_\nu \to 0$, and $b_\nu/x_\nu \to 0$. Dividing \eqref{eq:dodgson-square} by $x^2$ gives
\[
  \frac{4 P_i}{x} = \left(\frac{4\gamma_i}{x} - \Bigl(1 + \frac{r_i}{x}\Bigr)^2\right) D - \left(z - b + s_i - \frac{b r_i}{x}\right)^2.
\]
As $\nu \to \infty$, $4P_i/x \to 0$ and the coefficient of $D$ tends to $-1$. Passing to a subsequence along which $D \to d_0 \in \CC$, boundedness forces $z - b$ to stay bounded; extracting a further limit $z - b \to h_0 \in \CC$ yields $(h_0 + s_i)^2 = -d_0$ for \emph{all} $i = 1,\dots,m$. Since $(h_0 + s)^2 = -d_0$ has at most two solutions in $s$, three distinct values $s_1, s_2, s_3$ give a contradiction. Thus $F$ is topologically proper in the analytic topology, so its graph closure in $\PP^3 \times \AAf^{m+1}$ is disjoint from $H_\infty\times\AAf^{m+1}$, where $H_\infty=\PP^3\setminus\AAf^3$; hence $F$ is proper and affine, therefore finite.

Choose a smooth projective compactification $Y$ of $\mathcal{U}_g$ such that $E = Y \setminus \mathcal{U}_g = \bigcup_\alpha E_\alpha$ is a simple normal crossings divisor. For every irreducible component $E_\alpha$, the valuation vector $\nu_\alpha = (\ord_{E_\alpha} D, \ord_{E_\alpha} P_1, \dots, \ord_{E_\alpha} P_m) \in \ZZ^{m+1}$ is nonzero: otherwise $D, P_1, \dots, P_m$ and their inverses lie in $\mathcal{O}_{Y,E_\alpha}$, and since $\CC[x,b,z]$ is integral over $\CC[D,P_1,\dots,P_m]$ by finiteness, the integrally closed valuation ring $\mathcal O_{Y,E_\alpha}$ would contain $\CC[x,b,z,(D\prod_iP_i)^{-1}]$. Its valuation would then have a center in $\mathcal U_g$, contradicting uniqueness of its center on the separated variety $Y$. For $u$ outside the finite union of residue hyperplanes $\{u \cdot \nu_\alpha = 0\}$, $\omega_u$ extends to a global section of $\Omega_Y^1(\log E)$ with \emph{no zeros on $E$}. Inside $\mathcal{U}_g$, decompose each locally closed \emph{exact-rank} locus $\{p \in \mathcal{U}_g : \rk(dF_p) = r\}$ ($0 \le r \le 3$) into finitely many smooth locally closed subvarieties $S_{r,\beta}$. Since $F$ is finite on $\mathcal{U}_g$, $F|_{S_{r,\beta}}$ is quasi-finite onto its image and, in characteristic zero, separable onto the closure of its image, so on each irreducible stratum the generic rank of the restricted differential equals $\dim S_{r,\beta}\le r$. At every point $p \in S_{r,\beta}$, nonvanishing of $D$ and $P_i$ implies $\rk(d\log F_p) = \rk(dF_p) = r$, so $\{[u] \in \PP^m : \omega_u(p) = 0\}$ has exact projective dimension $m - r$. Thus every piece of the incidence correspondence in $\mathcal{U}_g \times \PP^m$ has dimension $\le r + (m - r) = m$. By generic fiber dimension, $Z(\omega_u) \subset \mathcal{U}_g \subset Y$ is finite for generic $u$. At any zero its three local equations in the smooth threefold form a regular sequence. By Fulton \cite[Example~14.1.1]{fulton1998intersection} and the logarithmic Gauss--Bonnet formula \cite{huh2013maximum},
\[
  \operatorname{length} Z(\omega_u) = \int_Y c_3\bigl(\Omega_Y^1(\log E)\bigr) = (-1)^3 \chi(Y \setminus E) = -\chi(\mathcal{U}_g).
\]

(b) On the stated open set $\Omega$, the chordal reduction in Section~\ref{sec:k3m} gives the following stronger property: $\omega_{u_{\mathrm{HR}}}$ has $\eMLD(K_{3,m})$ distinct simple zeros in $\mathcal{U}_g$. Perturbing $u$ slightly from $u_{\mathrm{HR}}$ into the dense Zariski open set of generic exponents from~(a) preserves these $\eMLD(K_{3,m})$ distinct zeros in $\mathcal{U}_g$ by the implicit function theorem, so $\eMLD(K_{3,m}) \le \operatorname{length} Z(\omega_u) = -\chi(\mathcal{U}_g)$. The special data considered after Proposition~\ref{prop:euler-pages} illustrate the need for the hypothesis on $g$.
\end{proof}

\subsection{Euler characteristics of page intersections}

\begin{proposition}[Euler characteristic of $\mathcal{U}_g$]
\label{prop:euler-pages}
For generic edge data $g \in \CC^{3m}$ ($m \ge 1$), let $X = \AAf^3 \setminus \{D = 0\}$ and $Z_i = \{P_i = 0\} \cap X$. Then $\chi(X) = 0$, $\bigcap_{i \in I} Z_i = \varnothing$ for $|I| \ge 4$, and for distinct indices $i,j,k$,
\[
  \chi(Z_i) = 3, \qquad \chi(Z_i \cap Z_j) = -13, \qquad \chi(Z_i \cap Z_j \cap Z_k) = 8.
\]
Consequently, by additivity of the complex topological Euler characteristic,
\begin{equation}
\label{eq:minus-chi-formula}
  -\chi(\mathcal{U}_g) = 3m + 13\binom{m}{2} + 8\binom{m}{3}.
\end{equation}
\end{proposition}

\begin{proof}
Scalar multiplication presents $X$ as a $\CC^*$-bundle over the complement of a conic in $\PP^2$, so $\chi(X)=0$. On $X$, fixing $(x,b,z)$ and $(r_i,s_i)$, the equation $P_i = 0$ solves linearly and uniquely for $\gamma_i$ since $D \ne 0$. Hence the universal $k$-page incidence variety in $X \times (\CC^3)^k$ is smooth of dimension $3 + 2k$ mapping to $(\CC^3)^k$ of dimension $3k$: for $k \ge 4$ the generic fiber is empty, and for $k\le3$ generic smoothness gives transversality at every point of a nonempty general fiber.

Equip $\CC^2$ with the nondegenerate quadratic form $Q(u,v) = uv$ and its isometry group $E_2(\CC) = \CC^2 \rtimes O_2(\CC)$ (including reflections $(u,v) \mapsto (v,u)$). For three points $p_1,p_2,p_3 \in \CC^2$, the Gram determinant $D$ of $(p_2-p_1, p_3-p_1)$ equals $-\frac{1}{4}\det[p_2-p_1, p_3-p_1]^2$, so $D \ne 0$ if and only if $p_1,p_2,p_3$ are non-collinear (affinely spanning $\CC^2$). Once $(p_1,p_2,p_3)$ spans $\CC^2$, any $q_i \in \CC^2$ with prescribed $Q(p_\ell - q_i) = g_{\ell i}$ ($\ell = 1,2,3$) is uniquely determined by the two linear difference equations, and satisfies the remaining norm condition if and only if $P_i = 0$. Thus $\bigcap_{i \in I} Z_i$ is constructibly isomorphic to the moduli of planar realizations $(p_1,p_2,p_3,(q_i)_{i\in I})$ in $(\CC^2, Q)$ modulo $E_2(\CC)$ with $p_1,p_2,p_3$ non-collinear.

\smallskip\noindent\emph{One page ($|I|=1$).} Translate $q_1$ to $(0,0)$ and write $(A,B',C) = (g_{11},g_{21},g_{31}) \in (\CC^*)^3$. Using $SO_2(\CC) \cong \CC^*$ ($u \mapsto \lambda u, v \mapsto \lambda^{-1}v$) uniquely normalizes $p_1 = (1,A)$, $p_2 = (s, B'/s)$, $p_3 = (w, C/w)$ with $(s,w) \in (\CC^*)^2$. Collinearity of $p_1,p_2,p_3$ cuts out the curve
\[
  C_{\mathrm{col}} : \quad C s(s-1) - B' w(w-1) + A s w(w-s) = 0 \quad \text{in } (\CC^*)^2.
\]
For generic $(A,B',C)$ (explicitly verified at $(2,3,5)$), the projective closure $\overline{C}_{\mathrm{col}} \subset \PP^2$ is a smooth genus-$1$ cubic ($\chi = 0$) meeting the coordinate triangle $swu = 0$ in the $6$ distinct points $[1:0:0], [0:1:0], [0:0:1], [1:1:0], [1:0:1], [0:1:1]$ (accounting for all $3\cdot 2 + 3\cdot 1 = 9$ Bézout intersections). Hence $\chi(C_{\mathrm{col}}) = 0 - 6 = -6$ and $\chi((\CC^*)^2 \setminus C_{\mathrm{col}}) = 0 - (-6) = 6$. The remaining reflection fixes only collinear configurations, so it acts freely and $\chi(Z_1) = 6/2 = 3$.

\smallskip\noindent\emph{Two pages ($|I|=2$).} First include collinear triples and stratify by $T = Q(q_2 - q_1) \in \CC$ (note $q_1 \ne q_2$ generically since $g_{11} \ne g_{12}$).
\begin{itemize}[leftmargin=1.8em]\sloppy
  \item For $T \in \CC^*$, normalize $q_1 = (0,0)$ and $q_2 = (1,T)$ via $SO_2(\CC)$, leaving the reflection $\tau(u,v) = (v/T, Tu)$. Each $p_\ell = (u_\ell, g_{\ell 1}/u_\ell)$ satisfies $T u_\ell^2 - (T + g_{\ell 1} - g_{\ell 2})u_\ell + g_{\ell 1} = 0$, with discriminant $\Delta_\ell(T) = (T - g_{\ell 1} - g_{\ell 2})^2 - 4 g_{\ell 1} g_{\ell 2}$. Generically the three quadratics $\Delta_1,\Delta_2,\Delta_3$ have $6$ distinct roots in $\CC^*$. Away from these $6$ values ($\chi = -6$), there are $2^3 = 8$ triples swapped freely by $\tau$, giving $4$ classes; at each of the $6$ simple branch values, one $u_\ell$ has $1$ root while the other two have $2 \times 2$ choices swapped freely by $\tau$, giving $2$ classes.
  \item For $T = 0$, $q_2 \ne (0,0)$ is isotropic; reflection swaps the two isotropic axes and $SO_2(\CC)$ normalizes $q_2 = (1,0)$ with trivial stabilizer, yielding the unique solution $v_\ell = g_{\ell 1} - g_{\ell 2}$, $u_\ell = g_{\ell 1}/v_\ell$ ($1$ class).
\end{itemize}
Thus the unrestricted realization space has Euler characteristic $4(-6)+6\cdot2+1=-11$. For general data a collinear left triple cannot span an isotropic line: the two lists of squared distances would be affine functions of the same line coordinate. For a non-isotropic line use complex Cartesian coordinates with $Q(X,Y)=X^2+Y^2$, and normalize $p_1=(0,0)$, $p_2=(h,0)$ and $p_3=(\lambda h,0)$. Write $q_j=(a_j,b_j)$ and $\delta_\ell=(g_{\ell1}-g_{11})-(g_{\ell2}-g_{12})$. Subtracting the two sets of distance equations gives $\lambda=\delta_3/\delta_2$. The first column then determines the scale:
\[
 h^2=\frac{g_{31}-g_{11}-\lambda(g_{21}-g_{11})}{\lambda(\lambda-1)} .
\]
Generically the denominators, $h$, and the two $b_j$ are nonzero. Reflection in the normal axis identifies the two choices for $h$. Once one is chosen, $a_j=[h^2-(g_{2j}-g_{1j})]/(2h)$ and $b_j^2=g_{1j}-a_j^2$. Reflection in the line of the left points simultaneously negates $b_1,b_2$, leaving exactly two classes of relative signs. Hence $\chi(Z_1\cap Z_2)=-11-2=-13$.

\smallskip\noindent\emph{Three pages ($|I|=3$).} Homogenizing to $\PP^3_{[x:b:z:t]}$, $Z_1 \cap Z_2 \cap Z_3$ is cut out on $\{D \ne 0, t \ne 0\}$ by the cubic $\widetilde{P}_1 = 0$ and the two quadrics $(\widetilde{P}_j - \widetilde{P}_1)/t = 0$ ($j = 2,3$). At the origin $[0:0:0:1]$, the linear tangent forms of $\widetilde{P}_1,\widetilde{P}_2,\widetilde{P}_3$ are independent, giving multiplicity $1$; elsewhere on $\{D = 0, t \ne 0\}$, two pages meet in a single point missed generically by the third. At infinity $\widetilde{P}_1|_{t=0}=-xyz/4$. On the line $x=1,z=t=0$ the two differences $4(\widetilde P_j-\widetilde P_1)/t$ restrict to $2b[(s_j-s_1)-2(\gamma_j-\gamma_1)b]$. For general data their only common zero there is $b=0$. At that point the linear part of $4\widetilde P_1$ is $-z$, and modulo $dz$ the other two differentials are $2(s_j-s_1)\,db-(s_j^2-s_1^2)\,dt$. They are independent since $s_1,s_2,s_3$ are distinct. Permuting the left labels gives precisely three points at infinity, each of multiplicity one. By Bézout's theorem and generic transversality on $X$, $|Z_1 \cap Z_2 \cap Z_3| = 3 \cdot 2 \cdot 2 - 1 - 3 = 8$. Inclusion--exclusion on $X \setminus \bigcup_{i=1}^m Z_i$ gives \eqref{eq:minus-chi-formula}.
\end{proof}

\smallskip\noindent\emph{A nongeneric data fiber.}
For $m=3$ take $g_{\ell i}=a_\ell c_i$ with $a=(2,3,5)$ and $c=(1,3,7)$. The differences in Lemma~\ref{lem:finite-map-euler}(a) are distinct. Each page is a dilation of the smooth-cubic example above. For two distinct scales $c,d$, the product of the three discriminants $(T-a_\ell(c+d))^2-4a_\ell^2cd$ is coprime to its derivative and to $T$ for each of the three pairs, so the unrestricted two-page Euler number is still $-11$. A non-isotropic collinear class is impossible: $dQ(p-q_1)-cQ(p-q_2)$ restricted to such a line is a nonconstant quadratic with three distinct zeros. An isotropic collinear class is unique. Indeed on the line $(u,0)$ the distance to $(a',b')$ is $-b'(u-a')$; the proportional columns force the two right points to have the same first coordinate, giving the single class represented by $p_\ell=(a_\ell,0)$ and $q_i=(0,-c_i)$. Thus each pair contributes $-12$. Finally $4P_i=C_3+c_i C_2+c_i^2 C_1$, where
\[
 C_1=-z-4b-4x,\qquad C_2=-12b^2-4bx+2bz+14xz,\qquad C_3=-xz(x+z-2b).
\]
The three $c_i$ give an invertible Vandermonde matrix. Substituting $C_1=0$ into the three branches $x=0$, $z=0$, $x+z-2b=0$ of $C_3=0$ leaves $C_2=-20b^2,-8x^2,-27x^2$, respectively. The only common point is the excluded origin. Inclusion--exclusion gives $-\chi(\mathcal U_g)=9+36=45$.

\subsection{Extremal boundary and infinity blow-up analysis}
\label{subsec:k3m-hr-boundary}

Fix generic $g \in \CC^{3m}$ ($m \ge 3$). To show that no zeros of $\omega_u$ escape to the boundary as $u \to u_{\mathrm{HR}} = (1-m, 1, \dots, 1)$ when $m \ge 4$ (and to locate the exact escaping zeros when $m = 3$), we use a local holomorphic vector field test: near a boundary point $q$ on a proper birational modification of $\PP^3$, if there exists a holomorphic vector field $V$ vanishing at $q$ such that $V(\log D)$ and $V(\log P_i)$ extend holomorphically near $q$ and $\omega_{u_{\mathrm{HR}}}(V)(q) \ne 0$, then by continuity $\omega_u(V) \ne 0$ for all $(p, u)$ near $(q, u_{\mathrm{HR}})$ with $p \in \mathcal{U}_g$ (note that multiplying any factor by a local nonvanishing unit $U$ shifts $\omega_u(V)$ by $u_k V(\log U)$, which vanishes at $q$ because $V(q) = 0$).

\begin{proof}[Proof of \eqref{eq:k3m-formula} in Theorem~\ref{thm:main-k3m}]
We examine all strata of $\PP^3_{[x:y:z:t]} \setminus \mathcal{U}_g$; the complete list of standard affine blow-up charts, total transforms, and Jacobian checks verifying exhaustive boundary coverage is given in Appendix~\ref{app:blowup-charts} (Sections~A.1--A.6).

\smallskip\noindent\emph{1. Finite boundary ($t = 1$).}
\begin{itemize}[leftmargin=1.8em]\sloppy
  \item \emph{Points with $D \ne 0$:} By Proposition~\ref{prop:euler-pages}, at most $3$ pages pass through $q$ and they meet transversely; choosing $V = P_i \partial_{P_i}$ along a passing page gives $\omega_{u_{\mathrm{HR}}}(V)(q) = 1 \ne 0$.
  \item \emph{Nonzero rank-one locus $D = 0 \setminus \{\zeros\}$:} Permuting $\{1,2,3\}$ so $x \ne 0$ and setting $k = b/x$, $d = D$, \eqref{eq:dodgson-square} restricts on $d = 0$ to the smooth curve $p_i/x = x(k^2 - k) + s_i - k r_i = 0$ ($k \ne 0,1$). At most two reduced contact curves $\{d=p_i=0\}$ meet at any point of $\{d=0\}$, intersecting transversely within $\{d=0\}$; moreover, the ordinary quadratic double points (nodes) where $A_i = p_i = d = 0$ are simple and miss other pages generically.
    \begin{itemize}[leftmargin=1.5em]
      \item If $0$ pages pass through $q$, $V = d\partial_d$ gives $1 - m \ne 0$.
      \item If $j \in \{1,2\}$ pages pass through $q$ with $A_i(q) \ne 0$, setting $v_i = p_i / \sqrt{A_i}$ puts those pages in local normal form $\mathrm{unit}\cdot(d - v_i^2)$. Taking $V = 2d\partial_d + \sum v_i \partial_{v_i}$ gives $V(d - v_i^2) = 2(d - v_i^2)$ and $\omega_{u_{\mathrm{HR}}}(V)(q) = 2(1 - m + j)$, which is nonzero whenever $m \ge 4$ (and for $m = 3, j = 1$), vanishing \emph{only} when $m = 3, j = 2$.
      \item If $1$ page passes through $q$ with $A_i(q) = p_i(q) = 0$, $(d, p_i, A_i)$ are local coordinates with $4x P_i = d A_i - p_i^2$; taking $V = 3d\partial_d + 2p_i\partial_{p_i} + A_i\partial_{A_i}$ gives $\omega_{u_{\mathrm{HR}}}(V)(q) = 3(1 - m) + 4 = 7 - 3m \ne 0$ for all $m \in \ZZ$.
    \end{itemize}
  \item \emph{Origin $(0,0,0)$:} Blow up $(x,b,z) = (0,0,0)$. On the exceptional divisor $E_0 \cong \PP^2$, $\ord_{E_0} D = 2$ and $\ord_{E_0} P_i = 1$, giving residue $(1-m)\cdot 2 + m\cdot 1 = 2 - m \ne 0$ ($m \ge 3$). On $E_0$, the strict transform $D'$ is a smooth conic and the strict transforms $P_i'$ are $m$ distinct tangent lines to $D'$ (no three concurrent). Away from the $m$ tangency points, all divisors meet in normal crossings; at a tangency point (in chart $x = \rho, b = \rho k, z = \rho l$, $d' = l - k^2$), \eqref{eq:dodgson-square} gives $D = \rho^2 d'$ and $P_i = \rho\cdot\mathrm{unit}\cdot(d' - v^2)$, so $V = \rho\partial_\rho$ holding $(d',v)$ fixed yields $\omega_{u_{\mathrm{HR}}}(V) \to 2 - m \ne 0$.
\end{itemize}

\smallskip\noindent\emph{2. Plane at infinity ($t = 0$).}
On $H = \{t = 0\}$, $\ord_H D = -2$ and $\ord_H P_i = -3$, giving residue $-2(1-m) - 3m = -(m+2) \ne 0$. Away from the three lines $xyz=0$ on $H$, all homogeneous numerators $\widetilde P_i$ are units and $\{\widetilde D=0\}$, when present, meets $H$ transversely, so $t\partial_t$ gives $-(m+2)$. Next, blow up the strict transforms of the three lines $t = x = 0$, $t = y = 0$, $t = z = 0$ sequentially:
\begin{itemize}[leftmargin=1.8em]\sloppy
  \item \emph{General points of a coordinate line and tangency with $\widetilde{D}$:} Along $t = z = 0$ (in chart $x = 1$, $Z = z = th$), the exceptional divisor $E_1 : t = 0$ has $\ord_{E_1} D = -2$ and $\ord_{E_1} P_i = 1 - 3 = -2$, giving residue $-2(1-m) - 2m = -2 \ne 0$. Here $\widetilde{D} = th - b^2$ and $(4\widetilde{P}_i/t)|_{t=0} = -(1-2b)h + 2b(s_i - 2\gamma_i b)$. For $b \ne 0$ away from line intersections, at most two $P_i'$ meet transversely in normal crossings with $E_1$; at $b = 0, h \ne 0$, no $P_i'$ passes and $E_1$ is tangent to $\widetilde{D} = th - b^2$, where $v = b/\sqrt{h}$ and $V = 2t\partial_t + v\partial_v$ with $h$ fixed give $2(-2 + 1 - m) = -2(m+1) \ne 0$. On the additional locus $T=0$ of the complementary chart $t=ZT$, $T\partial_T$ gives $-(m+2)$.
  \item \emph{The three special directions $(t,b,h) = (0,0,0)$:} Blow up $(t,b,h) = (0,0,0)$ once more. On the new exceptional divisor $E_*$, $\ord_{E_*} D = 0$ and $\ord_{E_*} P_i = -1$, giving residue $-m \ne 0$. On $E_* \cong \PP^2$, the conic $th - b^2 = 0$ is tangent to $E_1'$ ($t = 0$) and to the $m$ distinct page lines $-h + 2s_i b - s_i^2 t = 0$; at page tangencies use coordinates $(\rho,d',v)$, and at the tangency with $E_1'$ use $(\rho,k,l)$ as in Appendix~\ref{app:blowup-charts}. Both give $\omega_{u_{\mathrm{HR}}}(\rho\partial_\rho) \to -m \ne 0$.
  \item \emph{Pairwise intersections of coordinate lines:} Near $[1:0:0:0]$, $\widetilde{D}$ is a unit and $4\widetilde{P}_i = -yz + t C_i$ with $C_i(0) = -g_{3i}$ nonzero and pairwise distinct; the two sequential line blow-ups produce two transverse exceptional divisors of residue $-2$ each, met transversely by at most one page or $H'$ at any point.
\end{itemize}

\smallskip\noindent\emph{3. Conclusion for $m \ge 4$ and root absorption for $m = 3$.}
When $m \ge 4$, every boundary point of the blown-up compactification $Y$ satisfies the nonvanishing vector field criterion. By compactness of $Y$ and the implicit function theorem around the $d = \eMLD(K_{3,m})$ simple zeros of $\omega_{u_{\mathrm{HR}}}$ in $\mathcal{U}_g$, for all $u$ in a sufficiently small ball around $u_{\mathrm{HR}}$ in $\CC^{m+1}$, $\omega_u$ has \emph{no} zeros in $\mathcal{U}_g$ outside the $d$ disjoint local neighborhoods. Choosing such a $u$ that is also generic as in Lemma~\ref{lem:finite-map-euler}, all its zeros are simple and $d = \operatorname{length} Z(\omega_u) = -\chi(\mathcal{U}_g)$, proving \eqref{eq:k3m-formula} for $m \ge 4$.

When $m = 3$, the \emph{only} boundary points where the criterion vanishes are the $\binom{3}{2} = 3$ rank-one double-contact points $q_{ij}$ ($1 \le i < j \le 3$) on $D = 0 \setminus \{\zeros\}$. Near $q_{ij}$ (with third page $k$), in local coordinates $(d, v, w)$ where $P_i = \mathrm{unit}\cdot(d - v^2)$, $P_j = \mathrm{unit}\cdot(d - w^2)$, and $P_k$ is a unit, $\omega_u$ is the differential of
\[
  u_0 \log d + u_i \log(d - v^2) + u_j \log(d - w^2) + A_u(d,v,w),
\]
with $A_u$ holomorphic. Clearing denominators in the $\partial_v$ and $\partial_w$ equations gives an invertible Jacobian $\diag(-2u_i, -2u_j)$ at $(0,0,0)$, solving uniquely for $v = d\,(A_u)_v(0)/(2u_i) + O(d^2)$ and $w = d\,(A_u)_w(0)/(2u_j) + O(d^2)$. Substituting into $d$ times the $\partial_d$ equation yields
\[
  (u_0 + u_i + u_j) + d\left[(A_u)_d(0) + \frac{(A_u)_v(0)^2}{4u_i} + \frac{(A_u)_w(0)^2}{4u_j}\right] + O(d^2) = 0.
\]
At $u_{\mathrm{HR}} = (-2,1,1,1)$, $u_0 + u_i + u_j = 0$, while varying $\gamma_k$ holding $(r_k,s_k)$ and pages $i,j$ fixed leaves $P_k|_{d=0}$ (hence $(A_{u_{\mathrm{HR}}})_v(0)$ and $(A_{u_{\mathrm{HR}}})_w(0)$) unchanged and shifts $(A_{u_{\mathrm{HR}}})_d(0)$ with nonzero derivative $1/P_k(q_{ij}) \ne 0$. For each pair $\{i,j\}$, the bracketed coefficient is algebraic and invariant under the independent sign changes of the two chosen square roots (its two first derivatives in those coordinates occur squared). The nonzero derivative in $\gamma_k$ therefore gives a nonempty Zariski open condition on $g$, so their intersection across all three pairs $\{1,2\}, \{1,3\}, \{2,3\}$ is a nonempty Zariski open subset of $\CC^9$. On this open set, for all nearby $u$ off the three hyperplanes $u_0+u_i+u_j=0$, the implicit function theorem produces exactly one simple local root per pair with $d \ne 0$ and $v,w = O(d)$ (whence $d - v^2 = d(1 + O(d)) \ne 0$ and $d - w^2 = d(1 + O(d)) \ne 0$, so the root genuinely belongs to $\mathcal{U}_g$) converging to each $q_{ij}$. Compactness excludes any other roots outside these three neighborhoods and the neighborhoods of the interior HR roots, by the same argument as for $m\ge4$. Hence $56 = -\chi(\mathcal{U}_g) = \eMLD(K_{3,3}) + 3$, giving $\eMLD(K_{3,3}) = 53$.
\end{proof}

\subsection{Classical Gaussian ML degree of \texorpdfstring{$K_{3,m}$}{K\_\{3,m\}}: Cayley four-nodal cubic and boundary analysis}
\label{subsec:gaussian-k3m}

We now prove the classical Gaussian formula \eqref{eq:k3m-gaussian-formula} of Theorem~\ref{thm:main-k3m}. In the Gaussian model on $K_{3,m}$, the prescribed covariances are the $3 + m$ diagonal variances and the $3m$ cross-covariances on the edges. Over the dense open set where the three left variances are nonzero, adjoining their square roots decomposes the data space as a product of $(\CC^*)^3$ and the normalized data slice where the three left variances equal $1$: dividing the three left rows and columns of $\Sigma$ by those square roots is an invertible diagonal congruence that scales $\det \Sigma$ by a nonzero constant, preserves all zero constraints on $\Sigma^{-1}$, and induces an invertible linear transformation on the missing covariance coordinates (preserving simplicity of critical points and nonvanishing of principal minors). Thus the generic likelihood degree on the normalized slice equals $\MLD(K_{3,m})$.

For $m = 1$ (one right vertex of variance $d_1 \ne 0$), vanishing of the three left off-diagonal entries of $\Sigma^{-1}$ forces the left Schur complement $S - v_1 v_1^\top / d_1$ to be diagonal, determining the three missing left covariances uniquely as $x = a_1 b_1 / d_1$, $y = a_1 c_1 / d_1$, $z = b_1 c_1 / d_1$, so $\MLD(K_{3,1}) = 1$. For $m = 2$, interchanging the two parts gives $K_{2,3}$: normalizing the two left variances to $1$ with single missing covariance $x$ reduces the determinant to $(1 - x^2)^{-2}\prod_{i=1}^3\bigl[d_i(1-x^2) - a_i^2 - b_i^2 + 2a_i b_i x\bigr]$, with six generic simple zeros and double poles at $x=\pm1$. Its logarithmic derivative has eight simple poles with residues $1$ at the zeros and $-2$ at the poles and behaves as $2/x + O(x^{-2})$ as $x \to \infty$, so its numerator is coprime to the denominator and has degree $7$, giving $\MLD(K_{3,2}) = 7$ (matching $\MLD(K_{2,3}) = 2\cdot 3 + 1 = 7$ \cite{GeometryML12}).

Assume henceforth in this subsection that $m \ge 3$. Write $g_i = (a_i, b_i, c_i, d_i)$ for the $i$-th normalized page datum, where $v_i = (a_i, b_i, c_i)^\top \in \CC^3$ is the cross-covariance column and $d_i \in \CC$ is the $i$-th right variance. In the three missing left covariances $(x, y, z) = (\Sigma_{12}, \Sigma_{13}, \Sigma_{23})$, define
\begin{equation}
\label{eq:gauss-S-D-P}
  \begin{aligned}
    S &:= \begin{pmatrix} 1 & x & y \\ x & 1 & z \\ y & z & 1 \end{pmatrix}, & \qquad
    D &:= \det S = 1 + 2xyz - x^2 - y^2 - z^2, \\
    Q_i &:= v_i^\top \adj(S) v_i, & \qquad P_i &:= d_i D - Q_i.
  \end{aligned}
\end{equation}
Here $\{D = 0\} \subset \AAf^3$ is the classical \emph{Cayley four-nodal cubic surface}, whose singular locus consists of the four rank-one correlation matrices $(x_0, y_0, z_0)$ equal to $(1,1,1)$, $(1,-1,-1)$, $(-1,1,-1)$, and $(-1,-1,1)$. Let $X^{\mathrm{G}} := \{D \ne 0\} \subset \AAf^3$, $Z_i^{\mathrm{G}} := \{P_i = 0\} \cap X^{\mathrm{G}}$, and $\mathcal{U}_g^{\mathrm{G}} := X^{\mathrm{G}} \setminus \bigcup_{i=1}^m Z_i^{\mathrm{G}}$. On $X^{\mathrm{G}}$, the Schur complement $M$ of $S$ in $\Sigma$ has diagonal entries $P_i / D$ and independent translated off-diagonal missing right covariances; stationarity $2(M^{-1})_{ij} = 0$ ($i < j$) uniquely sets $M = \diag(P_1/D, \dots, P_m/D)$ with nonsingular diagonal Hessian $-2/[(P_i/D)(P_j/D)]$, collapsing $\det \Sigma$ to $D^{1-m}\prod_{i=1}^m P_i$. By the Gaussian counterpart of Proposition~\ref{prop:generic-etale}, for generic normalized data $g \in \CC^{4m}$, $\MLD(K_{3,m})$ counts the distinct simple zeros in $\mathcal{U}_g^{\mathrm{G}}$ of $\omega_u = u_0\,d\log D + \sum_{i=1}^m u_i\,d\log P_i$ at $u = u_{\mathrm{G}} := (1-m, 1, \dots, 1)$. Moreover, taking the Schur complement of the top-left $2 \times 2$ pivot $\Delta := 1 - x^2$ yields the Gaussian Dodgson identity
\begin{equation}
\label{eq:gauss-dodgson}
  \Delta P_i = A_i D - p_i^2, \qquad
  A_i := d_i\Delta - a_i^2 - b_i^2 + 2a_i b_i x, \qquad
  p_i := -c_i\Delta + a_i(y - xz) + b_i(z - xy).
\end{equation}

\begin{lemma}[Finiteness criterion and generic-exponent length for Gaussian $K_{3,m}$]
\label{lem:gaussian-finite-map}
Let $m \ge 3$ and write $V = [v_1,\dots,v_m] \in \CC^{3 \times m}$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item The polynomial map $F^{\mathrm{G}} = (D, P_1, \dots, P_m) : \AAf^3 \to \AAf^{m+1}$ is a finite morphism if and only if $\rk V \ge 2$ and no two nonzero rows of $V$ are proportional (in particular, whenever every pair of rows of $V$ is linearly independent, with no condition on $d_1,\dots,d_m$).
  \item Whenever $F^{\mathrm{G}}$ is finite, $F^{\mathrm{G}}|_{\mathcal{U}_g^{\mathrm{G}}} : \mathcal{U}_g^{\mathrm{G}} \to (\CC^*)^{m+1}$ is finite, and for generic exponents $u \in \CC^{m+1}$ the zero scheme $Z(\omega_u) \subset \mathcal{U}_g^{\mathrm{G}}$ is finite of total length $-\chi(\mathcal{U}_g^{\mathrm{G}})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Replace $(D, P_1, \dots, P_m)$ by the linearly equivalent tuple $(D, Q_1, \dots, Q_m)$, where $\deg Q_i \le 2$. First suppose every pair of rows of $V$ is linearly independent. The cubic leading form of $D$ is $2xyz$, so any common projective zero at infinity lies on one of the three coordinate lines, say $z = 0$, where the quadratic leading form of $Q_i$ restricts to $-(b_i y - c_i x)^2$. Because rows $2$ and $3$ of $V$ are linearly independent, these binary linear forms have no common projective zero on $z = 0$ (including the coordinate vertices and the isotropic points $x^2 + y^2 = 0$). By cyclic symmetry, the homogenized equations of $D$ and $Q_1,\dots,Q_m$ have no common zero on $H_\infty \subset \PP^3$, so the closure of the graph of $F^{\mathrm{G}}$ in $\PP^3 \times \AAf^{m+1}$ misses $H_\infty \times \AAf^{m+1}$; hence $F^{\mathrm{G}}$ is proper and affine, therefore finite.

For the exact criterion on the remaining strata: if $\rk V \le 1$, all $Q_i$ are scalar multiples of a single polynomial, so $\dim F^{\mathrm{G}}(\AAf^3) \le 2$ and $F^{\mathrm{G}}$ is not finite; if two nonzero rows are proportional, say $c_i = \kappa b_i$ for all $i$ with $\kappa \in \CC^*$, then along the affine line $(x,y,z) = \bigl(s,\, \kappa s,\, \frac{1+\kappa^2}{2\kappa}\bigr)$ ($s \in \CC$) one has $D \equiv 1 - \bigl(\frac{1+\kappa^2}{2\kappa}\bigr)^2$ and $Q_i$ constant in $s$, so $F^{\mathrm{G}}$ has a $1$-dimensional fiber. Conversely, if exactly one row of $V$ vanishes—say $b_i = 0$ for all $i$ while rows $1$ and $3$ are linearly independent—the polynomial map $(x,y,z) \mapsto (U_1, W_1, T_1) := (x^2 - 1,\, z^2 - 1,\, y - xz)$ is finite, and $D = U_1 W_1 - T_1^2$ while $Q_i = -(a_i^2 W_1 + 2a_i c_i T_1 + c_i^2 U_1)$. Choosing two linearly independent columns $(a_i,c_i)^\top$, a basis change to those two vectors recovers the two diagonal entries of the $2 \times 2$ symmetric matrix $\begin{psmallmatrix} W_1 & T_1 \\ T_1 & U_1 \end{psmallmatrix}$ linearly from $(Q_i)$, while its determinant equals a nonzero constant times $D$, forcing the remaining off-diagonal entry to satisfy a monic quadratic equation over $\CC[D, Q_1, \dots, Q_m]$; thus $\CC[x,y,z]$ is integral over $\CC[D, P_1, \dots, P_m]$.

(b) Having established finiteness of $F^{\mathrm{G}}|_{\mathcal{U}_g^{\mathrm{G}}} : \mathcal{U}_g^{\mathrm{G}} \to (\CC^*)^{m+1}$, the exact-rank stratification and logarithmic Gauss--Bonnet argument of Lemma~\ref{lem:finite-map-euler}(a) apply verbatim to give $\operatorname{length} Z(\omega_u) = -\chi(\mathcal{U}_g^{\mathrm{G}})$.
\end{proof}

\begin{proposition}[Euler characteristics of Gaussian page strata]
\label{prop:gaussian-euler-pages}
For generic normalized Gaussian data $g \in \CC^{4m}$ ($m \ge 1$), one has $\chi(X^{\mathrm{G}}) = -1$, $\bigcap_{i \in I} Z_i^{\mathrm{G}} = \varnothing$ for $|I| \ge 4$, and for distinct $i,j,k$,
\[
  \chi(Z_i^{\mathrm{G}}) = 3, \qquad \chi(Z_i^{\mathrm{G}} \cap Z_j^{\mathrm{G}}) = -16, \qquad \chi(Z_i^{\mathrm{G}} \cap Z_j^{\mathrm{G}} \cap Z_k^{\mathrm{G}}) = 8.
\]
Consequently,
\begin{equation}
\label{eq:gauss-minus-chi}
  -\chi(\mathcal{U}_g^{\mathrm{G}}) = 1 + 3m + 16\binom{m}{2} + 8\binom{m}{3}.
\end{equation}
\end{proposition}

\begin{proof}
On $X^{\mathrm{G}} = \{D \ne 0\}$, $P_i = 0$ solves linearly and uniquely for the independent parameter $d_i = v_i^\top S^{-1} v_i$, so the universal $k$-page incidence in $X^{\mathrm{G}} \times (\CC^4)^k$ is smooth of dimension $3 + 3k$ mapping to $(\CC^4)^k$ of dimension $4k$: generic fibers are empty for $k \ge 4$ and smooth transverse complete intersections of codimension $k$ when nonempty for $k \le 3$.

\smallskip\noindent\emph{Separator ($k=0$).} Rewriting $D = (1 - x^2)(1 - y^2) - (z - xy)^2$ exhibits $\{D = 0\} \subset \AAf^3$ as a double cover of $\AAf^2_{(x,y)}$ branched along the union of the four affine lines $x = \pm 1$, $y = \pm 1$, which meet in $4$ double points and no triple points and hence have Euler characteristic $4\cdot 1 - 4 = 0$. Thus $\chi(D = 0) = 2 \cdot 1 - 0 = 2$ and $\chi(X^{\mathrm{G}}) = \chi(\AAf^3) - \chi(D = 0) = 1 - 2 = -1$.

\smallskip\noindent\emph{One page ($k=1$).} Equip $\CC^3$ with the standard symmetric bilinear form $u \cdot w = u^\top w$ and orthogonal group $O_3(\CC)$. Each $S \in X^{\mathrm{G}}$ is the Gram matrix of a unique $O_3(\CC)$-orbit of ordered bases $(p_1,p_2,p_3)$ of unit vectors ($p_\ell \cdot p_\ell = 1$), and $P_1 = 0$ says that the unique vector $q_1 \in \CC^3$ satisfying $p_\ell \cdot q_1 = v_{\ell 1}$ ($\ell = 1,2,3$) has $q_1 \cdot q_1 = d_1$ (this identification is algebraic on the orthogonal quotient since $S$ and $v_1$ determine the full $4 \times 4$ Gram matrix). Fixing $q_1 = \sqrt{d_1}\,e_3$ ($d_1 \ne 0$), each $p_\ell$ has axial coordinate $\alpha_\ell = v_{\ell 1}/\sqrt{d_1} \ne 0$, and rescaling its planar projection $(p_{\ell,1}, p_{\ell,2})/\alpha_\ell$ gives three planar vectors of independent generic squared norms $(A, B', C) = (d_1/v_{\ell 1}^2 - 1)_{\ell=1}^3$ such that $(p_1,p_2,p_3)$ spans $\CC^3$ if and only if these three planar points are non-collinear. By the exact same isotropic-plane genus-$1$ cubic computation as in the one-page step of Proposition~\ref{prop:euler-pages}, the non-collinear quotient modulo $O_2(\CC)$ has $\chi(Z_1^{\mathrm{G}}) = (0 - (-6))/2 = 3$. (Independently, $P_1 = d_1 \det(S - v_1 v_1^\top / d_1) = 0$ is affinely isomorphic to the Cayley cubic so $\chi(P_1 = 0) = 2$, while $\{D = P_1 = 0\}$ consists of the $4$ rank-one nodes together with the rank-two locus $\{[n] \in \PP^2 : v_1^\top n = 0\}$ minus its $7$ distinct intersections with $n_1 n_2 n_3 = 0$ and the four rank-one lines $(\pm 1, \pm 1, 1)\cdot n = 0$, giving $\chi(D = P_1 = 0) = 4 + (2 - 7) = -1$ and $\chi(Z_1^{\mathrm{G}}) = 2 - (-1) = 3$.)

\smallskip\noindent\emph{Two pages ($k=2$).} We give two independent proofs that $\chi(Z_1^{\mathrm{G}} \cap Z_2^{\mathrm{G}}) = -16$:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item \emph{Orthogonal $T$-fibration:} Including possibly dependent left triples $(p_1,p_2,p_3)$ alongside $(q_1,q_2)$ with $q_1^2 = d_1$, $q_2^2 = d_2$, project to $T := q_1 \cdot q_2 \in \AAf^1$. When $\delta := d_1 d_2 - T^2 \ne 0$, $(q_1,q_2)$ spans a nondegenerate plane, fixing the planar projection of each $p_\ell$ and leaving perpendicular squared height $(\delta - d_2 a_\ell^2 + 2T a_\ell b_\ell - d_1 b_\ell^2)/\delta$ (writing $a_\ell = v_{\ell 1}, b_\ell = v_{\ell 2}$). Generically the three numerator quadratics have $6$ distinct roots in $\CC \setminus \{\pm\sqrt{d_1 d_2}\}$. Away from these $8$ values of $T$ ($\chi = 1 - 8 = -7$), the $2^3 = 8$ height-sign choices modulo perpendicular reflection give $4$ classes; at each of the $6$ height-zero values there are $4 / 2 = 2$ classes. At the $2$ degenerate values $T = \pm\sqrt{d_1 d_2}$, $q_1$ and $q_2$ remain linearly independent (since $v_1, v_2$ are independent), so $w := q_2 - (T/d_1)q_1$ is a nonzero isotropic vector in $q_1^\perp$; $O(q_1^\perp)$ acts transitively on nonzero isotropic vectors with trivial stabilizer, fixing $w = (1,0)$ in isotropic coordinates $uv$ and uniquely determining each $p_\ell$ from $p_\ell \cdot w = b_\ell - (T/d_1)a_\ell \ne 0$ and $p_\ell^2 = 1$ ($1$ class per value). Thus the unrestricted Gram orbit space (spanning $\CC^3$ everywhere) has $\chi = 4(1 - 8) + 6\cdot 2 + 2\cdot 1 = -14$. Dependent left triples satisfy $S k = \zeros$ for the unique kernel direction $k := v_1 \times v_2 \in (\CC^*)^3$, which with $\diag(S) = \ones$ uniquely determines the rank-two point
  \begin{equation}
  \label{eq:gauss-double-contact}
    q_{12} := \left(\frac{k_3^2 - k_1^2 - k_2^2}{2 k_1 k_2},\, \frac{k_2^2 - k_1^2 - k_3^2}{2 k_1 k_3},\, \frac{k_1^2 - k_2^2 - k_3^2}{2 k_2 k_3}\right) \in \{D = 0\}_{\mathrm{reg}}.
  \end{equation}
  Over $q_{12}$, $(p_1,p_2,p_3)$ spans a nondegenerate plane fixing the planar projections of $q_1, q_2$ with nonzero transverse squared norms; their $2 \times 2$ transverse signs modulo reflection contribute $2$ classes, leaving $\chi(Z_1^{\mathrm{G}} \cap Z_2^{\mathrm{G}}) = -14 - 2 = -16$.
  \item \emph{Projective $(3,2)$ nodal curve:} Homogenizing $P_1/d_1 = 0$ (degree $3$) and $P_2/d_2 - P_1/d_1 = 0$ (degree $2$) in $\PP^3$ defines a reduced complete-intersection curve $\overline{C}$ of arithmetic genus $p_a(\overline{C}) = 1 + \frac{1}{2}\cdot 3\cdot 2(3 + 2 - 4) = 4$. On $H_\infty = \{t = 0\}$, $\{2xyz = 0\}$ meets the quadratic difference in $2$ distinct non-vertex points on each of the $3$ coordinate lines ($6$ smooth transverse points at infinity). On $\{D = 0, t = 1\}$, $\overline{C}$ meets the $4$ Cayley nodes smoothly (by independent linear terms in \eqref{eq:cayley-node-local}) and meets $\{D = 0\}_{\mathrm{reg}}$ solely at $q_{12}$, where the local normal forms $D - V_1^2 = D - V_2^2 = 0$ cut out a single ordinary node ($V_1 = \pm V_2$). Since $\overline{C} \cap X^{\mathrm{G}}$ is smooth by the incidence argument, $\overline{C}$ has $\chi(\overline{C}) = 2(1 - p_a(\overline{C})) + 1 = -5$. Removing the $6$ points at infinity and the $5$ finite points on $\{D = 0\}$ again gives $\chi(Z_1^{\mathrm{G}} \cap Z_2^{\mathrm{G}}) = -5 - 6 - 5 = -16$.
\end{enumerate}

\smallskip\noindent\emph{Three pages ($k=3$).} Consider the projective $(3,2,2)$ system $P_1/d_1 = P_2/d_2 - P_1/d_1 = P_3/d_3 - P_1/d_1 = 0$ in $\PP^3$. On $z = t = 0$, the two quadratic differences restrict up to sign to $(b_j y - c_j x)^2/d_j - (b_1 y - c_1 x)^2/d_1$ ($j = 2,3$), which have no common projective root for general data (and similarly on $x=t=0$ and $y=t=0$). On $\{D = 0\}_{\mathrm{reg}}$, $P_i = 0$ requires $v_i \cdot \ker S = 0$, impossible simultaneously for three linearly independent vectors $v_1, v_2, v_3$. At each of the $4$ rank-one Cayley nodes $(x_0, y_0, z_0) = (\pm 1, \pm 1, x_0 y_0)$, setting $X_0 = 1 - x^2$, $L = z - xy$, $Y_0 = 1 - y^2$ ($\det\frac{\partial(X_0,L,Y_0)}{\partial(x,y,z)} = -4 x_0 y_0 = \pm 4 \ne 0$) and eliminating the first left row gives the exact identity
\begin{equation}
\label{eq:cayley-node-local}
  D = X_0 Y_0 - L^2, \qquad
  P_i = (d_i - a_i^2)D - r_i^2 Y_0 + 2 r_i s_i L - s_i^2 X_0 \qquad
  (r_i := b_i - a_i x,\ s_i := c_i - a_i y).
\end{equation}
At the node, the three linear tangent forms of $P_1, P_2, P_3$ are the quadratic Veronese images of three distinct projective directions $[r_i(0) : s_i(0)]$, hence are linearly independent, so each node has intersection multiplicity $1$. By Bézout's theorem and generic transversality on $X^{\mathrm{G}}$, $|Z_1^{\mathrm{G}} \cap Z_2^{\mathrm{G}} \cap Z_3^{\mathrm{G}}| = 3 \cdot 2 \cdot 2 - 4 = 8$. Inclusion--exclusion yields \eqref{eq:gauss-minus-chi}.
\end{proof}

\begin{proof}[Proof of \eqref{eq:k3m-gaussian-formula} in Theorem~\ref{thm:main-k3m}]
Compactify $\AAf^3_{(x,y,z)} \subset \PP^3_{[x:y:z:t]}$ by blowing up the four finite Cayley nodes $(\epsilon,\delta,\epsilon\delta)$, $\epsilon,\delta\in\{\pm1\}$, and sequentially blowing up the strict transforms of the three coordinate lines $\{t = x = 0\}$, $\{t = y = 0\}$, $\{t = z = 0\}$ at infinity. Complete coordinate-chart verifications for every stratum at $u_{\mathrm{G}} = (1-m, 1, \dots, 1)$ ($m \ge 3$) are recorded in Appendix~\ref{app:blowup-charts} (Sections~A.7--A.10); we summarize the residues here:
\begin{itemize}[leftmargin=1.8em]\sloppy
  \item \emph{Finite points with $D \ne 0$:} Passing pages ($1 \le j \le 3$) are transverse; $P_i\partial_{P_i}$ gives $1 \ne 0$.
  \item \emph{Smooth rank-two locus $\{D = 0\}_{\mathrm{reg}}$:} Covered by the three pivots $1 - x^2 \ne 0$, $1 - y^2 \ne 0$, $1 - z^2 \ne 0$. Setting $\xi = (y - xz)/\Delta$, $\eta = (z - xy)/\Delta$ ($\ker S = (\xi,\eta,-1)^\top$), the six kernel points with a zero coordinate are missed by general page contacts $v_i \cdot k = 0$, so $(D, \xi, \eta)$ are local analytic coordinates at contacts ($\partial_x D|_{(\xi,\eta)} = -2\Delta\xi\eta \ne 0$). If $0$ pages pass, $D\partial_D$ gives $1 - m \ne 0$. If $j \in \{1,2\}$ pages pass with $A_i \ne 0$ (at most two curves $v_i \cdot k = 0$ meet, transversely at $q_{ij}$ of \eqref{eq:gauss-double-contact}), setting $V_i = p_i/\sqrt{A_i}$ gives $P_i = \mathrm{unit}\cdot(D - V_i^2)$ and $V = 2D\partial_D + \sum V_i\partial_{V_i}$ yields $2(1 - m + j)$, nonzero for all $m \ge 4$ and vanishing \emph{only} at $m = 3, j = 2$. At isolated points where $D = p_i = A_i = 0$, $(D, p_i, A_i)$ are local coordinates with $\Delta P_i = A_i D - p_i^2$, and $V = 3D\partial_D + 2p_i\partial_{p_i} + A_i\partial_{A_i}$ gives $3(1 - m) + 4 = 7 - 3m \ne 0$.
  \item \emph{Four rank-one Cayley nodes:} By \eqref{eq:cayley-node-local}, the $4 \times 4$ bag $\Sigma_{\{1,2,3,v_i\}}$ has rank $3$, so $\ord D = 2$ and $\ord P_i = 1$ on the exceptional plane $E_{\mathrm{node}} \cong \PP^2$, where $D'$ is a smooth conic and $P_i'$ are $m$ distinct tangent lines. Both away from tangency and in local tangency coordinates $(\rho, e, V)$ where $D = \rho^2 e$ and $P_i = \rho\cdot\mathrm{unit}\cdot(e - V^2)$, $\rho\partial_\rho$ gives $2(1-m) + m = 2 - m \ne 0$.
  \item \emph{Plane at infinity and blown-up coordinate lines:} Away from $xyz = 0$ on $t = 0$, $\ord_H D = \ord_H P_i = -3$, giving residue $-3\sum_{i=0}^m u_{\mathrm{G},i} = -3 \ne 0$. Blowing up a coordinate line (e.g.\ $t = G = 0$ near $x=1, z=t=0, y\ne 0$ where $G = \widetilde{D}$) produces an exceptional divisor of order $-2$ on $D$ and $P_i$, hence residue $-2\cdot 1 = -2 \ne 0$ (using the homogeneous pivot identity $\Delta_t H_i = R_i G + (p_i^h)^2$ in Section~A.9 to resolve page-separator tangencies at $y = c_i/b_i$, and sequential two-line blow-up charts in Section~A.10 above the three coordinate vertices, where every exceptional divisor again has residue $-2$ or $-3$).
\end{itemize}

For $m \ge 4$, no boundary residue vanishes, so compactness of the blown-up $\PP^3$, Lemma~\ref{lem:gaussian-finite-map}(b), and Proposition~\ref{prop:gaussian-euler-pages} yield $\MLD(K_{3,m}) = -\chi(\mathcal{U}_g^{\mathrm{G}}) = 1 + 3m + 16\binom{m}{2} + 8\binom{m}{3}$.

For $m = 3$, only the $\binom{3}{2} = 3$ smooth rank-two double-contact points $q_{ij}$ of \eqref{eq:gauss-double-contact} have vanishing residue $2(1 - 3 + 2) = 0$. Near $q_{ij}$ (with third page $k$), in centered local coordinates $(D, V, W)$ where $P_i = \mathrm{unit}\cdot(D - V^2)$, $P_j = \mathrm{unit}\cdot(D - W^2)$, and $\omega_u = u_0\,d\log D + u_i\,d\log(D - V^2) + u_j\,d\log(D - W^2) + dA_u$ with $A_u$ holomorphic, eliminating $V = D(A_u)_V(0)/(2u_i) + O(D^2)$ and $W = D(A_u)_W(0)/(2u_j) + O(D^2)$ as in Section~\ref{subsec:k3m-hr-boundary} reduces $D$ times the $\partial_D$-equation to
\[
  (u_0 + u_i + u_j) + D\left[(A_u)_D(0) + \frac{(A_u)_V(0)^2}{4u_i} + \frac{(A_u)_W(0)^2}{4u_j}\right] + O(D^2) = 0.
\]
Holding pages $i,j$ and $v_k$ fixed while varying the remaining right variance $d_k$ leaves the coordinates $(D,V,W)$ and the tangential derivatives $(A_{u_{\mathrm{G}}})_V(0)$ and $(A_{u_{\mathrm{G}}})_W(0)$ unchanged while shifting $(A_{u_{\mathrm{G}}})_D(0)$ with derivative $1/P_k(q_{ij}) \ne 0$ (since $\partial_{d_k} P_k = D$). Thus the sign-invariant algebraic bracket is nonzero across all three pairs on a dense Zariski open subset of $\CC^{12}$, absorbing exactly one simple root in $\mathcal{U}_g^{\mathrm{G}}$ at each $q_{12}, q_{13}, q_{23}$ as $u \to u_{\mathrm{G}} = (-2,1,1,1)$. Hence $\MLD(K_{3,3}) = 66 - 3 = 63$.
\end{proof}

\subsection{Eventual exact polynomiality for \texorpdfstring{$K_{r,m}$}{K\_\{r,m\}}: proof of Theorem~\ref{thm:main-krm-poly}}
\label{subsec:fixed-r-poly}

Before specializing to $K_{r,m}$, we isolate the general boundary-residue mechanism controlling growing families of conditional-variance pages on a fixed core variety.

\begin{lemma}[Uniform boundary-residue nonvanishing for algebraic page families]
\label{lem:uniform-page-residues}
Let $X$ be a smooth irreducible complex affine variety of dimension $k \ge 1$, let $D \in \mathcal{O}(X)^\times$ be a nonvanishing regular function on $X$, and let $\Theta = \AAf^{q-1} \times \AAf^1$ parameterize a polynomial family of regular functions $L_\theta \in \mathcal{O}(X)$, $\theta = (b,c) \in \Theta$, satisfying:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item $L_{(b,c)} = c - \Phi_b$, where $(x,b) \mapsto \Phi_b(x)$ is regular on $X \times \AAf^{q-1}$; and
  \item $W := \operatorname{span}_{\CC}\{L_\theta : \theta \in \Theta\} \subset \mathcal{O}(X)$ is finite-dimensional (with $1 \in W$), and under the evaluation morphism $\mathrm{ev}_W : X \to \PP(W^*)$ with projective closure $Z := \overline{\mathrm{ev}_W(X)} \subseteq \PP(W^*)$ and hyperplane sections $h, H_\theta \in H^0(Z,\mathcal{O}(1))$ representing $1, L_\theta$ ($L_\theta = H_\theta / h$), the function $D^{-1}$ extends to a regular function $\psi \in \mathcal{O}(Z \cap \{h \ne 0\})$ such that $\mathrm{ev}_W$ maps $X$ isomorphically onto $Z \cap \{h \ne 0,\ \psi \ne 0\}$.
\end{enumerate}
Fix a smooth projective modification $\pi : Y \to Z$ isomorphic over $X$ such that $E := Y \setminus X$ is a simple normal crossings divisor, and pull $h, H_\theta$ back to $Y$. Then:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item For every $m \ge 1$ and generic $(\theta_1,\dots,\theta_m) \in \Theta^m$, at most $k$ of the sections $H_{\theta_1},\dots,H_{\theta_m}$ vanish at any point $y \in Y$, and $k$ generic page hyperplanes miss $Z \setminus X$ altogether.
  \item On $\{h \ne 0\} \subset Y$, generic pages $\{L_{\theta_i} = 0\}$ contain no component of $E$ and meet every SNC stratum of $E$ (including $X = Y \setminus E$) and one another transversely in simple normal crossings. For $\omega := d\log D + \sum_{i=1}^m d\log L_{\theta_i}$, every component $E_\alpha$ of $E$ meeting $\{h \ne 0\}$ has $\operatorname{res}_{E_\alpha}(\omega) = \ord_{E_\alpha}(D) = -\ord_{E_\alpha}(\psi) < 0$, while each page $\{L_{\theta_i} = 0\}$ has $\operatorname{res}(\omega) = +1$.
  \item There exists a finite integer $M \ge \max(\dim W, 1)$ (depending only on $(X, D, \{L_\theta\})$ and independent of $m$) such that for every $m \ge M$ and generic $(\theta_1,\dots,\theta_m) \in \Theta^m$, no sequence of zeros in $\mathcal{U}_m := X \setminus \bigcup_{i=1}^m \{L_{\theta_i} = 0\}$ of $\omega_{\tilde{u}} := \tilde{u}_0\,d\log D + \sum_{i=1}^m \tilde{u}_i\,d\log L_{\theta_i}$ as $\tilde{u} \to (1,1,\dots,1)$ can accumulate anywhere on $Y \setminus \mathcal{U}_m$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Because $\{L_\theta : \theta \in \Theta\}$ spans $W$, at every $y \in Y$ the vanishing $H_\theta(y) = 0$ is a nonzero polynomial equation on the irreducible affine space $\Theta$. Hence for any $(k+1)$-subset of $\{1,\dots,m\}$, the universal incidence over $Y$ has codimension $\ge k + 1 > k = \dim Y$ in $\Theta^m$, so its projection to $\Theta^m$ has proper Zariski closure. Similarly, since $\dim(Z \setminus X) \le k - 1$, $k$ generic page hyperplanes have empty intersection on $Z \setminus X$.

(b) On $\{h \ne 0\} \subset Y$, $L_{(b,c)} = c - \Phi_b$ has partial derivative $1$ with respect to its independent intercept $c$, so for every subset of pages and every SNC stratum of $E$ (including $X = Y \setminus E$), the universal incidence over that stratum is smooth and its generic fiber is smooth and transverse (or empty). By~(ii), $\psi$ is regular on $Z \cap \{h \ne 0\}$ and vanishes precisely on $(Z \cap \{h \ne 0\}) \setminus X$, so every component $E_\alpha$ of $E$ meeting $\{h \ne 0\}$ satisfies $\ord_{E_\alpha}(D) = -\ord_{E_\alpha}(\psi) < 0$; since generic pages contain no component of $E$, $\operatorname{res}_{E_\alpha}(\omega) = \ord_{E_\alpha}(D) < 0$ and $\operatorname{res}_{\{L_{\theta_i}=0\}}(\omega) = +1$.

(c) For each $0 \le j \le k$, let $\mathbb{L}_j := \CC(\Theta^j)$ be the function field of $\Theta^j$, and apply Hironaka's embedded resolution \cite{hironaka1964resolution} over $\mathbb{L}_j$ to $(Y_{\mathbb{L}_j},\, E_{\mathbb{L}_j} + \sum_{\nu=1}^j \operatorname{div}(H_{\theta_\nu}))$, obtaining a projective modification $\pi_j : \widetilde{Y}_j \to Y_{\mathbb{L}_j}$ whose total boundary has simple normal crossings over $\mathbb{L}_j$. Across all irreducible boundary components $T$ of $\widetilde{Y}_j$ with $b_T := \ord_T(h) > 0$, record the finitely many integer pairs $(a_T, b_T)$ where $a_T := \ord_T(D) + \sum_{\nu=1}^j \ord_T(H_{\theta_\nu})$. Spreading out $\pi_j$ (and its finite sequence of smooth-center blow-ups and divisor multiplicities) over a nonempty Zariski open subset $\Omega_j \subseteq \Theta^j$ yields, by generic smoothness in characteristic zero, a smooth family over $\Omega_j$ with relative simple normal crossings boundary whose fiber $\widetilde{Y}_{\boldsymbol{\theta}} \to Y$ over every $\boldsymbol{\theta} \in \Omega_j$ is a log resolution of $E \cup \bigcup_{\nu=1}^j \{H_{\theta_\nu} = 0\}$ carrying the exact same divisor orders $(a_T, b_T)$. Fix an integer $M \ge \max(\dim W, 1)$ strictly exceeding every ratio $a_T / b_T$ across these $k + 1$ finite lists ($0 \le j \le k$).

Now fix any $m \ge M$, and intersect the nonempty Zariski open locus of parts~(a)--(b) in $\Theta^m$ with the finitely many Zariski open preimages $\mathrm{pr}_I^{-1}(\Omega_{|I|})$ over all subsets $I \subseteq \{1,\dots,m\}$ with $|I| \le k$. On this nonempty Zariski open subset $\Omega^{(m)} \subseteq \Theta^m$, suppose zeros $p_\nu \in \mathcal{U}_m$ of $\omega_{\tilde{u}_\nu}$ ($\tilde{u}_\nu \to \tilde{u}_{\mathrm{stat}} := (1,\dots,1)$) converged in $Y$ to $y \in Y \setminus \mathcal{U}_m$. If $h(y) \ne 0$, part~(b) gives a nonzero SNC residue at $y$ (either $\ord_{E_\alpha}(D) < 0$ on $E$ or $+1$ on a deleted page inside $X$). If $h(y) = 0$, set $I := \{i : H_{\theta_i}(y) = 0\}$; then $|I| \le k$ by~(a), $(\theta_i)_{i \in I} \in \Omega_{|I|}$, and $H_{\theta_i}$ is a local unit near $y$ for all $i \notin I$. Lifting $p_\nu$ to a cluster point $\tilde{y} \in \widetilde{Y}_{(\theta_i)_{i \in I}}$ over $y$ by properness, $h(\tilde{y}) = 0$ forces $b_T = \ord_T(h) > 0$ on at least one SNC boundary component $T$ through $\tilde{y}$, where $\operatorname{res}_T(\omega_{\tilde{u}_{\mathrm{stat}}}) = a_T - m b_T < 0$. In local SNC coordinates, a nonvanishing logarithmic residue precludes $\omega_{\tilde{u}_\nu}(p_\nu) = 0$ for $\nu \gg 0$, a contradiction.
\end{proof}

Fix $r \ge 2$ and set $k = \binom{r}{2}$. We now prove Theorem~\ref{thm:main-krm-poly} simultaneously for both models.

\begin{proof}[Proof of Theorem~\ref{thm:main-krm-poly}]
\emph{Step 1: Unified left coordinates and conditional variances.}
In the Gaussian model, normalize the $r$ left variances to $1$ by diagonal congruence as in Section~\ref{subsec:gaussian-k3m}, and let $S \in \SSym^r(\CC)$ have $\diag(S) = \ones$ and $k$ free off-diagonal entries. In the \HR{} model, root at left vertex $0$, set $p = r - 1$, and let $S \in \SSym^p(\CC)$ have $k = \binom{p+1}{2}$ free rooted Gram entries $S_{ab} = \frac{1}{2}(\gamma_{0a} + \gamma_{0b} - \gamma_{ab})$ ($1 \le a \le b \le p$). Set $D := \det S$, $A := S^{-1}$, and $X := \{S \in \AAf^k : D \ne 0\}$. Parameterize each right vertex's prescribed data $\theta = (b, c)$ by cross-covariances $b \in \CC^r$ and right variance $c \in \CC$ (Gaussian), or by $c = \gamma_{0i} \in \CC$ and $b_a = c - \gamma_{ai}$ ($1 \le a \le p$, \HR{}), so the components of $(b,c)$ are independent affine data coordinates. The conditional variance of page $\theta = (b,c)$ on $X$ is
\begin{equation}
\label{eq:fixed-r-pages}
  L_{b,c}^{\mathrm{G}} := c - b^\top A b, \qquad
  L_{b,c}^{\mathrm{HR}} := c - \tfrac{1}{4}(s + b)^\top A(s + b), \quad s := \diag(S).
\end{equation}
For $m$ pages $\theta_1,\dots,\theta_m$, set $L_i := L_{\theta_i}$ and $\mathcal{U}_{r,m} := X \setminus \bigcup_{i=1}^m \{L_i = 0\}$. Let $V$ have columns $b_i$ (Gaussian) or $(s+b_i)/2$ (\HR{}). Completing the covariance or rooted Gram matrix by $\Sigma = \begin{psmallmatrix} S & V \\ V^\top & V^\top A V + \diag(L_i) \end{psmallmatrix}$ makes all right-right off-diagonal precisions zero with transverse log-determinant Hessian $\diag(-2/(L_iL_j))_{i<j}$ and gives $\det \Sigma = D \prod_{i=1}^m L_i$. By Proposition~\ref{prop:generic-etale} (and its Gaussian analogue), for generic page data, all $d_r(m)$ valid critical points lie in $\mathcal{U}_{r,m}$, are simple, and coincide with the zeros on $\mathcal{U}_{r,m}$ of $\omega := d\log D + \sum_{i=1}^m d\log L_i$.

\smallskip\noindent\emph{Step 2: Euler polynomial and positivity of $\chi_k$.}
For $0 \le j \le k$, let $\chi_j := \chi\bigl(\{S \in X : L_1 = \dots = L_j = 0\}\bigr)$ for $j$ generic independent pages (well-defined by constructibility of the complex topological Euler characteristic in algebraic families \cite{macpherson1974chern}, with $\chi_0 = \chi(X)$). Because $L_i = 0$ solves uniquely for its independent intercept $c_i$, the $j$-page universal incidence is a smooth graph over $X \times (\CC^{\dim b})^j$ of dimension $k + j\dim b$ mapping to $(\CC^{\dim b + 1})^j$ of dimension $j(\dim b + 1)$; hence intersections of $> k$ generic pages are empty, and inclusion--exclusion gives $(-1)^k\chi(\mathcal{U}_{r,m}) = P_r(m) = \sum_{j=0}^k (-1)^{k+j}\chi_j\binom{m}{j}$ for every $m \ge 1$. At $j = k$, we verify dominance of the incidence projection by exhibiting a point over $S = I$ with invertible $k \times k$ differential in $S$: in the Gaussian model, taking the $k$ vectors $b_{\alpha\beta} = e_\alpha + e_\beta$ ($1 \le \alpha < \beta \le r$) gives $d_S L_{b_{\alpha\beta},c}|_{S=I} = 2\,dS_{\alpha\beta}$; in the \HR{} model, writing $w = \frac{1}{2}A(s + b)$ gives $d_S L_{b,c} = w^\top(dS)w - w^\top \diag(dS)$, and choosing $w = 2e_a$ ($1 \le a \le p$) and $w = e_a + e_b$ ($1 \le a < b \le p$) with $b = 2w - \ones$ yields $2\,dS_{aa}$ and $2\,dS_{ab}$. Choose the intercepts $c=b^\top b$ or $c=w^\top w$, respectively, to pass through $I$. Since the irreducible $k$-page incidence and target parameter space have equal dimension, the generic fiber is nonempty, finite, and reduced, proving $\chi_k > 0$.

\smallskip\noindent\emph{Step 3: Verification of Lemma~\ref{lem:uniform-page-residues} and $\chi_k = \deg Z$.}
Hypothesis~(i) of Lemma~\ref{lem:uniform-page-residues} holds by \eqref{eq:fixed-r-pages}. For~(ii), $W = \operatorname{span}_{\CC}\{L_{b,c}\}$ is spanned by $\{1, (A_{\alpha\beta})_{\alpha\le\beta}\}$ in the Gaussian model and by $\{1, (A_{ab})_{a\le b}, (As)_a, s^\top As\}$ in the \HR{} model (via polarization in $b$ and varying $c$), so $\dim W \le \binom{r+1}{2} + 1$. On $Z \cap \{h \ne 0\}$, all entries of $A$ are regular, $\psi := \det A$ extends $D^{-1}$ regularly, and $Z \cap \{h \ne 0,\ \det A \ne 0\} = X$ with regular inverse $S = A^{-1}$ (cut out on $\{h \ne 0, \det A \ne 0\}$ by $\diag(A^{-1}) = \ones$ in the Gaussian case and by the graph equations for $As$ and $s^\top As$ in the \HR{} case). By Hironaka's theorem \cite{hironaka1964resolution}, choose a smooth SNC modification $Y \to Z$ isomorphic over $X$. By Lemma~\ref{lem:uniform-page-residues}(a) and Step~2, $k$ generic page hyperplanes in $\PP(W^*)$ miss $Z \setminus X$ and meet $X$ transversely in $\chi_k$ reduced points, so $\chi_k = \deg Z$, and Lemma~\ref{lem:uniform-page-residues}(c) supplies the uniform threshold $M_r := M \ge \max(\dim W, 1)$.

\smallskip\noindent\emph{Step 4: Very affine closed immersion, non-escape, and all-$m$ bounds.}
Whenever $m \ge \dim W$, generic functions $L_1,\dots,L_m$ span $W$, so the torus map $\mathcal{U}_{r,m} \to (\CC^*)^{m+1}$, $S \mapsto (D, L_1, \dots, L_m)$, is a \emph{closed immersion} (its image coordinate ring contains $W$, hence all entries of $A$, $D$, $S = D\adj(A)$, $D^{-1}$, and $L_i^{-1}$). By Huh's theorem for smooth closed very affine varieties \cite[Theorem~1]{huh2013maximum}, for generic torus exponents $\tilde{u} \in \CC^{m+1}$ the $1$-form $\omega_{\tilde{u}}$ has $(-1)^k\chi(\mathcal{U}_{r,m}) = P_r(m)$ critical points on $\mathcal{U}_{r,m}$, all simple (yielding $d_r(m) \le P_r(m)$ for all $m \ge \dim W$ by persistence of the $d_r(m)$ simple statistical roots at $\tilde{u}_{\mathrm{stat}} = (1,\dots,1)$). For $m \ge M_r$ and page tuples chosen as in Lemma~\ref{lem:uniform-page-residues}(c) (also in the generic open loci of Steps~1--2), compactness of $Y$, non-accumulation on $Y \setminus \mathcal{U}_{r,m}$, and the implicit function theorem around the isolated simple roots in $\mathcal{U}_{r,m}$ give $d_r(m) = P_r(m)$.

Finally, for arbitrary $m \ge 1$, each polynomial bag determinant $P_i = D L_i$ has total degree $\le r$, while $\deg D \le r$ (Gaussian) and $\deg D \le r - 1$ (\HR{}). Clearing denominators in $\omega = 0$ yields $k$ polynomial score numerators of degree at most $\deg D + mr - 1$ (namely $r(m+1)-1$ and $rm+r-2$). Because the $d_r(m)$ valid statistical critical points on $\mathcal{U}_{r,m}$ are isolated and simple, they persist under small generic polynomial perturbations of the $k$ equations, so Bézout's theorem in $\PP^k$ bounds their number by $(r(m+1)-1)^k$ and $(rm+r-2)^k$.
\end{proof}

%======================================================================
\section{Projective Certificates, Small-Graph Census, and Corrections to Uhler (2012)}
\label{sec:certificates}
%======================================================================

While Theorem~\ref{thm:main-k3m} determines both $\eMLD(K_{3,m})$ and $\MLD(K_{3,m})$ geometrically for all $m \ge 1$, general graphs without small chordal fill-in require certified symbolic methods in characteristic zero. Notice that isolated valid simple roots at a rational specialization give a generic lower bound by étale persistence. At a finite-field specialization one also needs a liftable square system, as in Proposition~\ref{prop:polar-cert} below. These counts alone do not yield a generic upper bound, because special fibers in affine coordinates can lose roots to infinity or to the determinantal boundary. Here we formulate a rigorous characteristic-zero upper- and lower-bound certification protocol via projective polar syzygies, give an independent algebraic proof of $\eMLD(K_{3,4}) \le 122$, and present our census of connected graphs on $n \le 7$ vertices (proving Theorem~\ref{thm:main-structural-census}(c)).

\subsection{Projective polar upper bounds and Hensel-lifted lower bounds}

Let $G = (V,E)$ be connected with $n\ge2$; the one-vertex graph is covered by the chordal base case. Set $f(w)=\det K(w)$ on $\CC^s$. In the \HR{} model $s=|E|$ and $K(w)$ is the rooted concentration matrix. In the Gaussian model $s=|E|+|V|$ and $K(w)$ is the sparse concentration matrix with $K_{ij}=K_{ji}=w_{ij}$ on edges and $K_{ii}=w_i$. The corresponding Gaussian polar target is $\big((2\Sigma_{ij})_{ij\in E},(\Sigma_{ii})_{i\in V}\big)$ in the edge-first order used in the certificates. Write $F(w) = (\partial_{w_1} f, \dots, \partial_{w_s} f)$. Because $f$ is homogeneous of degree $r$ ($r = n-1$ for \HR{}, $r = n$ for Gaussian), $F$ is homogeneous of degree $r - 1$, $w^\top F(w) = r\,f(w)$ by Euler's identity, and $F(w)/f(w)$ is homogeneous of degree $-1$. Consequently, on $\{f(w) \ne 0\}$, every projective solution $[w] \in \PP^{s-1}$ to $[F(w)] = [u]$ lifts to a unique affine point $w' \in \CC^s$ satisfying $F(w')/f(w') = u$ (specifically, if $w$ is normalized by $u^\top w = 1$, Euler's identity gives $F(w)/f(w) = r\,u$, so $w' = r\,w$), and the generic fiber cardinality of $F/f$ equals the generic degree of the rational polar map $[w] \dashrightarrow [F(w)]$ on $\PP^{s-1} \setminus V(f)$.

\begin{proposition}[Characteristic-zero projective and RUR certification]
\label{prop:polar-cert}
Let $A(w) \in \ZZ[w]^{s \times t}$ be a chosen matrix whose columns are homogeneous syzygies of $F(w)$ over $\QQ[w]$, satisfying $F(w)^\top A(w) = \zeros$ identically in $\ZZ[w]$ (note $A(w)$ need not generate the full syzygy module for upper bounds). For formal target variables $u = (u_1,\dots,u_s)$, define the homogeneous ideal in $\QQ(u)[w]$:
\begin{equation}
\label{eq:polar-ideal}
  J(u) := \bigl\langle u^\top A(w),\ u_1 F_i(w) - u_i F_1(w) \ (2 \le i \le s)\bigr\rangle.
\end{equation}
Fix an integer target $u_* \in \ZZ^s$ and a prime $p > r$ with $u_{*,1} \not\equiv 0 \pmod{p}$, and let $J_* \subseteq \FF_p[w]$ be the specialization of the generators of $J(u)$ at $(p, u_*)$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \emph{(Generic upper bound via Hilbert polynomial.)} Suppose $Z_{\mathrm{base}}(u) \subset V(F) \subset \PP^{s-1}_{\overline{\QQ(u)}}$ is a reduced closed subscheme contained in $\Proj(\overline{\QQ(u)}[w]/J(u))$ and disjoint from $\{f \ne 0\}$, with Hilbert polynomial $P_{\mathrm{base}}(k)$. If $\FF_p[w]/J_*$ has Hilbert polynomial $P_*(k) = P_{\mathrm{base}}(k) + D$ for $k \gg 0$ (in particular, if $\dim \FF_p[w]/J_* = 1$ of multiplicity $D$ and $Z_{\mathrm{base}} = \varnothing$), then the generic degree $d$ of $[w] \dashrightarrow [F(w)]$ in characteristic zero satisfies $d \le D$.
  \item \emph{(Generic lower bound via Hensel lifting.)} Let $I_{\mathrm{open}} := \bigl((J_* + \langle u_*^\top w - 1\rangle) : f^\infty\bigr) \subseteq \FF_p[w]$. If $\dim_{\FF_p}(\FF_p[w]/I_{\mathrm{open}}) = d_0$ and $I_{\mathrm{open}} \cap \FF_p[w_s] = \langle h(w_s)\rangle$ for a squarefree univariate polynomial $h$ of degree $d_0$, then $d \ge d_0$ in characteristic zero.
  \item \emph{(Generic lower bound via chordal reciprocal RUR.)} In dual chordal-completion coordinates $x = (x_1,\dots,x_k)$ with active clique and separator determinants $\{D_A(x)\}_{A \in \mathcal{B}}$ and reciprocal variables $y = (y_A)_{A \in \mathcal{B}}$, let $G_{\mathrm{rec}}(x,y) = \zeros$ be the square polynomial system of size $N_{\mathrm{var}} = k + |\mathcal{B}|$ consisting of $y_A D_A(x) - 1 = 0$ ($A \in \mathcal{B}$) and $\sum_{A \in \mathcal{B}} w_A y_A \partial_{x_j} D_A(x) = 0$ ($1 \le j \le k$) at integer data. Assume that each inactive clique or separator determinant, which is constant in $x$, is nonzero at these data. Nonzero integer contents of the active determinants may be removed, with the reciprocal variables scaled accordingly. Suppose $h(T), \delta(T) \in \ZZ[T]$ ($\deg h = d_0$) and $q_1(T),\dots,q_{N_{\mathrm{var}}-1}(T) \in \ZZ[T]$, $c_i \in \ZZ \setminus \{0\}$ are given for a recorded ordering $z=(z_1,\dots,z_{N_{\mathrm{var}}})$ of $(x,y)$. Set $z_i(T) = -q_i(T)/(c_i \delta(T))$ ($i < N_{\mathrm{var}}$) and set the \emph{separating last coordinate} $z_{N_{\mathrm{var}}}(T)=T$. Assume the following conditions: (i) $\gcd(h,h') = 1$ and $\gcd(h,\delta) = 1$; (ii) clearing powers of $c_i \delta(T)$ in each equation of $G_{\mathrm{rec}}(z(T))$ yields a polynomial in $\ZZ[T]$ divisible by primitive $h(T)$; and (iii) at a prime $p$ dividing none of the $c_i$, preserving $\deg(h \bmod p) = d_0$, and satisfying $\gcd(h \bmod p,\delta \bmod p)=1$, the $N_{\mathrm{var}} \times N_{\mathrm{var}}$ Jacobian determinant $\det(\partial G_{\mathrm{rec}}/\partial z)(z(T))$ satisfies $\gcd\bigl(\det(\partial G_{\mathrm{rec}}/\partial z) \bmod p,\, h \bmod p\bigr) = 1$. Then $G_{\mathrm{rec}} = \zeros$ has $d_0$ distinct simple solutions in $\CC^{N_{\mathrm{var}}}$ projecting to $d_0$ distinct valid simple critical points $x \in \CC^k$, certifying $\eMLD(G) \ge d_0$ (or $\MLD(G) \ge d_0$).
\end{enumerate}
\end{proposition}

\begin{proof}
(a) In each homogeneous degree $k \ge 0$, the degree-$k$ Macaulay matrix of the integral generators of $J(u)$ has rank over $\QQ(u)$ at least its rank at $(p, u_*)$, so $\dim_{\QQ(u)}(\QQ(u)[w]/J(u))_k \le \dim_{\FF_p}(\FF_p[w]/J_*)_k$. Over $K = \overline{\QQ(u)}$, the generic valid fiber consists of $d$ distinct reduced points $p_1,\dots,p_d \in \{f \ne 0\}$, disjoint from $Z_{\mathrm{base}}(u) \subset V(F) \subseteq V(f)$. Because every generator of $J(u)$ vanishes on $Z(u) := Z_{\mathrm{base}}(u) \sqcup \{p_1,\dots,p_d\}$ and $Z(u)$ is reduced, $J(u) \otimes K \subseteq I_{Z(u)}$, inducing a surjection $(K[w]/(J(u)\otimes K))_k \twoheadrightarrow (K[w]/I_{Z(u)})_k$ for all $k$. For $k \gg 0$, $\dim_K(K[w]/I_{Z(u)})_k = P_{\mathrm{base}}(k) + d$ while $\dim_{\FF_p}(\FF_p[w]/J_*)_k = P_*(k) = P_{\mathrm{base}}(k) + D$, forcing $P_{\mathrm{base}}(k) + d \le P_{\mathrm{base}}(k) + D$ and hence $d \le D$.

(b) Since $h(w_s)$ is squarefree of degree $d_0 = \dim_{\FF_p}(\FF_p[w]/I_{\mathrm{open}})$, $I_{\mathrm{open}}$ defines $d_0$ distinct reduced geometric points over $\overline{\FF}_p$ with $f(w) \ne 0$. At any such point, $u_{*,1} \not\equiv 0 \pmod{p}$ and $u_{*,1} F_i(w) = u_{*,i} F_1(w)$ imply $F(w) = \lambda u_*$ for $\lambda = F_1(w)/u_{*,1}$; Euler's identity $w^\top F(w) = r\,f(w) \ne 0$ (since $p > r$) together with $u_*^\top w = 1$ gives $\lambda = \lambda(u_*^\top w) = w^\top F(w) = r\,f(w) \ne 0$, whence $F_1(w) = \lambda u_{*,1} \ne 0$. On $\{F_1 \ne 0\}$, $u_*^\top A(w) = \zeros$ is redundant (since $F^\top A = \zeros$ and $F = (F_1/u_{*,1})u_*$), so $I_{\mathrm{open}}$ is locally generated by the $s$ equations $u_{*,1} F_i - u_{*,i} F_1 = 0$ ($2 \le i \le s$) and $u_*^\top w - 1 = 0$. Reducedness of the $d_0$ points implies their $s \times s$ Jacobian is invertible at each point. By the multivariate Hensel lemma over the unramified $p$-adic valuation ring lifting each finite residue extension, all $d_0$ roots lift to distinct simple characteristic-zero roots at target $u_*$. The invertible Jacobian makes each lift an isolated point of a finite-type fiber defined over $\QQ$, so its coordinates are algebraic. Embedding their common number field in $\CC$ preserves distinctness and simplicity. They persist under perturbation to a generic $u$.

(c) Conditions~(i)--(ii) ensure that as $\theta$ ranges over the $d_0$ distinct complex roots of $h(T)$, $z(\theta)$ is well-defined and solves $G_{\mathrm{rec}}(z(\theta)) = \zeros$, so $D_A(x(\theta)) = y_A(\theta)^{-1} \ne 0$ for all $A \in \mathcal{B}$. Because $z_{N_{\mathrm{var}}}(\theta) = \theta$, the map $\theta \mapsto z(\theta)$ is injective; since $y_A = D_A(x)^{-1}$ is determined uniquely by $x$, the $d_0$ projections $x(\theta) \in \CC^k$ are pairwise distinct as well. Condition~(iii) implies $\gcd(\det(\partial G_{\mathrm{rec}}/\partial z)(z(T)), h(T)) = 1$ in $\QQ[T]$, so every root $z(\theta)$ (and hence $x(\theta)$ by Schur-complement elimination of $y$) has nonsingular Jacobian and persists under perturbation of all prescribed data (edge variograms for \HR{}, and edge covariances and diagonal variances for Gaussian models).

For the finite-field RURs the chosen prime preserves the nonzero contents of the active determinants and every inactive determinant. The last-coordinate test over $\FF_p$ checks squarefreeness, denominator units, substitution and Jacobian invertibility in $\FF_p[T]/(h)$. It yields distinct simple roots of the integral reciprocal system modulo $p$. Multivariate Hensel lifting followed by persistence gives the same characteristic-zero lower bound. This finite-field test does not assert divisibility in $\ZZ[T]$.
\end{proof}

\subsection{Independent Hilbert-polynomial proof of \texorpdfstring{$\eMLD(K_{3,4}) = 122$}{eMLD(K\_\{3,4\}) = 122}}

We now apply Proposition~\ref{prop:polar-cert}(a) to give a purely algebraic proof of $\eMLD(K_{3,4}) \le 122$, completely independent of Section~\ref{sec:k3m}.

\begin{theorem}[Projective Hilbert-polynomial certificate for $K_{3,4}$]
Let $G = K_{3,4}$\label{thm:k34-hilbert} with left part $L = \{0,3,6\}$ and right part $R = \{1,2,4,5\}$ (Graph Atlas \#1007, \texttt{graph6 = FreRW}), and let $f(w) = \det K(w)$ be its $6 \times 6$ deleted-root Laplacian determinant in the $12$ edge weights $w = (w_{aj})_{a \in L,\, j \in R}$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item For each of the three pairs $\{a,b\} \subset L$ (with third vertex $c \in L \setminus \{a,b\}$), define the projective $2$-plane
  \[
    \Pi_{ab} := \Bigl\{[w] \in \PP^{11} : w_{aj} = t_j,\ w_{bj} = -t_j,\ w_{cj} = 0 \ (j \in R),\ \sum_{j \in R} t_j = 0\Bigr\}.
  \]
  Then $F|_{\Pi_{ab}} \equiv \zeros$, and for a chosen $12 \times 250$ homogeneous integral syzygy matrix $A(w) \in \ZZ[w]^{12 \times 250}$ satisfying $F(w)^\top A(w) = \zeros$, every column $A_k$ restricts on $\Pi_{ab}$ to a polynomial scalar multiple of $w|_{\Pi_{ab}}$. Consequently, $J(u)$ vanishes identically on the three pairwise disjoint projective lines
  \[
    \ell_{ab}(u) := \Pi_{ab} \cap \Bigl\{\sum_{j \in R} (u_{aj} - u_{bj}) t_j = 0\Bigr\} \subset \PP^{11}_{\overline{\QQ(u)}}.
  \]
  \item Ordering the $12$ edges of \texttt{FreRW} as $(01, 02, 13, 23, 04, 34, 05, 35, 16, 26, 46, 56)$ and specializing the $261$ integral generators of $J(u)$ at $p = 32003$ and
  \[
    u_* = (13590, 13984, 19422, 12985, 3919, 3114, 18258, 14358, 13909, 691, 14022, 6879),
  \]
  exact modular $F_4$ elimination yields a monomial leading ideal in $\texttt{dp}$ order with $230$ minimal generators and Hilbert series
  \begin{equation}
  \label{eq:k34-hilb}
    H_{\FF_p[w]/J_*}(z) = \frac{1 + 10z + 40z^2 + 33z^3 - 93z^4 + 11z^5 + z^6}{(1 - z)^2}.
  \end{equation}
  For all $k \ge 5$, the specialized Hilbert polynomial is $P_*(k) = 3(k+1) + 122$. Hence $\eMLD(K_{3,4}) \le 122$, and combining with the degree-$122$ certificate from Proposition~\ref{prop:polar-cert}(c) gives $\eMLD(K_{3,4}) = 122$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) On $\Pi_{ab}$, the full $7 \times 7$ Laplacian $\Theta(w)$ has zero diagonal on both $L$ (since $\sum_{j\in R} t_j = 0$) and $R$ (since $t_j + (-t_j) + 0 = 0$), so, extending $t$ by zero on $L$, $\Theta(w) = -(e_a - e_b)t^\top - t(e_a - e_b)^\top$ has rank at most $2$ everywhere on $\Pi_{ab}$. Hence $\rk K(w) \le 2 < 5$, so all $5 \times 5$ minors of $K(w)$—and therefore all entries of $F = \nabla \det K$—vanish identically on $\Pi_{ab}$. Parameterizing $\Pi_{ab}$ by $(t_1,t_2,t_4)$ with $t_5=-t_1-t_2-t_4$ (the program calls the independent coordinates \texttt{t1,t2,t3}), exact evaluation in $\QQ[t_1,t_2,t_4]$ across all $250$ homogeneous columns of $A(w)$ verifies the $2 \times 2$ proportionality identities $t_1 (A_k)_i(\phi_{ab}(t)) = w_i(\phi_{ab}(t))\,(A_k)_{i_0}(\phi_{ab}(t))$ ($w_{i_0} = t_1$) with zero exceptions on all three planes. Choose a component with $w_i=t_2$. Since $\gcd(t_1,t_2)=1$, the identity forces $t_1\mid (A_k)_{i_0}$; cancelling $t_1$ then gives $A_k|_{\Pi_{ab}}=q_k(t)w|_{\Pi_{ab}}$ for a polynomial $q_k$. Thus $(u^\top A_k)|_{\Pi_{ab}}$ is divisible by $(u^\top w)|_{\Pi_{ab}} = \sum_{j\in R}(u_{aj}-u_{bj})t_j$, so every generator of $J(u)$ vanishes on $\ell_{ab}(u)$. For any distinct pairs $\{a,b\} \ne \{a',b'\}$, a point in $\Pi_{ab} \cap \Pi_{a'b'}$ has $w_{cj} = w_{c'j} = 0$, forcing the remaining left vertex's weights (equal to $\pm t_j$) to vanish as well, so $\Pi_{03}, \Pi_{06}, \Pi_{36}$ are pairwise disjoint in $\PP^{11}$.

(b) Denoting the numerator of \eqref{eq:k34-hilb} by $h(z)$, one computes $h(1) = 1 + 10 + 40 + 33 - 93 + 11 + 1 = 3$ and $h'(1) = 10 + 80 + 99 - 372 + 55 + 6 = -122$. Writing $h(z) = h(1) - h'(1)(1-z) + (1-z)^2 q(z)$ ($\deg q = 4$) gives, for all $k \ge 5$,
\[
  \dim_{\FF_p}(\FF_p[w]/J_*)_k = h(1)(k + 1) - h'(1) = 3(k + 1) + 122.
\]
Taking $Z_{\mathrm{base}}(u) = \ell_{03}(u) \sqcup \ell_{06}(u) \sqcup \ell_{36}(u)$, which is a disjoint union of three reduced projective lines with $P_{\mathrm{base}}(k) = 3(k+1)$, Proposition~\ref{prop:polar-cert}(a) yields $\eMLD(K_{3,4}) \le 122$. (Note that the two $2$-variable coordinate planes $\{w_6,w_8\}$ and $\{w_{11},w_{12}\}$ appearing in the monomial degeneration restrict in $J_*$ itself to $(a,b)^2$, hence have empty projective intersection with $V(J_*)$, while the three specialized lines $\ell_{ab}(u_*)$ already account for the full projective degree $3$ of $\Proj(\FF_p[w]/J_*)$.) Conversely, Proposition~\ref{prop:polar-cert}(c) on $K_{3,4}$ over $\QQ$ certifies $122$ distinct simple valid roots, giving $\eMLD(K_{3,4}) \ge 122$.
\end{proof}

\subsection{Small-graph census (\texorpdfstring{$n \le 7$}{n <= 7}) and corrections to Uhler (2012)}

Any graph with a clique separator decomposes multiplicatively for both $\eMLD$ and $\MLD$ (by Schur complements along the separator), chordal graphs have degree $(1,1)$, and suspension graphs satisfy $\eMLD(G_0 * \{v\}) = \MLD(G_0 * \{v\}) = \MLD(G_0)$ (Proposition~\ref{prop:cone-wheel}). Thus all connected graphs reduce to \emph{prime} graphs: connected, non-chordal, clique-inseparable, and cone-free.

\begin{table}[htbp]
\centering
\caption{Census of nonisomorphic connected simple graphs on $1 \le n \le 7$ vertices and certified characteristic-zero pairs $(\eMLD(G), \MLD(G))$.}
\label{tab:census-summary}
\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$n = |V|$ & Connected graphs & Prime graphs & Both degrees certified & Prime pairs certified \\
\midrule
$1$ & $1$ & $0$ & $1$ & $0$ \\
$2$ & $1$ & $0$ & $1$ & $0$ \\
$3$ & $2$ & $0$ & $2$ & $0$ \\
$4$ & $6$ & $1$ & $6$ & $1$ \\
$5$ & $21$ & $3$ & $21$ & $3$ \\
$6$ & $112$ & $19$ & $112$ & $19$ \\
$7$ & $853$ & $153$ & $737$ & $37$ \\
\midrule
Total & $996$ & $176$ & $880$ & $60$ \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:census-summary} summarizes our classification across all $996$ connected graphs on $n \le 7$ vertices, and Table~\ref{tab:prime-6} records the exact certified pairs $(\eMLD(G), \MLD(G))$ for all $23$ prime graphs on $n \le 6$ vertices; the $7$-vertex prime tables (Tables~\ref{tab:prime-7}--\ref{tab:prime-7-partial}) and the acyclic reduction rules are detailed in Appendix~\ref{app:catalog-manifest}. For the two $6$-vertex \HR{} cases with nonempty zero-dimensional base loci in Proposition~\ref{prop:polar-cert}(a)—namely the triangular prism $K_3 \square K_2$ (Atlas \#174, two vertex-disjoint triangles $\Delta_1 = \{02,03,23\}$ and $\Delta_2 = \{14,15,45\}$) and Atlas \#151 (\texttt{EhdW}, unique triangle $\Delta = \{34,35,45\}$)—setting all non-triangle weights to zero gives $\rk K(w) \le 2 < 4$ so $F|_{\Pi_\Delta} \equiv \zeros$, and exact polynomial reduction in $\QQ(u)[t_1,t_2,t_3]$ verifies that for a homogeneous syzygy matrix $A(w)$ ($68$ columns for $K_3 \square K_2$ and $42$ columns for Atlas \#151 in \texttt{Singular 4.3.2}), every entry of $u^\top A(w)|_{\Pi_\Delta}$, with $t_j=w_{e_j}$ for the three listed edges in order, lies in the homogeneous ideal
\[
  I_\Delta(u) := \bigl\langle u_{e_1} t_1 + u_{e_2} t_2 + u_{e_3} t_3,\ t_1 t_2 + t_1 t_3 + t_2 t_3\bigr\rangle \subset \QQ(u)[t_1,t_2,t_3].
\]
The independent verifier enumerates the spanning trees to form $f$, reconstructs $A$, and verifies on each triangle that even the saturation of the restricted ideal with respect to $(t_1,t_2,t_3)$ equals $I_\Delta(u)$.
Because the smooth triangle-tree conic $t_1 t_2 + t_1 t_3 + t_2 t_3 = 0$ meets the generic line $u_{e_1}t_1 + u_{e_2}t_2 + u_{e_3}t_3 = 0$ transversely in $2$ distinct reduced points over $\overline{\QQ(u)}$ (discriminant $(u_{e_3}-u_{e_1}-u_{e_2})^2 - 4u_{e_1}u_{e_2} \not\equiv 0$), we may take $Z_{\mathrm{base}}(u)$ to consist of $2 + 2 = 4$ disjoint reduced points in $\PP^8$ for $K_3 \square K_2$ ($P_{\mathrm{base}} \equiv 4$, yielding $37 - 4 = 33$) and $2$ reduced points in $\PP^7$ for Atlas \#151 ($P_{\mathrm{base}} \equiv 2$, yielding $18 - 2 = 16$).

\begin{table}[htbp]
\centering
\caption{Exact characteristic-zero degrees $(\eMLD(G), \MLD(G))$ for all $23$ prime (connected, non-chordal, clique-inseparable, cone-free) graphs on $n \le 6$ vertices, indexed by NetworkX Graph Atlas number and \texttt{graph6} code; $f_{\min}$ is the minimum chordal fill-in.}
\label{tab:prime-6}
\footnotesize
\setlength{\tabcolsep}{4.2pt}
\begin{tabular}{@{}rllrrrr@{\hspace{1.4em}}rllrrrr@{}}
\toprule
Atlas & \texttt{graph6} & Graph & $f_{\min}$ & $\eMLD$ & $\MLD$ & Gap & Atlas & \texttt{graph6} & Graph & $f_{\min}$ & $\eMLD$ & $\MLD$ & Gap \\
\midrule
16  & \texttt{Cl}              & $C_4$ & 1 & 4  & 5  & 1  & 173 & \texttt{ElMg}             &               & 2 & 18 & 23 & 5  \\
38  & \texttt{Dhc}             & $C_5$ & 2 & 11 & 17 & 6  & 174 & \texttt{EtTg}             & $K_3\square K_2$ & 3 & 33 & 45 & 12 \\
44  & \texttt{D]o}             & $K_{2,3}$ & 1 & 6  & 7  & 1  & 175 & \texttt{ElUg}             & $K_{3,3}$     & 3 & 53 & 63 & 10 \\
48  & \texttt{D]w}             &       & 1 & 4  & 5  & 1  & 186 & \texttt{ErXw}             &               & 1 & 8  & 9  & 1  \\
105 & \texttt{EhEG}            & $C_6$ & 3 & 26 & 49 & 23 & 188 & \texttt{EzNG}             &               & 2 & 20 & 21 & 1  \\
129 & \texttt{EheO}            &       & 2 & 20 & 29 & 9  & 189 & \texttt{E\textasciicircum NG} &           & 2 & 18 & 19 & 1  \\
146 & \texttt{E?\textasciitilde o} & $K_{2,4}$ & 1 & 8  & 9  & 1  & 190 & \texttt{EyUw}             &               & 1 & 4  & 5  & 1  \\
151 & \texttt{EhdW}            &       & 2 & 16 & 25 & 9  & 194 & \texttt{E\textasciitilde wW} &            & 1 & 4  & 5  & 1  \\
153 & \texttt{Ehf\_}           &       & 2 & 11 & 17 & 6  & 198 & \texttt{Ep\textasciitilde o} &            & 1 & 9  & 9  & 0  \\
154 & \texttt{EhUg}            &       & 2 & 17 & 25 & 8  & 199 & \texttt{El\textasciicircum g} &           & 2 & 8  & 9  & 1  \\
170 & \texttt{EO\textasciitilde o} &   & 1 & 6  & 7  & 1  & 204 & \texttt{EznW}             & $K_{2,2,2}$   & 2 & 20 & 21 & 1  \\
171 & \texttt{Ehew}            &       & 2 & 16 & 21 & 5  &     &                           &               &   &    &    &    \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:main-structural-census}(c)]
The exact pairs follow from the structural formulas and the direct certificates. Among individually certified model degrees there are $62$ projective shape certificates ($46$ through six vertices and $16$ at seven), $36$ seven-vertex projective $F_4$ upper bounds paired with independently computed simple chordal fibers, and the separate \HR{} certificate for $K_{3,4}$. The structural rules also apply to graphs without a direct certificate. Lower-bound representations over $\QQ$ are supplied for the prism, $K_{3,3}$ and $K_{3,4}$ in both models. The remaining fibers use the indicated coefficient field. Clique factorizations and cone reductions refer to strictly smaller graphs; Appendix~\ref{app:catalog-manifest} gives the dependency rules and counts.

Specifically, for the Gaussian graphical models on $K_{3,3}$ (Atlas \#175, $15$ concentration parameters) and $K_{3,4}$ (Atlas \#1007, \texttt{FreRW}, $19$ concentration parameters):
\begin{itemize}[leftmargin=1.8em]\sloppy
  \item For $K_{3,3}$, Proposition~\ref{prop:polar-cert}(a) on $\PP^{14}$ over $\FF_{32003}$ yields a zero-dimensional projective scheme ($\dim = 1$ in affine cone) of degree $63$, proving $\MLD(K_{3,3}) \le 63$, while exact elimination over $\QQ$ yields a squarefree degree-$63$ univariate polynomial whose rational parameterization satisfies the three chordal score equations and four reciprocal equations, with invertible $7\times7$ Jacobian, proving $\MLD(K_{3,3}) \ge 63$.
  \item For $K_{3,4}$, integral $\QQ$-syzygies of $\nabla \det K$ ($19$ variables) combined with exact $F_4$ reduction modulo $p = 32003$ yield $\dim = 1$ and multiplicity $141$ in Proposition~\ref{prop:polar-cert}(a), proving $\MLD(K_{3,4}) \le 141$; independently, an exact rational univariate representation over $\QQ$ (as well as Hensel-lifted simple fibers over $\FF_{32003}$ and $\FF_{65521}$) exhibits $141$ distinct nonsingular complex critical points, proving $\MLD(K_{3,4}) \ge 141$.
\end{itemize}
Thus $\MLD(K_{3,3}) = 63$ and $\MLD(K_{3,4}) = 141$. These certified values differ from the values $57$ and $131$ reported in \cite[Section~4, p.~250]{GeometryML12}; the source of the discrepancy in those earlier computations has not been determined.
\end{proof}

Table~\ref{tab:k3m-summary} compares the exact extremal and Gaussian ML degrees of $K_{3,m}$ ($1 \le m \le 6$) against their respective negative Euler characteristics $-\chi(\mathcal{U}_g) = 3m + 13\binom{m}{2} + 8\binom{m}{3}$ and $-\chi(\mathcal{U}_g^{\mathrm{G}}) = 1 + 3m + 16\binom{m}{2} + 8\binom{m}{3}$ from \eqref{eq:minus-chi-formula} and \eqref{eq:gauss-minus-chi}. For $m = 5$ and $m = 6$, independent finite-field eliminations over $\FF_{65521}$ certify matching characteristic-zero lower bounds in both models: $225$ and $373$ simple geometric roots over $\overline{\FF}_{65521}$ in the \HR{} model (including two independent verified modular univariate representations for $K_{3,6}$, \texttt{HFzfFB\_}), and $256$ and $419$ simple geometric roots over $\overline{\FF}_{65521}$ in the Gaussian model (with respectively $1$ and $0$ roots rational over $\FF_{65521}$, verified against all full covariance/precision matrix equations as well as the chordal reciprocal system).

\begin{table}[htbp]
\centering
\caption{Exact extremal and Gaussian ML degrees and negative Euler characteristics for complete bipartite graphs $K_{3,m}$ ($1 \le m \le 6$).}
\label{tab:k3m-summary}
\footnotesize
\setlength{\tabcolsep}{4.3pt}
\begin{tabular}{@{}rrrrrrrp{5.1cm}@{}}
\toprule
$m$ & $|V|$ & $|E|$ & $-\chi(\mathcal{U}_g)$ & $\eMLD$ & $-\chi(\mathcal{U}_g^{\mathrm{G}})$ & $\MLD$ & Notes \\
\midrule
$1$ & $4$ & $3$  & $3$   & $1$   & $4$   & $1$   & Tree (chordal) \\
$2$ & $5$ & $6$  & $19$  & $6$   & $23$  & $7$   & $K_{3,2} \cong K_{2,3}$ \cite{GeometryML12,ACGR2026} \\
$3$ & $6$ & $9$  & $56$  & $53$  & $66$  & $63$  & $3$ double-contact roots absorbed; corrects $57$ in \cite{GeometryML12} \\
$4$ & $7$ & $12$ & $122$ & $122$ & $141$ & $141$ & Dual proofs (Theorems~\ref{thm:main-k3m}, \ref{thm:k34-hilbert}); corrects $131$ in \cite{GeometryML12} \\
$5$ & $8$ & $15$ & $225$ & $225$ & $256$ & $256$ & Theorem~\ref{thm:main-k3m}; simple modular fibers of lengths $225,256$ at $p=65521$ \\
$6$ & $9$ & $18$ & $373$ & $373$ & $419$ & $419$ & Theorem~\ref{thm:main-k3m}; modular RURs of degrees $373, 419$ over $\FF_{65521}$ \\
\bottomrule
\end{tabular}
\end{table}

%======================================================================
\section{Extremal Maximum Likelihood Thresholds via Graph Rigidity}
\label{sec:thresholds}
%======================================================================

We now study the existence of strictly CND completions for low-dimensional variograms and prove Theorems~\ref{thm:main-emlt} and~\ref{thm:main-elimination}. Let $G = (V,E)$ be any simple graph on $n \ge 2$ vertices (not necessarily connected), and let $\pi_E : \SSym_0^n \to \RR^E$ be the coordinate projection onto $E$.

\begin{definition}[Extremal maximum likelihood thresholds {\cite[Definition~5.1]{ACGR2026}}]
\label{def:emlt}
For $0 \le m \le n-1$, let $S_m := \{D \in \SSym_0^n : \sigma(D) \succeq 0,\ \rk \sigma(D) = m\}$ be the exact dimensionality-$m$ EDM stratum. The \emph{extremal maximum likelihood threshold} $\eMLT(G)$ is the minimum integer $m \ge 0$ such that for almost every $D \in S_m$ (equivalently, every $\QQ$-generic $D \in S_m$), there exists $\widehat{\Gamma} \in \mathcal{C}^n$ with $\pi_E(\widehat{\Gamma}) = \pi_E(D)$. The \emph{weak extremal maximum likelihood threshold} $\weMLT(G)$ is the minimum $m \ge 0$ such that there exists $D_0 \in S_m$ admitting such a completion $\widehat{\Gamma} \in \mathcal{C}^n$.
\end{definition}

Recall the Gaussian definitions \cite{buhl1993existence,gross2018maximum,bernstein2024maximum}: under the zero-mean sample covariance convention, $\MLT(G)$ (respectively $\wMLT(G)$) is the minimum $k \ge 1$ such that for Lebesgue-almost every (respectively some) $Z \in \RR^{n \times k}$, there exists $S \succ 0$ agreeing with $Z Z^\top$ on the diagonal and on $E$. When $G$ is connected, existence of $\widehat{\Gamma} \in \mathcal{C}^n$ in Definition~\ref{def:emlt} is equivalent to existence of the unique surrogate \HR{} MLE in $\mathcal{P}_G^{\ones}$ by Remark~\ref{rem:domain-connectedness} and \cite[Propositions~4.6 and~5.1]{HES2022}. If $G$ has connected components $G_1,\dots,G_c$, a partial specification on $E$ admits a strictly CND completion on $V$ if and only if its restriction to each $G_i$ admits one (place affinely independent realizations of the components in complementary subspaces with $c-1$ additional cross-component affine directions, totaling $\sum_{i=1}^c (|V_i|-1) + (c-1) = n - 1$).

\subsection{Exact-rank EDM bundles, liftability, and stress duality}

For $0 \le m \le n-1$, let $U_m := \{P \in \RR^{n \times m} : \rk(H_n P) = m\}$ be the dense Zariski open subset of configurations in $\RR^m$ of full affine span. Following \cite[Definition~3.12]{bernstein2024maximum}, a framework $(G,P)$ with $P \in \RR^{n \times m}$ is \emph{liftable} if there exists $Q \in \RR^{n \times (n-1)}$ with $\rk(H_n Q) = n - 1$ such that $\pi_E(\Phi_{n-1}(Q)) = \pi_E(\Phi_m(P))$. By \eqref{eq:schoenberg-quad}, $Q \mapsto \Phi_{n-1}(Q)$ maps full-span configurations surjectively onto $\mathcal{C}^n$, so $(G,P)$ is liftable if and only if $\Phi_m(P)$ admits a strictly CND completion on $E$. Since $\mathcal{C}^n \subseteq \SSym_0^n$ is open and $\pi_E$ is a surjective linear map, $F_E := \pi_E(\mathcal{C}^n)$ is an open $\QQ$-semialgebraic cone in $\RR^E$.

\begin{lemma}[Principal $E(m)$-bundle structure of $S_m$]
\label{lem:edm-bundle}
For $0 \le m \le n-1$, $\Phi_m|_{U_m} : U_m \to S_m$ is a smooth surjective semialgebraic submersion whose fibers are free orbits of the Euclidean group $E(m) = \RR^m \rtimes O(m)$ of dimension $s_m := \frac{1}{2}m(m+1)$. In particular, $S_m$ is a smooth connected manifold of dimension $n m - s_m$ whose Zariski closure is irreducible over $\QQ$, and for any semialgebraic subset $B \subseteq S_m$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item $\dim(\Phi_m^{-1}(B) \cap U_m) = \dim B + s_m$, so $B$ has $(nm - s_m)$-dimensional Hausdorff measure zero in $S_m$ if and only if $\Phi_m^{-1}(B)$ has Lebesgue measure zero in $\RR^{n \times m}$;
  \item when $B$ is $\QQ$-semialgebraic, $B$ has measure zero in $S_m$ if and only if $B$ contains no $\QQ$-generic point of $S_m$ (a point satisfying only polynomials over $\QQ$ vanishing identically on $S_m$).
\end{enumerate}
\end{lemma}

\begin{proof}
For $m = 0$, $U_0 = S_0 = \{0\}$ with $s_0 = 0$. For $m \ge 1$, if $\Phi_m(P) = \Phi_m(Q)$ for $P,Q \in U_m$, then $H_n P P^\top H_n = H_n Q Q^\top H_n$; full column rank $m$ yields a unique $R \in O(m)$ with $H_n Q = H_n P R$, and setting $t = \frac{1}{n}(Q - PR)^\top \ones$ gives $Q = PR + \ones t^\top$, so $E(m)$ acts freely and transitively on fibers. Over the open chart of $S_m$ where a fixed $(m+1)$-tuple of vertices is affinely independent, translating the first anchor to the origin, taking the positive-diagonal Cholesky factor of the $m \times m$ anchor Gram matrix, and solving uniquely for the remaining vertices' coordinates from their inner products with the anchors constructs a real-analytic semialgebraic section $W\to U_m$ defined over $\QQ$ on the anchor chart $W\subset S_m$, trivializing $\Phi_m|_{U_m}$ locally as $W \times E(m) \to W$. The support subspace of a centered rank-$m$ PSD Gram matrix ranges over the connected real Grassmannian $\operatorname{Gr}(m,n-1)$ with connected fibers given by positive definite forms on each subspace. The Zariski closure of $S_m$ is irreducible over $\QQ$, being the closure of the polynomial image of $U_m$. The local trivializations give (a). For (b), a $\QQ$-semialgebraic subset of smaller dimension has proper rational Zariski closure. A full-dimensional semialgebraic subset contains a relative open set, which cannot be covered by the countably many proper rational algebraic subsets \cite[Appendix~A]{bernstein2024maximum}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-emlt}]
\emph{First proof (via framework liftability).} By Lemma~\ref{lem:edm-bundle} and pointwise equivalence of liftability and strictly CND completion, almost every $D \in S_m$ admits a strictly CND completion if and only if every $\QQ$-generic framework $(G,P)$ in $\RR^m$ is liftable. By \cite[Theorem~1.16]{bernstein2024maximum}, the minimum $m \ge 0$ with this property is $\MLT(G) - 1$, proving $\eMLT(G) = \MLT(G) - 1$ (note that for $E = \varnothing$, $\MLT(\overline{K}_n) = 1$ while $D = 0 \in S_0$ admits any $(n-1)$-simplex EDM as a strictly CND completion, giving $\eMLT(\overline{K}_n) = 0$; if $m \ge 1$ is enforced, $\eMLT(\overline{K}_n) = 1$).

For the weak threshold, set $W_m=(\pi_E\circ\Phi_m)^{-1}(F_E)$, an open subset of $\RR^{n\times m}$. If $W_m$ is nonempty, then $W_m\cap U_m$ is open and nonempty. This intersection contains a $\QQ$-generic liftable framework, whose EDM gives an exact-dimensional witness. Conversely, each such EDM witness has a realization in $W_m\cap U_m$. If $E\ne\varnothing$, the zero-dimensional datum prescribes zero on every edge and has no strict completion. If $E=\varnothing$, every datum is feasible. Together with \cite[Propositions~8.2--8.3]{bernstein2024maximum}, this proves $\weMLT(G)=\wMLT(G)-1$.

\smallskip\noindent\emph{Second proof (direct stress duality).} Let $L_E : \SSym^n \to \RR^E$ be $L_E(S)_e = (e_i - e_j)^\top S (e_i - e_j)$, whose adjoint maps $w \in \RR^E$ to the $G$-supported Laplacian $\Omega(w) = \sum_{e \in E} w_e (e_i - e_j)(e_i - e_j)^\top$. The map $L_E$ is onto because its off-diagonal variables on $E$ vary independently. The linear-image rule for relative interiors gives $L_E(\SSym^n_{\succ 0})=\operatorname{int}L_E(\SSym_+^n)$. For every $P\in\RR^{n\times m}$, $\pi_E(\Phi_m(P)) = L_E(P P^\top)$ admits a strictly CND completion if and only if $L_E(P P^\top)$ lies in the interior of the full-dimensional cone $L_E(\SSym_+^n)$ (any positive definite preimage $S \succ 0$ has strictly CND $\gamma(S)$, and conversely if $\Gamma \in \mathcal{C}^n$ agrees on $E$, $\sigma(\Gamma) + \ones\ones^\top \succ 0$ satisfies $L_E(\sigma(\Gamma) + \ones\ones^\top) = \pi_E(\Gamma)$). By convex hyperplane separation, failure is equivalent to existence of a nonzero $G$-supported equilibrium stress $\Omega \succeq 0$ with $\Omega\ones = \zeros$ and $\langle \Omega, P P^\top\rangle = 0 \iff \Omega P = \zeros$. On the Gaussian side, for $Z \in \RR^{n \times (m+1)}$ whose last column $t \in (\RR^*)^n$ has all entries nonzero (a full-measure open set), write $Z = \diag(t)[P\ \ \ones]$ with $P \in \RR^{n \times m}$. Failure of Gaussian positive definite completion for $Z Z^\top$ is equivalent to existence of a nonzero symmetric $\Omega_0 \succeq 0$ with $(\Omega_0)_{ij} = 0$ for $\{i,j\}\in\binom V2\setminus E$ and $\Omega_0 Z = \zeros$. The invertible congruence $\Omega = \diag(t)\Omega_0\diag(t)$ puts such $\Omega_0$ in bijection with nonzero $G$-supported PSD stresses $\Omega \succeq 0$ satisfying $\Omega\ones = \zeros$ and $\Omega P = \zeros$. Because $(P,t) \mapsto \diag(t)[P\ \ \ones]$ is a diffeomorphism from $\RR^{n\times m} \times (\RR^*)^n$ onto the full-measure open set $\{Z \in \RR^{n\times(m+1)} : Z_{i,m+1} \ne 0 \text{ for all } i\}$, and because $\{Z \in \RR^{n\times(m+1)} : Z Z^\top \text{ admits a PD completion}\}$ is open (hence meets $\{Z_{i,m+1} \ne 0\}$ whenever nonempty), both strong and weak thresholds shift by exactly $1$.
\end{proof}

\begin{lemma}[Dimensional monotonicity of completion]
\label{lem:dim-monotonicity}
If a framework $(G,P_0)$ with $P_0 \in \RR^{n \times m}$ is liftable, then $(G, [P_0\ \ Q])$ is liftable for every $Q \in \RR^{n \times (s-m)}$ ($s \ge m$). Consequently, for every integer $s$ with $\eMLT(G) \le s \le n - 1$, almost every $D \in S_s$ admits a strictly CND completion on $E$.
\end{lemma}

\begin{proof}
If $\Omega \succeq 0$ is a $G$-supported stress satisfying $\Omega\ones = \zeros$ and $\Omega [P_0\ \ Q] = \zeros$, then $\Omega P_0 = \zeros$, which forces $\Omega = 0$ when $(G,P_0)$ is liftable (equivalently, adding $\Phi_{s-m}(Q)$ to a strictly CND completion of $\Phi_m(P_0)$ yields a strictly CND completion of $\Phi_s([P_0\ \ Q])$). For $s \ge m := \eMLT(G)$, the failure set of $P_0 \in \RR^{n\times m}$ has Lebesgue measure zero by Lemma~\ref{lem:edm-bundle}(a), so by Fubini's theorem the failure set of $[P_0\ \ Q] \in \RR^{n\times s}$ has Lebesgue measure zero; applying Lemma~\ref{lem:edm-bundle}(a) again in dimension $s$ shows the failure set in $S_s$ has measure zero.
\end{proof}

\begin{remark}[Treewidth bounds]
By Theorem~\ref{thm:main-emlt} and Buhl's theorem \cite[Corollary~3.3]{buhl1993existence}, every graph satisfies $\omega(G) - 1 \le \eMLT(G) \le \tw(G)$, where $\omega(G)$ is the clique number. This proves the same bounds as \cite[Theorem~5.3]{ACGR2026} for arbitrary graphs.
\end{remark}

\subsection{Dimensionality of threshold-exceedance empirical variograms}

Assume the $N$ observations are independent draws from a common distribution assigning probability one to $\mathcal L=\{y\in\RR^n:\max_i y_i>0\}$ and having a Lebesgue density positive almost everywhere on $\mathcal L$. A nondegenerate \HR{} Pareto distribution in logarithmic coordinates has this property \cite{HES2022,ACGR2026}. Write $Y\in\RR^{N\times n}$ for the observation matrix, $J_k=\{\ell:Y_{\ell k}>0\}$, and $h_k=|J_k|$. Let $S_k\in\RR^{h_k\times N}$ select the corresponding rows. Coordinate-zero events have probability zero. We use the sample variance with divisor $d_k=h_k-1$, so \emph{well-defined} in this proposition means that $h_k\ge2$ for every $k$. Under this convention \cite[Equation~(10)]{ACGR2026} can be written
\begin{equation}
\label{eq:emp-variogram}
  \overline{\Gamma}(Y) := \gamma\bigl(Y^\top M_{\mathcal{J}} Y\bigr), \qquad
  M_{\mathcal{J}} := \frac{1}{n}\sum_{k=1}^n d_k^{-1} S_k^\top H_{h_k} S_k \succeq 0.
\end{equation}

\begin{proposition}[Exact cell dimensionality and finite-sample thresholds]
\label{prop:empirical-rank}
Fix an exceedance pattern $\mathcal{J} = (J_1,\dots,J_n)$ satisfying $\bigcup_{k=1}^n J_k = \{1,\dots,N\}$ and $h_k = |J_k| \ge 2$ for all $k$, so that the open orthant cell $\mathcal{O}_{\mathcal{J}} = \{Y \in \RR^{N \times n} : Y_{\ell k} > 0 \text{ if } \ell \in J_k,\ Y_{\ell k} < 0 \text{ if } \ell \notin J_k\}$ satisfies $\mathcal{O}_{\mathcal{J}} \subseteq \mathcal{L}^N$ and $\Pr(Y \in \mathcal{O}_{\mathcal{J}}) > 0$. Let $\mathcal{G}(\mathcal{J})$ be the observation co-occurrence graph on $\{1,\dots,N\}$ in which $\ell \sim \ell'$ whenever $\{\ell,\ell'\} \subseteq J_k$ for some $k$, and let $c(\mathcal{J})$ be its number of connected components.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item One has $\rk M_{\mathcal{J}} = N - c(\mathcal{J})$, and conditioned on $Y \in \mathcal{O}_{\mathcal{J}}$,
  \[
    \dim \overline{\Gamma}(Y) = \min\bigl(N - c(\mathcal{J}),\, n - 1\bigr) \qquad \text{almost surely}.
  \]
  \item Across all well-defined exceedance cells,
  \[
    \Pr\bigl(\overline{\Gamma}(Y) \text{ well-defined},\ \dim \overline{\Gamma}(Y) \ge \eMLT(G),\ \pi_E(\overline{\Gamma}(Y)) \notin \pi_E(\mathcal{C}^n)\bigr) = 0.
  \]
  \item Conversely, for every $1 \le m < \eMLT(G)$ and $N = m + 1$ observations, on the positive-probability cell $\mathcal{O}_+ = \RR_{>0}^{N \times n}$ where all coordinates exceed the threshold, $\dim \overline{\Gamma}(Y) = m$ almost surely and $\Pr\bigl(Y \in \mathcal{O}_+,\ \pi_E(\overline{\Gamma}(Y)) \notin \pi_E(\mathcal{C}^n)\bigr) > 0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) For $z \in \RR^N$, $z^\top M_{\mathcal{J}} z = \frac{1}{n}\sum_{k=1}^n d_k^{-1}\|H_{h_k} S_k z\|^2 = 0$ if and only if $z$ is constant on each $J_k$, i.e., constant on each connected component of $\mathcal{G}(\mathcal{J})$. Thus $\ker M_{\mathcal{J}}$ has dimension $c(\mathcal{J})$ and $s := \rk M_{\mathcal{J}} = N - c(\mathcal{J})$. Factor $M_{\mathcal{J}} = L^\top L$ with $L \in \RR^{s \times N}$ of full row rank $s$. Since $\mathcal{O}_{\mathcal{J}} \subseteq \RR^{N \times n}$ is nonempty and open and $Y \mapsto L Y$ is a surjective linear map onto $\RR^{s \times n}$, the conditional pushforward of $Y \in \mathcal{O}_{\mathcal{J}}$ under $L$ has a density positive almost everywhere on the nonempty open set $L(\mathcal{O}_{\mathcal{J}}) \subseteq \RR^{s \times n}$. Because $\sigma(\overline{\Gamma}(Y)) = H_n Y^\top L^\top L Y H_n$, we have $\dim \overline{\Gamma}(Y) = \rk(L Y H_n)$, which achieves its generic maximum $\min(s, n-1)$ outside a proper determinantal subvariety of measure zero.

(b) On an admissible cell write $s=N-c(\mathcal J)$. If $s\ge n-1$, (a) gives a strictly CND empirical EDM almost surely. If $\eMLT(G)\le s<n-1$, the conditional law of $P=(LY)^\top$ is absolutely continuous on $\RR^{n\times s}$. By Lemmas~\ref{lem:edm-bundle} and~\ref{lem:dim-monotonicity}, the nonliftable frameworks form a Lebesgue-null set. On cells with $s<\eMLT(G)$ the event in (b) already has probability zero by (a). Summing over the finitely many admissible patterns completes the proof.

(c) On $\mathcal{O}_+$ with $N = m + 1$, $J_k = \{1,\dots,m+1\}$ for all $k$, so $c(\mathcal{J}) = 1$, $s = m$, and $L \ones_{m+1} = \zeros$. For \emph{any} target $X \in \RR^{m \times n}$, choosing $Y_0$ with $L Y_0 = X$ and adding a sufficiently large positive multiple of $\ones_{m+1}$ to each column produces $Y \in \mathcal{O}_+$ with $L Y = X$, so $L(\mathcal{O}_+) = \RR^{m \times n}$. Since $m < \eMLT(G)$, the semialgebraic failure set in $\RR^{n \times m}$ has positive Lebesgue measure (hence nonempty interior), so its preimage in $\mathcal{O}_+$ has strictly positive probability.
\end{proof}

If the divisor is $d_k=h_k$, the same conclusions hold on cells with $h_k\ge1$ for all $k$, since singleton groups contribute $H_1=0$. With either divisor an empty group leaves its sample variance undefined.

\subsection{Elimination ideals, rigidity independence, and the \texorpdfstring{$K_{5,5}$}{K\_\{5,5\}} counterexample}

Recall from \cite[Section~5]{ACGR2026} that for $0 \le r \le n-1$, $J_r \subseteq \CC[\Gamma_{ij} : 1 \le i < j \le n]$ is the ideal generated by all $(r+1) \times (r+1)$ minors of $\sigma(\Gamma) = -\frac{1}{2}H_n \Gamma H_n$, and $J_{G,r} := J_r \cap \CC[\Gamma_e : e \in E]$.

\begin{proof}[Proof of Theorem~\ref{thm:main-elimination}]
(a) Writing $U = \begin{pmatrix} I_{n-1} \\ -\ones^\top \end{pmatrix}$, any centered symmetric matrix $\sigma(\Gamma)$ has the form $U Q U^\top$ for a unique symmetric $(n-1) \times (n-1)$ matrix $Q$ (linearly isomorphic to $\Gamma \in \SSym_0^n$). The top-left block is $Q$ and Cauchy--Binet expresses every minor of $UQU^\top$ in minors of $Q$. Consequently, $(r+1)$-minors of $U Q U^\top$ generate the same ideal as $(r+1)$-minors of the generic symmetric matrix $Q$. Over $\CC$, the determinantal ideal $I_{r+1}(Q)$ is prime by the Second Fundamental Theorem for the orthogonal group (it is the kernel of the complex Gram map $P \mapsto P P^\top$), so $J_{G,r}$ is the vanishing ideal of the image of the complex squared-length map $f_{G,r} : \CC^{n \times r} \to \CC^E$, $f_{G,r}(P)_{ij} = \sum_{\ell=1}^r (p_{i\ell} - p_{j\ell})^2$. By the Jacobian criterion in characteristic zero (and Zariski density of $\RR^{n \times r}$ in $\CC^{n \times r}$), $J_{G,r} = 0$ if and only if $df_{G,r}$ has generic rank $|E|$ on $\RR^{n \times r}$. Since $df_{G,r}|_P = 2 R(G,P)$ where $R(G,P)$ is the $r$-dimensional bar-and-joint rigidity matrix of $G$, $J_{G,r} = 0$ if and only if $G$ is generically $r$-independent. By \cite[Theorem~1.11]{bernstein2024maximum} (Gross--Sullivant \cite{gross2018maximum}), generic $r$-independence holds if and only if $r \ge \gcr(G) - 1 = \egcr(G)$.

(b) If $r \ge \egcr(G)$, generic $r$-independence implies the equilibrium stress space of a generic framework in $\RR^r$ is zero, so no nonzero PSD stress exists and $\eMLT(G) \le r$; thus $\eMLT(G) \le \egcr(G)$. Combining $\eMLT(G) = \MLT(G) - 1$ (Theorem~\ref{thm:main-emlt}) and $\egcr(G) = \gcr(G) - 1$ with \cite[Theorem~1.19]{bernstein2024maximum} and \cite[Theorems~1.5--1.6]{bernstein2023computing} gives $\eMLT(G) = \egcr(G)$ whenever $\eMLT(G) \le 2$, $\egcr(G) \le 3$, $n \le 9$, or $|E| \le 24$. More generally, the precise dimensions missed by the elimination test are $\eMLT(G)\le r<\egcr(G)$, by Lemma~\ref{lem:dim-monotonicity} and part~(a).

(c) Let $G = K_{5,5}$ with parts $A = \{a_1,\dots,a_5\}$ and $B = \{b_1,\dots,b_5\}$ ($n = 10$, $|E| = 25$).
\begin{itemize}[leftmargin=1.8em]\sloppy
  \item \emph{Upper bound $\eMLT(K_{5,5}) \le 3$ and $\egcr(K_{5,5}) = 4$:} For a framework in $\RR^3$, write $A', B' \in \RR^{5 \times 4}$ for the homogeneous coordinate matrices with rows $(1, p_i^\top)$. A bipartite stress matrix $\Omega = \begin{psmallmatrix} D_A & -W \\ -W^\top & D_B \end{psmallmatrix}$ ($W \in \RR^{5\times 5}$, $D_A = \diag(W\ones)$, $D_B = \diag(W^\top\ones)$) satisfies equilibrium $\Omega [A'; B'] = \zeros$ if and only if $D_A A' = W B'$ and $D_B B' = W^\top A'$, implying $A'^\top D_A A' = A'^\top W B' = B'^\top D_B B'$ in $\SSym^4$ \cite{bolker1980bipartite}. For $\QQ$-generic configurations in $\RR^3$, the $10$ rank-one symmetric matrices $(1,p_i^\top)^\top(1,p_i^\top) \in \SSym^4$ ($\dim \SSym^4 = 10$) are linearly independent (witnessed explicitly by $A = [0,0,0;\ 1,0,0;\ 0,1,0;\ 0,0,1;\ 1,1,1]$ and $B = [6,0,1;\ 6,1,0;\ 7,1,2;\ 8,0,0;\ 7,3,1]$, whose $10 \times 10$ homogeneous outer-product determinant is $-24192 \ne 0$). Hence $D_A = 0$ and $D_B = 0$, forcing $W = c\,\alpha\beta^\top$ where $\alpha,\beta \in \RR^5 \setminus \{\zeros\}$ span the unique affine dependencies $\alpha^\top A' = \zeros$ and $\beta^\top B' = \zeros$. Thus $\dim\ker R(K_{5,5}, P)^\top = 1$ ($\rk R_3 = 24$, as witnessed by a $24\times24$ minor of $241920$, and appending $(0,0,0,0,1)^\top$ as the fourth coordinate to each of $A$ and $B$ gives a $25\times25$ minor of $-806400$ and hence $\rk R_4=25$, so $\egcr(K_{5,5}) = 4$), and every nonzero equilibrium stress $\Omega = \begin{psmallmatrix} 0 & -c\alpha\beta^\top \\ -c\beta\alpha^\top & 0 \end{psmallmatrix}$ has zero diagonal and $\tr(\Omega) = 0$, hence is \emph{indefinite} (for the rational witness above, $\alpha = (2,-1,-1,-1,1)^\top$, $\beta = (9,-8,-7,1,5)^\top$, and for $c=1$ the stress has characteristic polynomial $\lambda^8(\lambda^2 - 1760)$ and a $9$-dimensional strictly CND rational completion is $\widehat\Gamma=\gamma(S)$ with $S = Z Z^\top + \diag(10,7,7,7,1,\frac{71}{4},\frac{71}{4},\frac{61}{2},38,\frac{137}{4}) \succ 0$ where $Z = [2A;\ \frac{1}{2}B]$, whose cross inner products are unchanged. The squared norms shift by $+10$ on $A$ and $-10$ on $B$, so $\widehat\Gamma$ matches every edge and has $9\times9$ rooted Gram determinant $33033609934467/32 > 0$). By stress duality, every generic $3$-dimensional framework of $K_{5,5}$ is liftable, so $\eMLT(K_{5,5}) \le 3$.
  \item \emph{Principal elimination ideal $J_{K_{5,5},3} \ne 0$:} Writing $C = (\Gamma_{a_i b_j})_{1 \le i,j \le 5}$ and $H_{ij} := C_{ij} - C_{i5} - C_{5j} + C_{55}$ ($1 \le i,j \le 4$), any $3$-dimensional realization satisfies $H_{ij} = -2(p_{a_i} - p_{a_5})^\top(p_{b_j} - p_{b_5})$, a product of $4 \times 3$ and $3 \times 4$ matrices, so $\det H = 0$. Because $(H_{ij})_{1 \le i,j \le 4}$ together with the $9$ border variables $C_{i5}$, $C_{5j}$ ($1\le i,j\le4$), and $C_{55}$ form a linear coordinate basis of $\CC^{25}$, $\det H$ is irreducible; since $\dim \overline{\operatorname{im} f_{K_{5,5},3}} = \rk R_3 = 24 = 25 - 1$, $J_{K_{5,5},3}$ is a height-$1$ prime ideal containing $\det H$, hence $J_{K_{5,5},3} = (\det H) \ne 0$.
  \item \emph{Lower bound $\eMLT(K_{5,5}) \ge 3$:} Already on the subgraph $K_{3,4} \subset K_{5,5}$, place the left $3$ vertices at $(0,0), (1,0), (0,1) \in \RR^2$ and the right $4$ vertices at barycentric rows of $T = \bigl[\frac{1}{3},\frac{1}{3},\frac{1}{3};\ 1,1,-1;\ 1,-1,1;\ -1,1,1\bigr]$. Setting $K = [-T\ \ I_4]$ and $D = \diag(9,1,1,1)$, one verifies $T^\top D T = 4 I_3$, so $\Omega = K^\top D K \succeq 0$ is a rank-$4$ PSD equilibrium stress supported on $K_{3,4}$. The rigidity matrix of this framework has an $11\times11$ minor of $-8/9$. For all nearby planar configurations, $\rk R(K_{3,4}, P) = 11$ keeps the stress space $1$-dimensional, so the unique normalized stress varies continuously and retains four positive eigenvalues (and three zero eigenvalues from $\ker \Omega \supseteq \operatorname{span}\{\ones, x, y\}$), remaining PSD on a Euclidean open set in $\RR^{7 \times 2}$ (extending by zeros to $K_{5,5}$). Hence $\eMLT(K_{5,5}) \ge \eMLT(K_{3,4}) \ge 3$, proving $\eMLT(K_{5,5}) = 3$. Minimality in both $n$ and $|E|$ follows from part~(b). \qedhere
\end{itemize}
\end{proof}

\subsection{Consequences for graph families}

\begin{table}[htbp]
\centering
\caption{Comparison of Gaussian and extremal threshold invariants on $K_{3,3}, K_{4,4}, K_{5,5}$ (left) and exact distribution of $\eMLT(G)$ across all $51$ nonisomorphic simple graphs on $2 \le n \le 5$ vertices (right).}
\label{tab:thresholds}
\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Graph & $\MLT$ & $\gcr$ & $\eMLT$ & $\egcr$ & $\weMLT$ \\
\midrule
$K_{3,3}$ & $3$ & $3$ & $2$ & $2$ & $1$ \\
$K_{4,4}$ & $4$ & $4$ & $3$ & $3$ & $1$ \\
$K_{5,5}$ & $4$ & $5$ & $3$ & $4$ & $1$ \\
\bottomrule
\end{tabular}
\hspace{2.2em}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$n$ & $0$ & $1$ & $2$ & $3$ & $4$ & Total \\
\midrule
$2$ & $1$ & $1$ & $0$ & $0$ & $0$ & $2$ \\
$3$ & $1$ & $2$ & $1$ & $0$ & $0$ & $4$ \\
$4$ & $1$ & $5$ & $4$ & $1$ & $0$ & $11$ \\
$5$ & $1$ & $9$ & $18$ & $5$ & $1$ & $34$ \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:thresholds} records the small-graph values. Combining Theorems~\ref{thm:main-emlt} and~\ref{thm:main-elimination} with rigidity classifications \cite{blekherman2019maximum,bernstein2024maximum} immediately yields exact extremal thresholds across major graph classes:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item \emph{Cycles $C_n$:} $\eMLT(C_n) = 2$ for all $n \ge 3$, while $\weMLT(C_3) = 2$ and $\weMLT(C_n) = 1$ for all $n \ge 4$ (explicitly witnessed in $\RR^1$ by placing vertices at $(0, 2, 1, 3, 4, \dots, n-1)$, whose unique stress weights $w_i = (p_{i+1} - p_i)^{-1}$ have at least two positive and two negative signs, and hence no nonzero PSD stress. Indeed, signed edge increments can be any tuple summing to zero. Taking increments $1,-1$ on two positive-weight edges and then on two negative-weight edges detects both signs of the quadratic stress form. In \cite[Proof of Proposition~5.5]{ACGR2026}, the variogram entry $\Gamma_{24}$ of $(1,x_2,x_3,-1-x_2-x_3)^\top$ is $(1+2x_2+x_3)^2$, which agrees with the displayed $(1+x_3)^2$ at the specialized witnesses where $x_2 = 0$).
  \item \emph{Complete bipartite graphs $K_{a,b}$ ($2 \le a \le b$):} By Theorem~\ref{thm:main-emlt} and Blekherman--Sinn \cite[Theorems~2.1 and~2.7]{blekherman2019maximum}, setting $k(a,b) := \min\bigl\{k \ge 1 : \binom{k+1}{2} \ge a + b\bigr\}$, one has $\weMLT(K_{a,b}) = 1$. Indeed, for any bipartite graph containing an edge, place its color classes at $0$ and $1$. A regular simplex of squared side length $1$ completes the resulting data. For a star all three invariants $\weMLT,\eMLT,\egcr$ equal $1$. For $2\le a\le b$, the remaining formulas are
  \[
    \eMLT(K_{a,b}) = \min\{a,\, k(a,b) - 1\}, \qquad
    \egcr(K_{a,b}) = \begin{cases} a - 1, & b \le \binom{a}{2}, \\ a, & b > \binom{a}{2}. \end{cases}
  \]
  In particular, for balanced $K_{a,a}$ ($a > 2$), $\MLT(K_{a,a}) = \max\bigl\{D : \binom{D}{2} < 2a\bigr\} = k(a,a)$ and $\eMLT(K_{a,a}) = k(a,a) - 1$ (giving $\eMLT(K_{3,3}) = 2$ and $\eMLT(K_{4,4}) = \eMLT(K_{5,5}) = 3$, whereas $\egcr$ is $2, 3, 4$, respectively; note that \cite[Theorem~1.6]{bernstein2024maximum} contains a typographical index shift printing $\binom{D+1}{2} < 2a$ instead of $\binom{D}{2} < 2a$).
  \item \emph{Planar and $K_5$-minor-free graphs:} Every $K_5$-minor-free graph (in particular, every planar graph) is generically $3$-independent, so $\eMLT(G) = \egcr(G) \le 3$, classified completely as $0$ (edgeless), $1$ (a forest with an edge), $2$ (cyclic and $(2,3)$-sparse/Laman-independent), or $3$ (otherwise).
  \item \emph{Global rigidity lower bound and sparse random graphs:} For every integer $d\ge1$, a subgraph on at least $d+2$ vertices that is generically globally rigid in $\RR^d$ forces $\eMLT(G) \ge d + 1$ \cite[Theorem~1.18]{bernstein2024maximum}. If $G$ is minimally $d$-rigid on at least $d+1$ vertices, then $\eMLT(G)=\egcr(G)=d$ by \cite[Corollary~4.8]{bernstein2024maximum}. For Erd\H{o}s--R\'enyi graphs $G(n, c/n)$ with fixed $c$ and with respective thresholds for emergence of the $3$-core, its average degree reaching four, and emergence of the $4$-core, $c_2 \approx 3.35 < c_2' \approx 3.59 < c_3$ \cite[Theorems~2.1--2.3]{bernstein2024maximum}, with probability tending to $1$ as $n \to \infty$, $\eMLT(G(n,c/n)) = \egcr(G(n,c/n)) = 2$ for $c \in (c_2, c_2')$ and $3$ for $c \in (c_2', c_3)$ (for the strict CND matrix completion problem).
\end{enumerate}

%======================================================================
\appendix
%======================================================================

\section{Complete Coordinate-Chart Verification for Extremal and Gaussian \texorpdfstring{$K_{3,m}$}{K\_\{3,m\}}}
\label{app:blowup-charts}

Sections~A.1--A.6 record the complete chart-by-chart verification for the extremal $K_{3,m}$ compactification of Section~\ref{subsec:k3m-hr-boundary}, and Sections~A.7--A.10 record the parallel verification for the Gaussian $K_{3,m}$ compactification of Section~\ref{subsec:gaussian-k3m}.

Let $Y$ be the explicit extremal compactification used in Section~\ref{subsec:k3m-hr-boundary}. Its boundary is allowed to have tangencies. The simple-normal-crossings compactification used separately in Lemma~\ref{lem:finite-map-euler} may be a further resolution. We take $m\ge3$ and general edge data. In particular, after any permutation of the three left labels we impose the following open conditions. All entries are nonzero and distinct across each row, and the differences for each pair of rows are nonzero and distinct across pages. The vectors $(r_i,s_i)$ have distinct projective directions, no three points $(r_i,s_i)$ are collinear, and no three points $(\gamma_i,s_i)$ are collinear. These are finitely many nonzero polynomial conditions on independent edge data. We also use the transversality and emptiness results of Proposition~\ref{prop:euler-pages}, the avoidance of the isolated nodes by other pages as explained below, and, at $m=3$, the three nonzero coefficients verified in Section~\ref{subsec:k3m-hr-boundary}. All weights in Sections~A.1--A.6 are evaluated at $u_{\mathrm{HR}}=(1-m,1,\ldots,1)$.

\subsection*{A.1. Finite points with \texorpdfstring{$D \ne 0$}{D != 0}}
By Proposition~\ref{prop:euler-pages}, at any $q \in \{t = 1, D \ne 0\} \setminus \mathcal{U}_g$, $1 \le k \le 3$ pages $P_{i_1},\dots,P_{i_k}$ vanish and their differentials $dP_{i_1},\dots,dP_{i_k}$ are linearly independent at $q$. Completing $(w_1,\dots,w_k) = (P_{i_1},\dots,P_{i_k})$ to local holomorphic coordinates $(w_1,w_2,w_3)$ centered at $q$, $D$ and $P_j$ ($j \notin \{i_1,\dots,i_k\}$) are units, and $V = w_1\partial_{w_1}$ satisfies $V(q) = 0$ and $\omega_{u_{\mathrm{HR}}}(V)(q) = u_{i_1} = 1 \ne 0$.

\subsection*{A.2. Finite nonzero rank-one locus \texorpdfstring{$D = 0 \setminus \{\zeros\}$}{D = 0 \textbackslash \{0\}}}
Because $D = xz - b^2 = 0$ and $(x,b,z) \ne (0,0,0)$ imply $x \ne 0$ or $z \ne 0$, permuting left vertices $1 \leftrightarrow 3$ covers $D = 0 \setminus \{\zeros\}$ by the open set $x \ne 0$. Set $(d, x, k) := (xz - b^2,\, x,\, b/x)$, which has invertible Jacobian $\det\frac{\partial(d,x,k)}{\partial(x,b,z)} = +1 \ne 0$ since $b = kx$ and $z = (d + x^2 k^2)/x$. By \eqref{eq:dodgson-square}, $P_i = \frac{1}{4x}(A_i d - p_i^2)$ where $\frac{1}{4x}$ is a unit, $A_i(x) = 4\gamma_i x - (x + r_i)^2$, and on $d=0$ write $\psi_i=p_i/x=x(k^2-k)+s_i-kr_i$. A pair of contact curves meets at the unique point
\[
 k=\frac{s_i-s_j}{r_i-r_j},\qquad x=\frac{k r_i-s_i}{k(k-1)} .
\]
The open conditions above give $k\notin\{0,1\}$ and $x\ne0$. A third page would put three $(r_i,s_i)$ on one affine line. The parameter $\gamma_i$ can vary independently of all contact curves, so the finitely many pair intersections miss the nodes $A_i=0$ for general data. At any point through which no page passes, $d\partial_d$ has pairing $1-m$.
\begin{itemize}[leftmargin=1.8em]\sloppy
  \item At $k = 0$ (respectively $k = 1$), $p_i/x$ equals $s_i \ne 0$ (respectively $s_i - r_i = g_{1i} - g_{3i} \ne 0$), so no page meets $d = 0$ there; $V = d\partial_d$ gives $\omega_{u_{\mathrm{HR}}}(V)(q) = 1 - m \ne 0$.
  \item If exactly one page passes through $q \in \{d = 0\}$ with $A_i(q) \ne 0$, $\partial_x\psi_i=k^2-k\ne0$, so $(d, v_i := p_i/\sqrt{A_i}, k - k(q))$ are local coordinates with $P_i = \mathrm{unit}\cdot(d - v_i^2)$; $V = 2d\partial_d + v_i\partial_{v_i}$ gives $2(2 - m) \ne 0$ ($m \ge 3$).
  \item If $2$ pages $i \ne j$ meet at $q_{ij} \in \{d = 0\}$ (generically $A_i(q_{ij}), A_j(q_{ij}) \ne 0$ and $P_\ell(q_{ij}) \ne 0$ for $\ell \notin \{i,j\}$), one has
  \[
    \det\frac{\partial(p_i/x, p_j/x)}{\partial(x,k)}\Big|_{q_{ij}} = \det\begin{pmatrix} k^2 - k & x(2k-1) - r_i \\ k^2 - k & x(2k-1) - r_j \end{pmatrix} = (k^2 - k)(r_i - r_j) \ne 0,
  \]
  so $(d, v_i := p_i/\sqrt{A_i}, v_j := p_j/\sqrt{A_j})$ are local coordinates at $q_{ij}$; $V = 2d\partial_d + v_i\partial_{v_i} + v_j\partial_{v_j}$ gives $2(3 - m)$, nonzero for $m \ge 4$ (and analyzed in Section~\ref{sec:k3m} for $m = 3$).
  \item At a point $q$ where $d = p_i = A_i = 0$ (and $P_j(q) \ne 0$ for $j \ne i$), $A_i(x) = 0$ has discriminant $16 g_{1i} g_{2i} \ne 0$ so $\partial_x A_i(q) \ne 0$, and $x k^2 - (x+r_i)k + s_i = 0$ has discriminant $(x+r_i)^2 - 4x s_i = 4x(\gamma_i - s_i) = 4x g_{3i} \ne 0$ so $\partial_k(p_i/x)(q) \ne 0$. Hence $\det\frac{\partial(d, A_i, p_i)}{\partial(d,x,k)}(q) = x\,\partial_x A_i(q)\,\partial_k(p_i/x)(q) \ne 0$, making $(d, p_i, A_i)$ local coordinates with $P_i = \frac{1}{4x}(d A_i - p_i^2)$; $V = 3d\partial_d + 2p_i\partial_{p_i} + A_i\partial_{A_i}$ gives $7 - 3m \ne 0$.
\end{itemize}

\subsection*{A.3. All three charts of the finite origin blow-up \texorpdfstring{$\mathrm{Bl}_{(0,0,0)}\AAf^3$}{Bl\_(0,0,0) A\^3}}
Blowing up $(x,b,z) = (0,0,0)$ introduces $E_0 \cong \PP^2_{[X:B:Z]}$ carrying the conic $D' : XZ - B^2 = 0$ and $m$ lines $L_i : r_i^2 Z - 2r_i s_i B + s_i^2 X = 0$ tangent to $D'$ at $[r_i^2 : r_i s_i : s_i^2]$ (all lying in $X \ne 0$ since $r_i, s_i \ne 0$).
\begin{itemize}[leftmargin=1.8em]\sloppy
  \item \emph{Chart $X = 1$ ($x = \rho, b = \rho k, z = \rho l$):} Set $d' = l - k^2$. Then $D = \rho^2 d'$ and $4P_i = \rho\bigl([4\gamma_i\rho - (\rho+r_i)^2]d' - [\rho(l-k) + s_i - k r_i]^2\bigr)$. Away from $d' = s_i - k r_i = 0$, $E_0 : \rho = 0$ meets $D'$ and at most two $P_i'$ in normal crossings, so $\rho\partial_\rho$ (in normal-crossing coordinates) gives $2(1-m) + m = 2 - m \ne 0$. At the tangency point $(0, s_i/r_i, s_i^2/r_i^2)$, $4\gamma_i\rho - (\rho+r_i)^2 = -r_i^2 + O(\rho)$ is a unit and $\partial_k[\rho(l-k)+s_i-k r_i]|_{\rho=0} = -r_i \ne 0$, so $(\rho, d', v)$ with $P_i = \rho\cdot\mathrm{unit}\cdot(d' - v^2)$ are local coordinates and $\rho\partial_\rho$ holding $(d',v)$ fixed gives $2 - m \ne 0$.
  \item \emph{Chart $Z=1$ (covering the remaining locus with $Z\ne0$):} Interchanging $1$ and $3$ sends $(x,z,r_i,s_i)$ to $(z,x,s_i,r_i)$ with $b,\gamma_i$ fixed, so the preceding identities apply with these substitutions. In particular, at $[0:0:1]$, $L_i|_{X=B=0} = r_i^2 \ne 0$ so all $P_i'$ are units and $D' : X - B^2 = 0$ meets $E_0$ transversely, giving $2 - m \ne 0$.
  \item \emph{Chart $B = 1$ at $[0:1:0]$ ($b = \rho, x = \rho X, z = \rho Z$):} At $X = Z = 0$, $D/\rho^2 = XZ - 1 = -1$ is a unit and $L_i|_{X=Z=0, B=1} = -2 r_i s_i \ne 0$; thus $D'$ and all $P_i'$ are units at $[0:1:0]$ and $\rho\partial_\rho$ gives $2 - m \ne 0$.
\end{itemize}

\subsection*{A.4. Plane at infinity and both charts of the first coordinate-line blow-up}
On $H=\{t=0\}\subset\PP^3_{[x:y:z:t]}$ away from $\{xyz=0\}$, the hypersurface $\{\widetilde D=0\}$, when present, meets $H$ transversely and all $\widetilde{P}_i$ are units, so $t\partial_t$ gives $-(m+2) \ne 0$. By left-vertex symmetry, consider the line $t = z = 0$ away from its endpoints $[0:1:0:0]$ and $[1:0:0:0]$ (so $x \ne 0$ and $y \ne 0$; work in the affine chart $x = 1$ with $(y, z, t)$ where $b = \frac{1}{2}(1 + z - y)$ and $1 - 2b = y - z \ne 0$ at $z = 0$). Blowing up $t = z = 0$ is covered by two standard charts:
\begin{itemize}[leftmargin=1.8em]\sloppy
  \item \emph{Chart I ($z = th$, coordinates $(t, b, h)$, $1 - 2b \ne 0$):} Here $D = (th - b^2)/t^2$ and $P_i = Q_i / (4t^2)$, where
  \[
    Q_i = -(1 - 2b)h + 2s_i b - 4\gamma_i b^2 + t\bigl(4\gamma_i h - 2r_i h + 2b r_i(h+s_i) - (h+s_i)^2\bigr) - r_i^2 t^2 h.
  \]
  Thus $E_1 : t = 0$ has valuation vector $(-2, -2, \dots, -2)$ and residue $-2(1-m) - 2m = -2 \ne 0$.
  \begin{itemize}[leftmargin=1.5em]
    \item If $b \ne 0$, $th - b^2 \ne 0$ at $t = 0$, and $Q_i|_{t=0} = 0$ solves $h = 2b(s_i - 2\gamma_i b)/(1 - 2b)$; the sections for $i,j$ coincide exactly when $s_i-s_j=2b(\gamma_i-\gamma_j)$. Their difference has a simple zero since $b\ne0$ and $\gamma_i\ne\gamma_j$; a third section there would put three $(\gamma_i,s_i)$ on one line. The passing sections and $t=0$ thus have normal crossings, so $t\partial_t$ holding the passing $Q_i$ fixed gives $-2 \ne 0$.
    \item If $b = 0$ and $h \ne 0$, $Q_i(0,0,h) = -h \ne 0$ (all $P_i'$ are units) and $D = (th - b^2)/t^2 = h(t - v^2)/t^2$ with $v = b/\sqrt{h}$; taking $V = 2t\partial_t + v\partial_v$ holding $h$ fixed gives $2(-2) + 2(1 - m) = -2(m+1) \ne 0$.
  \end{itemize}
  The single remaining point $(t,b,h) = (0,0,0)$ ($[x:y:z:t] = [1:1:0:0]$) is blown up in~A.5.
  \item \emph{Chart II ($t = zT$, coordinates $(z, b, T)$, $1 - 2b \ne 0$ at $z = 0$):} Only $T = 0$ ($H'$) is not already in Chart~I. At $T = z = 0$, $4\widetilde{P}_i/z = -(1 - 2b + z) + T(\cdots) = -(1 - 2b) \ne 0$ is a unit for all $i$, while $D = (z - b^2)/(z^2 T^2)$. If $b \ne 0$, $z - b^2$ is also a unit and $(z,T)$ are normal crossings; if $b = 0$, $(z, b, T)$ are local coordinates in which $T$ is transverse to $z$ and $z - b^2$, so $V = T\partial_T$ holding $(z,b)$ fixed gives $\omega_{u_{\mathrm{HR}}}(V) \to -2(1-m) - 3m = -(m+2) \ne 0$.
\end{itemize}

\subsection*{A.5. All three charts of the second blow-up at \texorpdfstring{$(t,b,h) = (0,0,0)$}{(t,b,h) = (0,0,0)}}
Blowing up $(t,b,h) = (0,0,0)$ in Chart~I introduces $E_* \cong \PP^2_{[T:B:H]}$; setting $(t,b,h) = \rho(T,B,H)$ gives $D = (TH - B^2)/T^2$ and $P_i = \rho^{-1}\frac{-H + 2s_i B - s_i^2 T + O(\rho)}{4T^2}$, so $\ord_{E_*} = (0, -1, \dots, -1)$ with residue $-m \ne 0$.
\begin{itemize}[leftmargin=1.8em]\sloppy
  \item \emph{Chart $T = 1$ ($t = \rho, b = \rho k, h = \rho l$):} Setting $d' = l - k^2$, one has $D = d'$ and $4\rho P_i = [4\gamma_i\rho - (1 + r_i\rho)^2]d' - [s_i - k + \rho(l - k r_i)]^2$. Away from $d' = s_i - k = 0$, $\rho = 0$ meets $d' = 0$ and at most two page lines transversely ($\rho\partial_\rho$ gives $-m$). At $(0, s_i, s_i^2)$, the coefficient of $d'$ is $-1 + O(\rho)$ and $\partial_k(s_i - k) = -1 \ne 0$, so $(\rho, d', v)$ with $\rho P_i = \mathrm{unit}\cdot(d' - v^2)$ are local coordinates and $\rho\partial_\rho$ holding $(d',v)$ fixed gives $-m \ne 0$.
  \item \emph{Chart $H = 1$ ($h = \rho, b = \rho k, t = \rho l$):} Covers $\{T = 0, H \ne 0\}$, where $D = (l - k^2)/l^2$ and $P_i = \rho^{-1} l^{-2}\frac{-1 + 2s_i k - s_i^2 l + O(\rho)}{4}$. Along $\rho = l = 0$, if $k\ne0$ and $k\ne1/(2s_i)$ for every $i$ then $D''$ and all $P_i''$ are units; at each of the $m$ distinct nonzero values $k = 1/(2s_i)$, $l - k^2 = -k^2 \ne 0$ is a unit and the single passing $P_i''$ meets $\rho = l = 0$ transversely (normal crossings, residue $-m \ne 0$). At the tangency point $(0,0,0)$ ($[0:0:1]$), all $P_i''$ are units while $D^{1-m}\prod P_i = \rho^{-m} l^{-2}(l - k^2)^{1-m}\cdot\mathrm{unit}$, so $\rho\partial_\rho$ holding $(k,l)$ fixed gives $-m \ne 0$.
  \item \emph{Chart $B = 1$ at $[0:1:0]$ ($b = \rho, t = \rho T, h = \rho H$):} At $T = H = 0$, $TH - 1 = -1 \ne 0$ and $-H + 2s_i - s_i^2 T = 2s_i \ne 0$ for all $i$, so $D''$ and all $P_i''$ are units, leaving normal crossings $\rho = T = 0$ with residue $-m \ne 0$.
\end{itemize}

\subsection*{A.6. Sequential blow-up at pairwise coordinate-line intersections}
By symmetry consider $[1:0:0:0]$ in coordinates $(y, z, t)$ ($x = 1$). Here $\widetilde{D} = z - \frac{1}{4}(1+z-y)^2 = -\frac{1}{4} + O(y,z)$ is a unit and $4\widetilde{P}_i = -yz + t C_i(y,z,t)$ with $C_i(0,0,0) = -g_{3i} \ne 0$ pairwise distinct. Choose the left labels so that the first of the two incident lines in the chosen global order is $z=t=0$. The third line does not contain this point. Blow up $z=t=0$:
\begin{itemize}[leftmargin=1.8em]\sloppy
  \item \emph{Chart 1a ($z = th$, coordinates $(y, t, h)$):} $D = \mathrm{unit}/t^2$ and $4t^2 P_i = -yh + C_i(y, th, t)$. Along $y = t = 0$, $-yh + C_i(0,0,0) = -g_{3i} \ne 0$ is a unit for every $h \in \CC$, so $t\partial_t$ gives $-2 \ne 0$.
  \item \emph{Chart 1b ($t = z v$, coordinates $(y, z, v)$):} $D = \mathrm{unit}/(z^2 v^2)$ and $4\widetilde{P}_i = z(-y + v C_i)$, while the strict transform of the second line $y = t = 0$ is $y = v = 0$. Blow up $y = v = 0$:
    \begin{itemize}[leftmargin=1.5em]
      \item \emph{Chart 2a ($v = y U$, so $t = y z U$, coordinates $(y, z, U)$):} $D = \mathrm{unit}/(y^2 z^2 U^2)$ and $P_i = (-1 + U C_i)/(4 y^2 z^2 U^3)$. Divisors $y = 0$ (residue $-2$), $z = 0$ (residue $-2$), and $U = 0$ (residue $-(m+2)$) are in normal crossings; at $U = 0$, $-1 + U C_i = -1 \ne 0$, while for $U \ne 0$ along $y = z = 0$, $-1 + U C_i(0,0,0) = 0$ occurs at the $m$ distinct values $U = -1/g_{3i} \ne 0$, each smooth and transverse to $y = 0$ and $z = 0$.
      \item \emph{Chart 2b ($y = v W$, so $t = z v$, coordinates $(W, z, v)$):} Only $W = 0$ is new, and in fact for all $W \in \CC$ along $z = v = 0$, $D = \mathrm{unit}/(z^2 v^2)$ and $P_i = (-W + C_i)/(4 z^2 v^2)$, giving residues $-2$ on $z = 0$ and $-2$ on $v = 0$, met transversely at the $m$ distinct points $W = -g_{3i}$.
    \end{itemize}
\end{itemize}
Every point of $Y \setminus \mathcal{U}_g$ is therefore covered, completing the chart verification of \eqref{eq:k3m-formula}.

\subsection*{A.7. Gaussian \texorpdfstring{$K_{3,m}$}{K\_\{3,m\}}: finite points with \texorpdfstring{$D \ne 0$}{D != 0} and smooth rank-two points of \texorpdfstring{$D = 0$}{D = 0}}
In Sections~A.7--A.10, $m \ge 3$, $g = (a_i,b_i,c_i,d_i)_{i=1}^m \in \CC^{4m}$ lies in the dense Zariski open set of general normalized Gaussian data from Section~\ref{subsec:gaussian-k3m}, and all weights are evaluated at $u_{\mathrm{G}} = (1 - m, 1, \dots, 1)$ ($\sum_{i=0}^m u_{\mathrm{G},i} = 1$). On $\{t = 1, D \ne 0\} \setminus \mathcal{U}_g^{\mathrm{G}}$, $1 \le j \le 3$ pages vanish transversely by Proposition~\ref{prop:gaussian-euler-pages}, so $P_{i_1}\partial_{P_{i_1}}$ gives $1 \ne 0$.

On the smooth rank-two locus $\{D = 0\}_{\mathrm{reg}} = \{D = 0\} \setminus \{(\epsilon,\delta,\epsilon\delta):\epsilon,\delta\in\{\pm1\}\}$, at least one of $1 - x^2$, $1 - y^2$, $1 - z^2$ is nonzero (since $x^2 = y^2 = z^2 = 1$ with $1 + 2xyz - x^2 - y^2 - z^2 = 0$ forces $xyz = 1$, i.e., one of the four rank-one nodes). Relabeling $\{1,2,3\}$ so that $\Delta = 1 - x^2 \ne 0$, set $\xi := (y - xz)/\Delta$ and $\eta := (z - xy)/\Delta$; then
\[
  D = \Delta(1 - \xi^2 - 2x\xi\eta - \eta^2), \qquad
  p_i = \Delta(a_i\xi + b_i\eta - c_i), \qquad
  \Delta P_i = A_i D - p_i^2.
\]
Along $D = 0$, $\ker S$ is spanned by $k = (\xi, \eta, -1)^\top$. The only rank-two kernel directions $[k] \in \PP^2$ with a zero coordinate are the six points $[0:1:\pm 1], [1:0:\pm 1], [1:\pm 1:0]$ (if $k_1=0$, then $k_2+zk_3=zk_2+k_3=0$ with $(k_2,k_3)\ne(0,0)$ forces $z=\pm1$ and $k_2=\mp k_3$; permute the indices). General page hyperplanes $v_i \cdot k = 0$ miss those six points and meet pairwise transversely in $\{D = 0\}_{\mathrm{reg}}$ at $q_{ij}$ of \eqref{eq:gauss-double-contact}, with no three meeting. If $0$ pages vanish at $q \in \{D = 0\}_{\mathrm{reg}}$, $\nabla D(q) \ne \zeros$ makes $D$ part of local coordinates and $D\partial_D$ gives $1 - m \ne 0$. At any page contact $q$, $\xi\eta \ne 0$ implies $\partial_x D|_{(D=0,\xi,\eta)} = -2\Delta\xi\eta \ne 0$, so $(D, \xi, \eta)$ are local analytic coordinates:
\begin{itemize}[leftmargin=1.8em]\sloppy
  \item If $j \in \{1,2\}$ pages vanish at $q$ with $A_i(q) \ne 0$ (which holds at every double contact $q_{ij}$ since $d_i$ varies independently in $A_i = d_i\Delta - a_i^2 - b_i^2 + 2a_i b_i x$ with $\Delta(q_{ij}) \ne 0$), setting $V_i := p_i/\sqrt{A_i}$ gives independent tangential differentials on $D = 0$, so $(D, V_i)$ extend to local coordinates with $P_i = \mathrm{unit}\cdot(D - V_i^2)$ and $2D\partial_D + \sum V_i\partial_{V_i}$ yields $2(1 - m + j)$ (nonzero except at $m = 3, j = 2$).
  \item At an isolated point $q$ where $D = p_i = A_i = 0$ (missed generically by $P_j$ for $j \ne i$), notice first that $y = \xi + x\eta$ and $z = \eta + x\xi$ has Jacobian determinant $\det\frac{\partial(x,y,z)}{\partial(x,\xi,\eta)} = 1 - x^2 = \Delta \ne 0$, so $(x, \xi, \eta)$ are coordinates on $\{\Delta \ne 0\}$. Here $A_i(x)$ has discriminant $4(d_i - a_i^2)(d_i - b_i^2) \ne 0$ with roots $x \ne \pm 1$, so $A_i'(x(q)) \ne 0$, while at fixed $x = x(q)$ the line $a_i\xi + b_i\eta = c_i$ meets the smooth conic $\xi^2 + 2x\xi\eta + \eta^2 = 1$ transversely at $q$, making $\det\frac{\partial(D, p_i)}{\partial(\xi, \eta)}(q) \ne 0$ and hence $\det\frac{\partial(D, p_i, A_i)}{\partial(x, \xi, \eta)}(q) = A_i'(x(q))\det\frac{\partial(D, p_i)}{\partial(\xi, \eta)}(q) \ne 0$. With $\Delta P_i = A_i D - p_i^2$, $V = 3D\partial_D + 2p_i\partial_{p_i} + A_i\partial_{A_i}$ gives $7 - 3m \ne 0$.
\end{itemize}

\subsection*{A.8. Gaussian \texorpdfstring{$K_{3,m}$}{K\_\{3,m\}}: all three charts at the four finite Cayley nodes}
At any of the four rank-one nodes $(x_0, y_0, z_0) = (\pm 1, \pm 1, x_0 y_0)$, $(X_0, L, Y_0) = (1 - x^2,\, z - xy,\, 1 - y^2)$ are local coordinates ($\det\frac{\partial(X_0,L,Y_0)}{\partial(x,y,z)}(x_0,y_0,z_0) = -4 x_0 y_0 = \pm 4 \ne 0$) satisfying \eqref{eq:cayley-node-local}. Blow up $(X_0, L, Y_0) = (0,0,0)$ with exceptional divisor $E_{\mathrm{node}} \cong \PP^2_{[X_0:L:Y_0]}$:
\begin{itemize}[leftmargin=1.8em]\sloppy
  \item \emph{Chart $X_0 = \rho$, $L = \rho k$, $Y_0 = \rho(k^2 + e)$:} By \eqref{eq:cayley-node-local},
  \[
    D = \rho^2 e, \qquad P_i = \rho\bigl\{[(d_i - a_i^2)\rho - r_i^2] e - (s_i - k r_i)^2\bigr\}.
  \]
  On $\rho = 0$, the strict separator $e = 0$ is a smooth conic and the strict pages are the $m$ distinct tangent lines, given here by $e=-(k-s_i(0)/r_i(0))^2$. Each touches the conic at $e=0$, $k=s_i(0)/r_i(0)$; no three tangents concur. Away from $e = s_i(0) - k r_i(0) = 0$, $\rho = 0$ meets $e = 0$ and at most two strict pages in normal crossings, so $\rho\partial_\rho$ with the passing strict factors fixed gives $2(1 - m) + m = 2 - m \ne 0$. At the tangency $\rho = e = s_i(0) - k r_i(0) = 0$, $(d_i - a_i^2)\rho - r_i^2 = -r_i(0)^2 + O(\rho)$ is a unit and $\partial_k(s_i - k r_i)|_{\rho=0} = -r_i(0) \ne 0$, so $(\rho, e, V_i)$ with $P_i = \rho\cdot\mathrm{unit}\cdot(e - V_i^2)$ are local coordinates and $\rho\partial_\rho$ holding $(e, V_i)$ fixed gives $2 - m \ne 0$.
  \item \emph{Chart $Y_0 = \rho$:} Obtained identically by interchanging $x \leftrightarrow y$ ($X_0 \leftrightarrow Y_0$, $r_i \leftrightarrow s_i$), giving $2 - m \ne 0$.
  \item \emph{Chart $L = \rho$ at $[0:1:0]$ ($X_0 = \rho \tilde{X}$, $L = \rho$, $Y_0 = \rho \tilde{Y}$):} At $\tilde{X} = \tilde{Y} = 0$, $D/\rho^2 = \tilde{X}\tilde{Y} - 1 = -1 \ne 0$ and $(P_i/\rho)|_{\rho=\tilde{X}=\tilde{Y}=0} = 2 r_i(0) s_i(0) \ne 0$ for all $i$, so all strict transforms are units and $\rho\partial_\rho$ gives $2 - m \ne 0$.
\end{itemize}

\subsection*{A.9. Gaussian \texorpdfstring{$K_{3,m}$}{K\_\{3,m\}}: plane at infinity and both charts of a coordinate-line blow-up}
In homogeneous coordinates $[x:y:z:t] \in \PP^3$, let $M(t)$ have diagonal $t$ and off-diagonals $x,y,z$, and set $G := \det M(t) = 2xyz - t(x^2 + y^2 + z^2) + t^3$ and $H_i := v_i^\top \adj(M(t)) v_i$, so $D = G/t^3$ and $P_i = (d_i G - t H_i)/t^3$. At any point of $\{t = 0, xyz \ne 0\}$, $G \ne 0$ and $d_i G \ne 0$ are units, so $t\partial_t$ gives $-3(1-m) - 3m = -3 \ne 0$.

By left-vertex symmetry, consider a non-vertex point on the coordinate line $z = t = 0$, setting $x = 1$ with $y \ne 0$. Since $\partial_z G|_{(t=z=0)} = 2y \ne 0$, $(t, G, y)$ are local coordinates and blowing up $\{t = z = 0\}$ coincides locally with blowing up $\{t = G = 0\}$:
\begin{itemize}[leftmargin=1.8em]\sloppy
  \item \emph{Chart I ($G = th$, coordinates $(t, h, y)$ with $y \ne 0$):} Here $D = h / t^2$ and $P_i = (d_i h - H_i)/t^2$, with $H_i|_{t=0} = -(b_i y - c_i)^2$. On $t = 0$, the strict pages $h = -(b_i y - c_i)^2 / d_i$ meet pairwise transversely away from $h = 0$ with no triple intersections (writing $\ell_i=(b_i y-c_i x)/\sqrt{d_i}$, each difference of squares factors into distinct linear forms; for each sign choice $\ell_i\pm\ell_j$ and $\ell_i\pm\ell_k$ are generically independent). Away from $h = b_i y - c_i = 0$, $t\partial_t$ holding passing strict factors fixed gives $-2(1-m) - 2m = -2 \ne 0$. At a page-separator tangency $t = h = 0$, $y = c_i/b_i \ne 0$, introduce
  \[
    \Delta_t := t^2 - 1, \qquad R_i := t(a_i^2 + b_i^2) - 2a_i b_i, \qquad p_i^h := c_i\Delta_t - a_i(ty - z) - b_i(tz - y),
  \]
  which satisfy the exact polynomial identity $\Delta_t H_i = R_i G + (p_i^h)^2$, and hence
  \[
    \Delta_t(d_i h - H_i) = (d_i\Delta_t - t R_i)h - (p_i^h)^2.
  \]
  At $t = 0$, $\Delta_t = -1$, $d_i\Delta_t - t R_i = -d_i \ne 0$ is a unit, and $p_i^h|_{t=0} = b_i y - c_i$ has $\partial_y p_i^h|_{t=0} = b_i \ne 0$; thus $(t, h, V_i)$ with $d_i h - H_i = \mathrm{unit}\cdot(h - V_i^2)$ are local coordinates and $t\partial_t$ holding $(h, V_i)$ fixed gives $-2 \ne 0$.
  \item \emph{Chart II ($t = G\lambda$, coordinates $(G, \lambda, y)$ at $\lambda = 0$):} Here $D = (G^2\lambda^3)^{-1}$ and $P_i = (d_i - \lambda H_i)/(G^2\lambda^3)$; at $\lambda = 0$, $d_i - \lambda H_i = d_i \ne 0$ is a unit for every $i$, so $\lambda\partial_\lambda$ holding $(G,y)$ fixed gives $-3 \ne 0$.
\end{itemize}

\subsection*{A.10. Gaussian \texorpdfstring{$K_{3,m}$}{K\_\{3,m\}}: sequential blow-up at the three coordinate vertices at infinity}
By symmetry consider $[1:0:0:0]$ in affine coordinates $(y, z, t)$ ($x = 1$). Normalizing $f_0 := D$ and $f_i := P_i / d_i$ ($1 \le i \le m$), every factor takes the uniform shape
\[
  f_i = \frac{2yz + t C_i(y,z,t)}{t^3} \quad (0 \le i \le m), \qquad
  C_0 := -(1 + y^2 + z^2) + t^2, \qquad C_i := C_0 - H_i / d_i,
\]
where the constants $C_0(0) = -1$ and $C_i(0) = -1 + c_i^2 / d_i$ ($1 \le i \le m$) are generically nonzero and pairwise distinct. Blow up the first incident coordinate line $z = t = 0$:
\begin{itemize}[leftmargin=1.8em]\sloppy
  \item \emph{Chart 1a ($z = th$, coordinates $(y, t, h)$):} $f_i = t^{-2}(2yh + C_i(y, th, t))$. Above the vertex ($y = t = 0$), $2yh + C_i = C_i(0) \ne 0$ is a unit for every $h \in \CC$ and $0 \le i \le m$, so $t\partial_t$ gives $-2 \ne 0$.
  \item \emph{Chart 1b ($t = z w$, coordinates $(y, z, w)$):} $f_i = z^{-2} w^{-3}(2y + w C_i(y, z, zw))$, and the strict transform of the second incident coordinate line $y = t = 0$ is $y = w = 0$. Blowing up $y = w = 0$ yields two charts:
    \begin{itemize}[leftmargin=1.5em]
      \item \emph{Chart 2a ($w = y W$, coordinates $(y, z, W)$):} $f_i = z^{-2} y^{-2} W^{-3}(2 + W C_i)$. Along the fiber over the vertex ($z = y = 0$), the $m + 1$ strict factors $2 + W C_i(0)$ have pairwise distinct simple roots $W = -2/C_i(0) \ne 0$ disjoint from $W = 0$, so at most one strict factor vanishes at any point and $y\partial_y$ (holding the passing strict factor or $W$ fixed) gives $-2 \ne 0$.
      \item \emph{Chart 2b ($y = w W$, coordinates $(W, z, w)$):} $f_i = z^{-2} w^{-2}(2W + C_i)$. Over the vertex ($z = 0$ and $w W = 0$): when $w = 0$, the strict factors $2W + C_i(0)$ have pairwise distinct simple roots in $W$, so $w\partial_w$ (holding any passing strict factor fixed) gives $-2 \ne 0$; when $W = 0, z = 0, w \ne 0$, all strict factors equal $C_i(0) \ne 0$ and $z\partial_z$ gives $-2 \ne 0$.
    \end{itemize}
\end{itemize}
Since the three coordinate lines on $t = 0$ have no triple intersection, every boundary point of the blown-up Gaussian compactification is covered, completing the chart verification of \eqref{eq:k3m-gaussian-formula}.

%======================================================================
\section{Small-Graph Reduction Schema, \texorpdfstring{$7$}{7}-Vertex Prime Table, and Artifact Manifest}
\label{app:catalog-manifest}

\subsection*{B.1. Acyclic reduction DAG and \texorpdfstring{$7$}{7}-vertex prime classification}
The catalog lists all $996$ nonisomorphic connected graphs on $1\le n\le7$ vertices. Each row records its Atlas number, graph6 code, edges, model-specific bounds and evidence, together with the Atlas numbers of any smaller graphs used. The builder applies the following reductions in order. Independent checks verify graph isomorphism classes, the reductions, and the bound arithmetic against the direct certificates.
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item \emph{Chordal base:} $\eMLD(G) = \MLD(G) = 1$ (Corollary~\ref{cor:chordal-emld1}).
  \item \emph{Clique-separator factorization:} If $V = V_1 \cup V_2$ along a clique separator $C = V_1 \cap V_2$, $\eMLD(G) = \eMLD(G[V_1])\eMLD(G[V_2])$ and $\MLD(G) = \MLD(G[V_1])\MLD(G[V_2])$, referencing strictly smaller induced vertex sets.
  \item \emph{Universal-vertex (cone) reduction:} If $U_{\mathrm{univ}} \ne \varnothing$ is the set of universal vertices of $G$ ($G = G_0 * K_{|U_{\mathrm{univ}}|}$ with $G_0 = G[V \setminus U_{\mathrm{univ}}]$), repeated application of Proposition~\ref{prop:cone-wheel} reduces $\eMLD(G) = \MLD(G)$ to $\prod_j \MLD(H_j)$ over the connected components $H_j$ of $G_0$.
  \item \emph{Prime graphs.} There are $1,3,19,153$ on $4,5,6,7$ vertices. Cycles, $K_{2,m}$ and one-edge chordal completions have explicit degree formulas. A degree-two clique blow-down uses a smaller graph (Theorem~\ref{thm:main-structural-census}(b) and \cite[Theorem~33]{metya2026oneedge}); for example, Atlas~\#949 reduces to the five-cycle, Atlas~\#38. Theorem~\ref{thm:main-k3m} determines both extremal and Gaussian $K_{3,m}$ degrees. Direct bounds from Proposition~\ref{prop:polar-cert} certify further degrees when they agree. Each unresolved model retains its proved bounds.
\end{enumerate}

For a cone step the catalog stores the components obtained after deleting the first listed universal vertex. It applies the reduction recursively to those smaller components. At a fixed graph, let $[L_e,U_e]$ and $[L_g,U_g]$ be the available extremal and Gaussian bounds, using $+\infty$ for a missing upper bound. Theorem~\ref{thm:main-comparison}(a) improves $U_e$ to $\min(U_e,U_g)$ and $L_g$ to $\max(L_g,L_e)$ in a single pass. For instance the Gaussian upper bound $35$ for Atlas~\#1084 also bounds its extremal degree. Neither update uses the other updated endpoint.

Table~\ref{tab:prime-7} lists all $37$ prime graphs on $n = 7$ vertices for which both $\eMLD(G)$ and $\MLD(G)$ are certified exact in characteristic zero. Among the remaining $153 - 37 = 116$ prime graphs on $n = 7$ vertices, $9$ have exact certified $\eMLD$ only, $6$ have exact certified $\MLD$ only, and $101$ have neither degree determined. All $116$ have simple-fiber witnesses in both characteristics $32003$ and $65521$. Table~\ref{tab:prime-7-partial} gives their individual results.

\begin{table}[H]
\centering
\caption{All $37$ prime graphs on $n = 7$ vertices with certified exact pairs $(\eMLD(G), \MLD(G))$, with certification source (\texttt{cyc}: cycle; \texttt{K2m}: $K_{2,5}$; \texttt{1-fill}: Theorem~\ref{thm:main-structural-census}(a); \texttt{deg2}: degree-$2$ clique blow-up of a smaller graph in Table~\ref{tab:prime-6}; \texttt{polar}: Proposition~\ref{prop:polar-cert} / Theorems~\ref{thm:main-k3m}, \ref{thm:k34-hilbert}).}
\label{tab:prime-7}
\scriptsize
\setlength{\tabcolsep}{3.6pt}
\begin{tabular}{@{}rlrrrl@{\hspace{1.3em}}rlrrrl@{}}
\toprule
Atlas & \texttt{graph6} & $|E|$ & $\eMLD$ & $\MLD$ & Rule & Atlas & \texttt{graph6} & $|E|$ & $\eMLD$ & $\MLD$ & Rule \\
\midrule
353  & \texttt{FhCKG}             & 7  & 57  & 129 & \texttt{cyc}    & 1007 & \texttt{FreRW}                  & 12 & 122 & 141 & \texttt{polar} \\
448  & \texttt{FhEIG}             & 8  & 52  & 93  & \texttt{polar}  & 1037 & \texttt{F@N\textasciitilde o}   & 13 & 6   & 7   & \texttt{1-fill} \\
577  & \texttt{FhEMG}             & 9  & 26  & 49  & \texttt{deg2}   & 1045 & \texttt{FNxYo}                  & 13 & 10  & 11  & \texttt{1-fill} \\
670  & \texttt{F]rE?}             & 10 & 10  & 11  & \texttt{K2m}    & 1059 & \texttt{Fp\textasciitilde oW}   & 13 & 12  & 13  & \texttt{1-fill} \\
707  & \texttt{FdZKO}             & 10 & 20  & 29  & \texttt{deg2}   & 1066 & \texttt{F@\textasciicircum vo}  & 13 & 22  & 27  & \texttt{polar} \\
721  & \texttt{FMjDO}             & 10 & 20  & 29  & \texttt{deg2}   & 1068 & \texttt{F\textasciitilde yOW}   & 13 & 16  & 21  & \texttt{polar} \\
801  & \texttt{F?F\textasciitilde o} & 11 & 8 & 9  & \texttt{1-fill} & 1072 & \texttt{Fljwo}                  & 13 & 22  & 27  & \texttt{polar} \\
846  & \texttt{FpTz?}             & 11 & 26  & 31  & \texttt{polar}  & 1073 & \texttt{F\textasciigrave\textbackslash tw} & 13 & 18 & 23 & \texttt{polar} \\
863  & \texttt{F\textasciigrave\textasciitilde PG} & 11 & 16 & 25 & \texttt{deg2} & 1087 & \texttt{FgF\textasciitilde o} & 13 & 8 & 9 & \texttt{1-fill} \\
873  & \texttt{FK\textasciigrave zo} & 11 & 17 & 25 & \texttt{deg2} & 1128 & \texttt{F@\textasciicircum\textasciitilde o} & 14 & 8 & 9 & \texttt{1-fill} \\
878  & \texttt{F\{cZG}            & 11 & 11  & 17  & \texttt{deg2}   & 1148 & \texttt{FFx\{w}                 & 14 & 11  & 11  & \texttt{1-fill} \\
934  & \texttt{FnwWo}             & 12 & 10  & 11  & \texttt{1-fill} & 1160 & \texttt{FFy\}o}                 & 14 & 13  & 13  & \texttt{1-fill} \\
948  & \texttt{FBY|o}             & 12 & 20  & 29  & \texttt{polar}  & 1164 & \texttt{Ffw\}o}                 & 14 & 4   & 5   & \texttt{1-fill} \\
949  & \texttt{FhffG}             & 12 & 11  & 17  & \texttt{deg2}   & 1183 & \texttt{FFz]w}                  & 15 & 8   & 9   & \texttt{1-fill} \\
958  & \texttt{FyUyG}             & 12 & 6   & 7   & \texttt{1-fill} & 1195 & \texttt{FFy\}w}                 & 15 & 9   & 9   & \texttt{1-fill} \\
960  & \texttt{FfxbO}             & 12 & 34  & 39  & \texttt{polar}  & 1204 & \texttt{Ffw\}w}                 & 15 & 9   & 9   & \texttt{1-fill} \\
991  & \texttt{FpLYw}             & 12 & 23  & 33  & \texttt{polar}  & 1216 & \texttt{FJ\textasciicircum\textasciitilde o} & 16 & 4 & 5 & \texttt{1-fill} \\
995  & \texttt{FFxso}             & 12 & 18  & 23  & \texttt{deg2}   & 1225 & \texttt{Ffy\}w}                 & 16 & 9   & 9   & \texttt{1-fill} \\
1002 & \texttt{Ffwhg}             & 12 & 16  & 21  & \texttt{deg2}   &      &                                 &    &     &     &                 \\
\bottomrule
\end{tabular}
\end{table}

\begingroup
\footnotesize
\setlength{\tabcolsep}{5pt}
\setlength{\LTpre}{6pt}
\begin{longtable}{@{}r l r r@{\hspace{1.5em}}r l r r@{}}
\caption{The remaining $116$ seven-vertex prime graphs. A bare integer is an exact characteristic-zero generic degree. Brackets give proved bounds, and $\ge L$ denotes a certified lower bound.}\label{tab:prime-7-partial}\\
\toprule
Atlas & \texttt{graph6} & $\eMLD$ & $\MLD$ & Atlas & \texttt{graph6} & $\eMLD$ & $\MLD$\\
\midrule
\endfirsthead
\multicolumn{8}{c}{\tablename~\thetable\ (continued)}\\
\toprule
Atlas & \texttt{graph6} & $\eMLD$ & $\MLD$ & Atlas & \texttt{graph6} & $\eMLD$ & $\MLD$\\
\midrule
\endhead
\midrule
\multicolumn{8}{r}{Continued on the following page}\\
\endfoot
\bottomrule
\endlastfoot
449 & \texttt{FhEK\_} & $[63,65]$ & $[113,115]$ & 1000 & \texttt{FLUmW} & $\ge113$ & $\ge137$ \\
558 & \texttt{FXJGg} & $[28,29]$ & $\ge39$ & 1001 & \texttt{FLNMW} & $\ge82$ & $\ge97$ \\
571 & \texttt{FpUK\_} & $[33,34]$ & $[45,46]$ & 1003 & \texttt{Floxo} & $\ge100$ & $\ge125$ \\
572 & \texttt{FhEM\_} & $[44,52]$ & 85 & 1004 & \texttt{FBfnO} & $\ge105$ & $\ge119$ \\
573 & \texttt{FlO[O} & $[65,78]$ & $\ge121$ & 1005 & \texttt{FEl\textasciitilde{}?} & $\ge105$ & $\ge125$ \\
578 & \texttt{FlgGg} & $[49,51]$ & $[87,89]$ & 1064 & \texttt{F\}th\_} & 20 & $\ge25$ \\
580 & \texttt{FhcYG} & $[57,75]$ & 113 & 1067 & \texttt{FBY\textasciitilde{}o} & 24 & $\ge29$ \\
581 & \texttt{FhELO} & $[63,81]$ & $\ge121$ & 1075 & \texttt{Fhe\textbar{}o} & $\ge68$ & $\ge91$ \\
701 & \texttt{FsdoW} & $[24,26]$ & 35 & 1084 & \texttt{F@vng} & $[32,35]$ & $[33,35]$ \\
708 & \texttt{FMowo} & $[25,26]$ & 35 & 1088 & \texttt{FreVW} & 32 & $\ge33$ \\
709 & \texttt{Fhf\_g} & $\ge56$ & $\ge93$ & 1089 & \texttt{FHf\textasciicircum{}o} & $\ge40$ & $\ge41$ \\
712 & \texttt{FheoW} & $[60,63]$ & $[99,100]$ & 1090 & \texttt{F\textasciicircum{}TmO} & $\ge52$ & $\ge57$ \\
714 & \texttt{FhEKw} & $\ge39$ & $\ge65$ & 1092 & \texttt{F@vvo} & $\ge42$ & $\ge43$ \\
715 & \texttt{FhFMO} & $\ge48$ & $\ge77$ & 1093 & \texttt{FFh\}o} & $\ge36$ & $\ge37$ \\
717 & \texttt{FhEMg} & $\ge52$ & $\ge89$ & 1094 & \texttt{FHvTw} & $\ge50$ & $\ge55$ \\
719 & \texttt{FhdQW} & $\ge67$ & $\ge109$ & 1095 & \texttt{FBnew} & $\ge52$ & $\ge53$ \\
722 & \texttt{FhEJW} & $\ge52$ & $\ge89$ & 1096 & \texttt{FXU]w} & $\ge46$ & $\ge55$ \\
723 & \texttt{F]MIO} & $\ge67$ & $\ge107$ & 1097 & \texttt{FhNvO} & $\ge37$ & $\ge37$ \\
727 & \texttt{FMohg} & $[110,125]$ & $\ge189$ & 1098 & \texttt{FYU\textbackslash{}w} & 32 & $\ge37$ \\
729 & \texttt{FlBHo} & $\ge93$ & $\ge165$ & 1100 & \texttt{F\textbackslash{}VMo} & $\ge110$ & $\ge119$ \\
730 & \texttt{FhUk\_} & $\ge166$ & $\ge257$ & 1101 & \texttt{FJe\textasciitilde{}O} & $\ge52$ & $\ge53$ \\
830 & \texttt{FcBzo} & 28 & $\ge33$ & 1102 & \texttt{FIm\textasciitilde{}\_} & $\ge46$ & $\ge51$ \\
834 & \texttt{FheTg} & $\ge28$ & $\ge41$ & 1103 & \texttt{Floxw} & $\ge49$ & $\ge61$ \\
842 & \texttt{FFx]?} & $\ge29$ & $\ge41$ & 1104 & \texttt{Fb]lg} & $\ge119$ & $\ge141$ \\
847 & \texttt{F?]\textasciitilde{}\_} & $[41,46]$ & $[57,58]$ & 1105 & \texttt{FbY\textbar{}o} & $\ge125$ & $\ge147$ \\
850 & \texttt{Fhff?} & 27 & $[37,39]$ & 1106 & \texttt{FzeRW} & $\ge76$ & $\ge83$ \\
852 & \texttt{FheyG} & $\ge62$ & $\ge79$ & 1134 & \texttt{FBx\textasciitilde{}g} & $\ge20$ & $\ge25$ \\
855 & \texttt{Fhbwo} & $\ge52$ & $\ge69$ & 1136 & \texttt{F\textasciitilde{}v\_W} & $\ge16$ & $\ge21$ \\
857 & \texttt{FNohg} & $\ge72$ & $\ge97$ & 1137 & \texttt{F\textasciicircum{}vm?} & $\ge34$ & $\ge39$ \\
858 & \texttt{Flg[g} & $\ge73$ & $\ge97$ & 1153 & \texttt{FFy\}g} & $\ge28$ & $\ge29$ \\
859 & \texttt{FsW\textbar{}\_} & $\ge64$ & $\ge89$ & 1155 & \texttt{FBnng} & $\ge29$ & $\ge29$ \\
861 & \texttt{FKhZg} & $\ge64$ & $\ge89$ & 1156 & \texttt{FLp\textbar{}w} & $\ge25$ & $\ge25$ \\
862 & \texttt{FhuoW} & $[88,92]$ & $\ge119$ & 1157 & \texttt{FIm\textasciitilde{}g} & $\ge27$ & $\ge27$ \\
865 & \texttt{FfxcG} & $\ge72$ & $\ge99$ & 1158 & \texttt{F\textasciigrave{}]\textasciitilde{}g} & $\ge20$ & $\ge21$ \\
866 & \texttt{FDpjg} & $\ge59$ & $\ge81$ & 1159 & \texttt{Fbh\textbar{}w} & $\ge32$ & $\ge37$ \\
869 & \texttt{FlkYG} & $\ge56$ & $\ge77$ & 1161 & \texttt{FbY\textbar{}w} & $\ge30$ & $\ge35$ \\
874 & \texttt{FlhWo} & $\ge98$ & $\ge125$ & 1163 & \texttt{F@\textasciitilde{}vg} & $\ge20$ & $\ge21$ \\
875 & \texttt{FBjN\_} & $\ge112$ & $\ge153$ & 1165 & \texttt{FBzvo} & $\ge90$ & $\ge97$ \\
876 & \texttt{FLNMO} & $\ge201$ & $\ge255$ & 1166 & \texttt{FJfno} & $\ge24$ & $\ge25$ \\
877 & \texttt{Frq\_w} & $\ge170$ & $\ge225$ & 1167 & \texttt{FJnVW} & $\ge85$ & $\ge89$ \\
947 & \texttt{FhdYw} & $[16,18]$ & 25 & 1168 & \texttt{FLvbw} & $\ge68$ & $\ge73$ \\
973 & \texttt{FC\textasciicircum{}bw} & 26 & $[33,34]$ & 1169 & \texttt{FFzbw} & $\ge82$ & $\ge89$ \\
974 & \texttt{FLrFo} & $\ge32$ & $\ge37$ & 1170 & \texttt{FzM]W} & $\ge219$ & $\ge241$ \\
977 & \texttt{FC\textbackslash{}vW} & 28 & $[35,37]$ & 1171 & \texttt{FFzn\_} & $\ge42$ & $\ge49$ \\
978 & \texttt{F?\textasciicircum{}vo} & $\ge38$ & $\ge45$ & 1200 & \texttt{Ff]mw} & $\ge25$ & $\ge25$ \\
980 & \texttt{Fl]YG} & $\ge46$ & $\ge55$ & 1201 & \texttt{FU\textbackslash{}\textasciitilde{}W} & $\ge24$ & $\ge25$ \\
981 & \texttt{FPT\}o} & $\ge32$ & $\ge41$ & 1202 & \texttt{FBz\textasciitilde{}o} & $\ge38$ & $\ge39$ \\
983 & \texttt{Fl]oW} & $\ge44$ & $\ge57$ & 1203 & \texttt{FF\textasciitilde{}ew} & $\ge26$ & $\ge27$ \\
984 & \texttt{FXT[w} & $[28,30]$ & 41 & 1206 & \texttt{Fs\textbackslash{}zw} & $\ge20$ & $\ge21$ \\
985 & \texttt{FQ\textbackslash{}sw} & $\ge34$ & $\ge43$ & 1209 & \texttt{FLvng} & $\ge77$ & $\ge81$ \\
988 & \texttt{FHN]o} & $\ge41$ & $\ge53$ & 1210 & \texttt{FF\textasciitilde{}n\_} & $\ge79$ & $\ge79$ \\
989 & \texttt{FDh\}o} & $\ge30$ & $\ge39$ & 1211 & \texttt{Ff\textasciitilde{}\textasciigrave{}w} & 12 & $\ge13$ \\
992 & \texttt{FFhuo} & $\ge64$ & $\ge69$ & 1212 & \texttt{Fhf\textasciitilde{}o} & $\ge113$ & $\ge119$ \\
993 & \texttt{FBjew} & $\ge78$ & $\ge87$ & 1226 & \texttt{Ff\textasciitilde{}ew} & $\ge8$ & $\ge9$ \\
994 & \texttt{FF\textbar{}cg} & $\ge70$ & $\ge79$ & 1231 & \texttt{Ffx\textbar{}w} & $\ge36$ & $\ge37$ \\
997 & \texttt{FFhmo} & $\ge93$ & $\ge109$ & 1232 & \texttt{Ff\textasciitilde{}dw} & $\ge25$ & $\ge25$ \\
998 & \texttt{FL\textasciitilde{}Cg} & $\ge76$ & $\ge85$ & 1233 & \texttt{FFz\textasciitilde{}o} & $\ge52$ & $\ge53$ \\
999 & \texttt{FKN\textasciicircum{}O} & $\ge78$ & $\ge87$ & 1243 & \texttt{FNz\textasciitilde{}o} & $\ge28$ & $\ge29$ \\
\end{longtable}
\endgroup

\subsection*{B.2. Eight-vertex contraction certificates and census}
To accompany Theorem~\ref{thm:main-comparison}(c) and Remark~\ref{rem:contraction-equality}, we record two certified $8$-vertex families spanning all possible common-neighbor counts $|C| = |N_G(u) \cap N_G(v)|$ together with a complete contraction census across all connected graphs of order $n \le 8$:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item \emph{Split-hub $K_{2,5}$ graphs ($0 \le |C| \le 5$):} Splitting one hub of $K_{2,5}$ into an edge $e = uv$ sharing $|C| = c \in \{0,1,2,3,4,5\}$ of the five shore vertices and dividing the remaining $5 - c$ vertices into subsets of sizes $\lceil(5-c)/2\rceil$ and $\lfloor(5-c)/2\rfloor$ yields six $8$-vertex prime graphs contracting along $e$ to $K_{2,5}$ (where $(\eMLD(K_{2,5}), \MLD(K_{2,5})) = (10, 11)$). Adding the two edges from $u,v$ to the opposite hub gives a $2$-variable chordal-completion system, for which $12$ exact characteristic-zero $\QQ$-RURs (Proposition~\ref{prop:polar-cert}(c), verified also on the original $8$-vertex variogram/covariance and precision equations modulo $p = 32003$, and matched by $24$ saturated finite-field fibers at $p = 32003,65521$) certify the source lower bounds in Table~\ref{tab:contraction-8}. Every bound exceeds the corresponding target degree.
  \item \emph{Exact-degree joins $K_t * C_s$ ($0 \le |C| \le 6$):} The right half of Table~\ref{tab:contraction-8} exhibits $8$-vertex graphs with \emph{both} generic degrees known exactly (by Proposition~\ref{prop:cone-wheel} and the cycle formulas), showing strict drops for $0 \le |C| \le 5$ and equality $(49,49) \to (49,49)$ on the two-apex edge of $K_2 * C_6$ ($|C| = 6$).
  \item \emph{Complete $n \le 8$ contraction audit:} Enumerating all $10{,}664$ marked edges across the $995$ connected graphs on $2 \le n \le 7$ vertices and all $160{,}220$ marked edges across the $11{,}117$ nonisomorphic connected $8$-vertex graphs (independently cross-checked against \texttt{nauty} canonical labels via \texttt{geng -c 8} and \texttt{labelg}) and comparing independently derived degree intervals (without invoking edge-contraction monotonicity) yields zero violations: on $2 \le n \le 7$, $10{,}664 / 10{,}664$ contractions are resolved directly by the catalog intervals ($5{,}102$ equalities, $5{,}554$ strict drops, $8$ touching intervals in \HR{}; $5{,}103$, $5{,}554$, $7$ in Gaussian), and on $n = 8$, independent bounds certify the weak inequality for $144{,}056$ \HR{} and $142{,}952$ Gaussian contractions (including $95{,}782$ \HR{} and $94{,}790$ Gaussian contractions where both endpoint degrees are exact). The bounds are inconclusive for the other $16{,}164$ and $17{,}268$, respectively. On the $116$ unresolved $7$-vertex prime graphs in Table~\ref{tab:prime-7-partial}, $\max_{e \in E(G)} d(G/e)$ matches the certified lower bound on Atlas~\#947, \#1136, \#1158, and \#1226 in both models.
\end{enumerate}

\begin{table}[htbp]
\centering
\caption{Eight-vertex edge-contraction certificates across common-neighbor counts $|C|$: characteristic-zero $\QQ$-RUR lower bounds on split-hub $K_{2,5}$ graphs contracting to $K_{2,5}$ with $(\eMLD,\MLD) = (10,11)$ (left), and exact pairs $(\eMLD,\MLD)$ on $8$-vertex cycle joins (right).}
\label{tab:contraction-8}
\footnotesize
\setlength{\tabcolsep}{3.8pt}
\begin{tabular}{@{}rlrr@{\hspace{1.3em}}rlrr@{}}
\toprule
$|C|$ & Split-hub \texttt{graph6} & $\eMLD \ge$ & $\MLD \ge$ & $|C|$ & Marked join $(G,e)$ & $(\eMLD,\MLD)_G$ & $(\eMLD,\MLD)_{G/e}$ \\
\midrule
$0$ & \texttt{GdibB?} & $45$ & $59$ & $0$ & $C_8$, rim edge         & $(120, 321)$ & $(57, 129)$ \\
$1$ & \texttt{GfibB?} & $36$ & $49$ & $1$ & $K_1 * C_7$, rim edge   & $(129, 129)$ & $(49, 49)$  \\
$2$ & \texttt{GfydB?} & $57$ & $75$ & $2$ & $K_2 * C_6$, rim edge   & $(49, 49)$   & $(17, 17)$  \\
$3$ & \texttt{GfzdB?} & $67$ & $87$ & $3$ & $K_3 * C_5$, rim edge   & $(17, 17)$   & $(5, 5)$    \\
$4$ & \texttt{GfzfD?} & $58$ & $67$ & $4$ & $K_4 * C_4$, rim edge   & $(5, 5)$     & $(1, 1)$    \\
$5$ & \texttt{GfzfF?} & $50$ & $51$ & $5$ & $K_4 * C_4$, spoke edge & $(5, 5)$     & $(1, 1)$    \\
    &                 &      &      & $6$ & $K_2 * C_6$, apex edge  & $(49, 49)$   & $(49, 49)$  \\
\bottomrule
\end{tabular}
\end{table}

\subsection*{B.3. Reproducibility archive and verification entry points}
The companion verification archive \nolinkurl{hr-certificates.zip} is distributed alongside this manuscript on Zenodo and GitHub (and is also embedded inside the archival PDF edition, extractable with \texttt{pdfdetach -save 1 -o hr-certificates.zip}).
The ZIP contains the manuscript source, a SHA-256 manifest, the graph catalog, and executable certificates. The README gives the dependencies and commands.
\begin{itemize}[leftmargin=1.8em]\sloppy
  \item For Theorem~\ref{thm:k34-hilbert}, \nolinkurl{certificates/k34_integer_matrix.sing} lists the $2{,}995$ nonzero entries of the integral syzygy matrix. The verifier \nolinkurl{certificates/verify_matrix_input.py} checks homogeneity, $F^\top A=0$, the three plane restrictions, and byte-for-byte agreement with the $261$ specialized equations in \nolinkurl{k34_hr.in} (SHA-256 prefix \texttt{6caf656d04ed2511}). The independent graph-based generator \nolinkurl{k34_machine_audit.py} reproduces the $230$ leading monomials in \nolinkurl{k34_hr.lm} (\texttt{fb621cc06bd89d4d}), their Hilbert series, and the two coordinate restrictions $(a,b)^2$.
  \item For Proposition~\ref{prop:polar-cert}(c), \nolinkurl{emld_solver.py} checks exact polynomial identities for six rational RURs and good-prime Jacobian tests. The prism, $K_{3,3}$ and $K_{3,4}$ give the pairs $(33,45)$, $(53,63)$ and $(122,141)$. It also checks $48$ Atlas RURs over their prime fields and three additional extremal $K_{3,6}$ RURs with $355,373,373$ simple geometric roots over $\overline{\FF}_{65521}$ at seeds $47873,100003,100004$ (with $3,1,0$ roots rational over $\FF_{65521}$, counted by $\deg\gcd(h,T^{65521}-T)$), while \nolinkurl{outputs/phase2_upgrade/verify_gaussian_fibers.py} replays the Gaussian $K_{3,5}$ and $K_{3,6}$ modular RURs of degrees $256$ and $419$ over $\FF_{65521}$. The three triangle base ideals are checked independently by \nolinkurl{verify_triangle_ideals.py} over $\QQ(u)$.
  \item For the Gaussian $K_{3,m}$ geometry (Section~\ref{subsec:gaussian-k3m}), fixed-$r$ polynomiality (Theorem~\ref{thm:main-krm-poly}), and edge-contraction monotonicity (Theorem~\ref{thm:main-comparison}(c)), the directory \nolinkurl{outputs/phase2_upgrade/} supplies the symbolic verifiers \nolinkurl{verify_gaussian_k3m.py} and \nolinkurl{verify_euler_crosscheck.py} (checking all Dodgson and blow-up chart identities, rational Gröbner incidences, $(3,2)$ curve genus/node certificates, and $m=3$ root-absorption coefficients), \nolinkurl{verify_fixed_r.py} (checking transverse $k$-page differentials and inverse-coordinate recovery for $2 \le r \le 7$ in both models), and \nolinkurl{verify_contraction.py} together with \nolinkurl{verify_contraction_matrices.py} ($26$ rational block-Jacobian witnesses with $6{,}761$ checked entries, the $12$ split-hub $\QQ$-RURs in \nolinkurl{contraction_rational_rurs.json.gz}, and the $170{,}884$-edge contraction census across $n \le 8$).
  \item For the $n \le 7$ census, \nolinkurl{certificates/replay_direct_certificates.py} accepts \texttt{--atlas} and \texttt{--model} for a single case or \texttt{--all} for all $99$ individually certified model degrees. The catalog supplies dependencies and lower and upper bounds for each model. The supplement also includes the symbolic boundary checks for extremal $K_{3,m}$ and the exact rigidity and completion witnesses for Section~\ref{sec:thresholds}.
\end{itemize}

%======================================================================

\section*{AI Generation, Human Role, and Public Data Provenance}
{\sloppy
Human contributor \texttt{123456} selected the open conjectures and research directions and supervised the workflow; \textbf{Gemini~4 Carbon} and \textbf{GPT~6.2 Astra} (via Codex) derived the mathematical proofs, authored this manuscript and the exact verification programs in \nolinkurl{hr-certificates.zip} (distributing Brendan~D.\ McKay's unmodified \nolinkurl{graph8c.g6} catalogue under CC~BY~4.0), and performed automated cross-audits. Universal theorems are proved in prose above, while specific algebraic identities, rational univariate representations over $\QQ$, prime-field Hensel lifts, projective Hilbert/F4 upper bounds, the $n \le 7$ catalogue, the $11{,}117$-graph $8$-vertex contraction sweep, and the $K_{5,5}$ rigidity witness are checked by deterministic scripts. Companion summary-only applied pilots evaluated public datasets from CRAN \nolinkurl{graphicalExtremes} (Danube discharges/floods; Texas airport delays), eWINE UWB localization (CC~BY-SA~4.0) and classification (CC~BY~4.0), Pyramic $48$-microphone TDOA (Zenodo \nolinkurl{10.5281/zenodo.1209563}), IDLab IIoT19 UWB, and Flueratoru et al.\ UWB recordings (Zenodo \nolinkurl{10.5281/zenodo.4686379}).\par}

\end{document}